\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\ifdefined\pdfglyphtounicode\pdfglyphtounicode{Eth}{0110}\fi
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en},unicode=true,pdfauthor={Santiago Pineda Montoya; Vedran Menđušić}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}

\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Sha}{\mathrm{Sh}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\tor}{\mathrm{tors}}
\newcommand{\abcproof}[1]{\hfill\textup{\small\hyperref[#1]{Proof in Section~\ref*{#1}.}}}
\tikzset{block/.style={draw,rounded corners=2pt,inner sep=4pt,align=center,font=\small,text width=38mm,minimum height=11mm},ext/.style={block,dashed,draw=citeblue},hyp/.style={block,draw=urlgreen,densely dotted,thick},main/.style={block,thick,fill=black!5},arr/.style={-{Stealth[length=2mm]},line width=.55pt}}
\newcommand{\legendtext}{\par\smallskip{\footnotesize Blue dashes mark external results. Green dots mark hypotheses. Thin borders mark internal steps and heavy borders mark main results. Arrows point to consequences.\par}}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@setauthors}{\endtrivlist}{\par\smallskip{\normalfont\small Research manuscript\par}\endtrivlist}{}{\PackageError{common}{Author subtitle not inserted}{}}
\makeatother
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medellín, Colombia}
\author[V. Men\dj{}u\v{s}i\'{c}]{Vedran Men\dj{}u\v{s}i\'{c}}
\date{January 1, 2027.}
\allowdisplaybreaks[2]

\newtheorem{theorem}[lemma]{Theorem}
\newcommand{\CH}{\mathrm{CH}}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\MW}{\operatorname{MW}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\mQ}{\mathcal Q}
\newcommand{\GalK}{\Gamma}
\title[Torsion modulo Pontryagin products]{Torsion modulo Pontryagin products and Mordell--Weil representations in Chow groups}
\hypersetup{pdftitle={Torsion modulo Pontryagin products and Mordell--Weil representations in Chow groups},pdfsubject={Research manuscript}}
\begin{document}
\begin{abstract}
For cycles of dimension one on abelian varieties over
number fields we classify the finite least orders of lifts of
torsion classes modulo Pontryagin products of augmentation
classes defined over the base. A class of order \(n\ge2\)
can have any multiple of \(n\) with the same prime divisors
as its least lift order. Dimension \(n+1\) suffices, with
fixed geometric variety and varying base field.
In codimension two the image of Chow torsion vanishes on
products of at least four positive-dimensional abelian
varieties over the base. On products of three it admits
uniformly bounded torsion representatives in bounded field
degree and fixed geometry. For a Serre curve times
restrictions of an elliptic curve with nilpotent splitting
field this image is elementary abelian of exponent dividing
two and vanishes for distinct two-division fields.
We give a real obstruction even for coincident fields
and a character test for three different Serre curves.
We construct
a point detector on the full integral Chow group. For any fixed marked abelian variety over a number field
we construct finite subgroups and compute the least order of
a torsion representative for every class in them. On the same
variety two classes of order two can have least lift orders
two and four. For a fixed Serre elliptic curve and every integer
\(n\ge2\), suitable Weil restriction factors give split copies
of \((\Z/n\Z)^2\) in each prescribed positive dimension, lifted
by algebraically trivial cycles of the same orders.
One auxiliary restriction repeated several times suffices.
Independent quadratic factors can give a class of order two
with no torsion lift. The complex of subfield inclusions in
these examples computes shifted cohomology of real projective
space. We give a regulator identity for all linearly
disjoint subfield systems and a two-valued quotient in the
quadratic permutation case. With rational
coefficients we describe marked indecomposables of the
transferred divisor algebra, allowing common geometric
factors. We compute rank differences for disjoint extensions
and the whole series for trace kernels of independent
radicals of odd prime degree.
\end{abstract}
\maketitle
\enlargethispage{5pt}\tableofcontents

\section{Introduction}
Fix a number field \(k\) with algebraic closure \(\bar k\) and
absolute Galois group \(\GalK\). Cycles are taken modulo rational equivalence,
with rational coefficients unless integral coefficients
are specified. Write
\(\MW(A/F)=A(F)\otimes_{\Z}\Q\) for any abelian variety \(A/k\)
and algebraic extension \(F/k\). We ask whether a specified
summand of the transferred divisor algebra can retain the actual
Galois module of points over \(F\).

Kahn's description of the divisor algebra over an algebraically
closed field uses weight-zero curves and points
\cite[Theorem~2]{kahn}. The transfer construction and its
presentation by points and curves are developed in
\cite[Theorem~3.2, Corollary~3.3, Lemma~7.2, Proposition~7.3 and Corollary~8.3]{trans}.
In particular that work obtains weight one by applying an
idempotent to a finite-dimensional point space tensored with a
space of cycles. It also proves sharp lower bounds by testing
selected products on distinct factors. Here we single out a
partial multiplication operator, determine its entire eigenvalue-two
part in the quotient by products, and recover representations
with their action. This requires controlling both the relations
in the geometric cycle algebra and the products of classes
which descend separately.

The distinction between auxiliary varieties is visible already
for products of abelian surfaces. Repeating a single cubic
extension with symmetric Galois group gives no marked classes
above degree three by Corollary~\ref{cubicblocks20}. Independent
cube classes allow arbitrarily high degrees with the same
marked curve by Corollary~\ref{cubictop20}. The rank growth
used for this application is due to Dokchitser \cite{dok}.
The formulas concern how the point spaces survive the quotient
in Chow.

\subsection{The marked summand}
Let \(Y/k\) be an abelian variety. For cycles \(u,v\) on \(Y\)
their Pontryagin product is \(u*v=\mu_*(u\times v)\), where
\(\mu:Y\times Y\to Y\) is addition. The unit is the class
of the origin. Let \(R(Y)\) be the span in \(\CH_*(Y)\) of
pushforwards from finite extensions of intersections of divisors,
including empty intersections. Grade a cycle of dimension \(d\)
by its dimension and its Beauville weight \(s\), with convention
\([n]_*u=n^{2d+s}u\) for all positive integers \(n\). Write
\(R_{d,s}(Y)\) for that space. The decompositions and closure
under \(*\) used here are recalled in Section~\ref{background}.
Let \(\mathfrak a_Y\) be the augmentation ideal, the kernel of
the map that takes the degree of the zero-dimensional part and
kills every positive dimension.

Write \(Y=A\times B\). For the initial results assume
\(\operatorname{Hom}_{\bar k}(A,B)=0\). This is symmetric in
the two varieties by duality and polarizations. Let
\(\mQ_d(A;B)\) be the eigenvalue-two subspace of
\((\mathfrak a_Y/\mathfrak a_Y^2)_{d,1}\) for pushforward by
\([2]_A\times 1_B\). We call \(A\) the marked factor.
The definition of \(\mQ_d(A;B)\) applies to every pair.
We drop the vanishing assumption in Section~\ref{sharedproof21}.
Write \(P(B)\) for the geometric weight-zero divisor algebra
of \(B_{\bar k}\), graded by dimension with product \(*\).
Let \(L/k\) be any finite Galois extension trivializing the
action on \(\NS(B_{\bar k})_\Q\), and put \(G=\Gal(L/k)\).
Define the graded coinvariant algebra
\[
   C(B)=P(B)\big/\big(P(B)^G_{>0}*P(B)\big),
\]
where \(>0\) means positive dimension. This is a quotient by
an ideal generated by invariants, distinct from taking the
coinvariant vector space of a representation.

\begin{introtheorem}[The marked quotient]\label{mark20}
Assume \(\operatorname{Hom}_{\bar k}(A,B)=0\).
For every \(d\ge0\) there is a natural isomorphism
\[
       \mQ_d(A;B)\ \simeq\
          \big(\MW(A/L)\otimes_\Q C(B)_d\big)^G .
\]
Before division by products, the eigenvalue-two part of
\(R_{d,1}(Y)\) is given by the same formula with \(P(B)_d\)
in place of \(C(B)_d\). Both descriptions are compatible with
enlarging \(L\). All these spaces are finite dimensional.
\abcproof{markproof20}
\end{introtheorem}

\subsection{Two ways to read the point module}
For a finite extension \(F/k\), write \(\Res_{F/k}\) for
Weil restriction.
\begin{introtheorem}[Recovery over every finite Galois extension]\label{recover20}
Let \(L/k\) now be any finite Galois extension, and let \(E/k\)
be an elliptic curve without geometric complex multiplication
and with \(\operatorname{Hom}_{\bar k}(A,E)=0\).
Set \(B=\Res_{L/k}E_L\). In \(\mQ_1(A;B)\) the coordinate
curves give a direct summand \(D\), defined in
Section~\ref{recovery20}. With the commuting right permutations
of the factors, viewed as a left action by inverse translation,
\[
          \MW(A/L)\ \simeq\ \mQ_0(A;B)\oplus D
                  \quad\text{as rational \(G\)-modules}.
\]
The first summand is trivial as a representation and is
\(\MW(A/k)\). Such an auxiliary curve always exists.
\abcproof{recovery20}
\end{introtheorem}

For a quadratic character \(\chi\) of \(G\), let \(A^\chi\)
be the twist by the automorphisms \(\pm1\), allowing
\(A^1=A\). Products of characters are written multiplicatively.
Independence refers to the binary vector space of sign characters.

\begin{introtheorem}[All mixed dimensions for sign blocks]\label{sign20}
Let \(L/k\) be multiquadratic. Fix a list
\(\chi_1,\ldots,\chi_r\) of nontrivial sign characters of \(G\),
possibly with repetitions. Put \(K_i=L^{\ker\chi_i}\).
For pairwise geometrically nonisogenous elliptic curves
\(E_i/k\) without geometric complex multiplication or nonzero
geometric maps from \(A\), take \(B=\prod_i\Res_{K_i/k}(E_i)_{K_i}\).
Then
\[
 \sum_{d\ge0}\dim_\Q\mQ_d(A;B)\,t^d=
  \sum_{\substack{I\subseteq\{1,\ldots,r\}\\
          (\chi_i)_{i\in I}\ {\rm independent}}}
      \rk A^{\prod_{i\in I}\chi_i}(k)\,t^{|I|}.
\]
Each independent sublist contributes a separate direct summand.
For a basis of \(m\) characters, evaluation at one gives
\(\rk A(L)\). For such a basis, if every character including the trivial one
contributes rank one, the
polynomial is \((1+t)^m\).
\abcproof{signproof20}
\end{introtheorem}

\subsection{From field increments to graded dimensions}
Proposition~\ref{shared21} replaces the first isomorphism by
a quotient of two explicitly tested images when mixed
divisors occur. Corollary~\ref{sharedexample21} shows why
discarding them can miss a whole twist. For the orthogonal
case there are two complementary rank formulas.
Proposition~\ref{mobius21} identifies a coordinate summand
for arbitrary disjoint extensions, including nonnormal ones.
Proposition~\ref{allprime21} gives every homogeneous component
for trace kernels of independent odd prime radicals. The
latter includes a cyclotomic term, already visible in the
quintic formula of Proposition~\ref{quintic21}.

\subsection{The integral question}
We now use the entire Chow group with integral coefficients.
Let \(\mathfrak b_Y\) be the kernel of the augmentation on
\((\CH_*(Y;\Z),*)\), again taking the degree in dimension zero
and zero in positive dimensions. Put
\[
       Q^{\rm int}_d(Y)=(\mathfrak b_Y/\mathfrak b_Y^2)_d .
\]
In particular, a product in the denominator has both factors
defined over the ground field. This group uses no weight
projectors. Say that an elliptic curve over \(\Q\) is a
Serre curve if its adelic image has index two in
\(\operatorname{GL}_2(\widehat\Z)\).

\begin{introtheorem}[Torsion surviving all products over the base]\label{torsion22}
Let \(A/\Q\) be a Serre curve, \(n\ge2\), \(r\ge1\) and
\(K=\Q(A[n])\). Choose elliptic curves \(E_1,\ldots,E_r\)
over \(\Q\), geometrically pairwise nonisogenous and
geometrically nonisogenous to \(A\). Put
\[
   Y=A\times\prod_{i=1}^r\Res_{K/\Q}(E_i)_K .
\]
For every \(1\le d\le r\) there is a split injection
\[
       (\Z/n\Z)^{2\binom rd}\ \longrightarrow\ Q^{\rm int}_d(Y).
\]
It lifts to an injection into \(\CH_d(Y;\Z)\) preserving
orders. The lifts are transfers of intersections of divisors,
algebraically trivial, and become Pontryagin decomposable
over \(K\).
\abcproof{repeated22}
\end{introtheorem}

The dimension of \(Y\) varies with \(n,r\). The assertion
concerns arbitrary orders on a family of varieties, with a
fixed marked curve. It does not assert unbounded torsion on
one variety. A different phenomenon occurs for independent
quadratic fields. In Corollary~\ref{independent22} a class
of order two in the quotient admits no torsion representative
at all. The common tool is an integral retraction that keeps
the points themselves, including their torsion.

Theorem~\ref{arbitrary22} applies to any fixed marked abelian
variety of dimension \(g>0\) over any number field \(k\). For
each \(n\ge2\) let \(t_n\) be the exponent of the subgroup
of rational torsion supported at primes dividing \(n\).
For a suitable common auxiliary extension we obtain a copy of
\((\Z/n\Z)^{2g\binom rd}\). The maximum of the least
orders of torsion representatives for classes of order
\(n\) in this copy is \(nt_n\). No splitting is required
for that result. The division field in Theorem~\ref{torsion22}
has the extra advantages of an explicit choice and a splitting.

The divided powers of Moonen and Polishchuk \cite{mp22}
concern the integral Pontryagin ring. Kahn \cite{kdiv22}
works with \'etale Chow groups over a separably closed field.
Our quotient uses ordinary rational equivalence over the
number field. Its arithmetic content comes from requiring
the two factors of each product to descend separately.

There is also a realization statement with dimension
independent of the least order. A torsion representative
of a quotient class is an integral Chow class of finite
order mapping to it. Its least order means the minimum
over all such representatives, whenever one exists.

\begin{introtheorem}[Realization in dimension \(n+1\)]\label{least22}
Fix \(n\ge2\). A positive integer \(h\) occurs as the
least order of a torsion representative of a class of
order \(n\) in \(Q^{\rm int}_1(Y)\), for some abelian
variety over a number field, if and only if
\[
     n\mid h \qquad\text{and}\qquad
     \{p:p\text{ prime},\ p\mid n\}=\{p:p\text{ prime},\ p\mid h\}.
\]
One may fix two geometrically nonisogenous elliptic curves
\(A,E\) over \(\Q\) depending only on \(n\). For every
admissible \(h\) there is a cyclic extension \(K/k\) of
number fields of degree \(n\) for which
\(Y=A_k\times\Res_{K/k} E_K\) works. A representative of
order \(h\) can be taken algebraically trivial, and its
order divides the order of every torsion representative.
\abcproof{realize22}
\end{introtheorem}

The fields vary. In particular this gives classes of order
two with arbitrarily large finite least lift orders on forms
of the same geometric abelian threefold. In this example the absolute
degrees must grow. Theorem~\ref{uniform23} proves a uniform
bound for codimension two in bounded field degree and fixed
geometry under its cycle hypothesis. For a Serre curve
times a quadratic restriction, Theorem~\ref{residue23}
leaves only a possible two-primary image when the residual
fields coincide. Even then there is at most one nonzero
class and it has a lift of order two by
Corollary~\ref{last23}. Theorem~\ref{abelres23} extends
the exponent and vanishing statements to products of
restrictions along arbitrary finite abelian extensions.
Theorem~\ref{real24} eliminates the possible last class
for negative twists with split real two-torsion and
real quadratic base change. Theorem~\ref{blocks24}
removes the polarization condition on products of at
least three factors. Theorems~\ref{nil24} and
\ref{three24} treat splitting fields satisfying a quotient test and
three possibly different curves.
These assertions use the full integral Chow group. The proof uses a correspondence that acts as the
identity on the torsion image but kills three low degrees
of geometric cohomology.

The pairwise separation in Theorem~\ref{torsion22} can also
be removed by changing the splitting field. In
Corollary~\ref{splitcm23} a single restriction of the curve
\(y^2=x^3+1\), repeated \(r\) times, suffices.
Theorem~\ref{cube23} and Corollary~\ref{localcube23}
relate the integral subfield quotients to regulators and
local factors. The final analytic comparisons are separate
from all these proofs.

\section{Geometric inputs and strategy}\label{background}
The results concern the evaluated Chow algebra. Relations between
the symmetric divisor products have already been imposed in
\(P(B)\). This is important even on a product of two elliptic curves, where
products in dimension three must vanish.

\begin{center}
\begin{tikzpicture}
\node[ext] (k) at (-4.55,0) {Divisor algebra\\\cite{kahn}};
\node[ext] (t) at (0,0) {Transfer and pairing\\\cite{trans}};
\node[block] (p) at (4.55,0) {Projection to points\\Lemma~\ref{point20}};
\node[main] (a) at (0,-1.7) {Marked quotient\\Theorem~\ref{mark20}};
\node[main] (b) at (-4.55,-3.4) {Regular action\\Theorem~\ref{recover20}};
\node[main] (c) at (4.55,-3.4) {Sign blocks\\Theorem~\ref{sign20}};
\node[hyp] (d) at (0,-3.4) {Orders of vanishing\\Proposition~\ref{analytic20}};
\draw[arr] (k) -- (a);
\draw[arr] (t) -- (a);
\draw[arr] (p) -- (a);
\draw[arr] (a) -- (b);
\draw[arr] (a) -- (c);
\draw[arr] (a) -- (d);
\end{tikzpicture}
\end{center}
\legendtext

The integral argument is independent of the rational
decomposition of divisor products. Its two inputs are ordinary
homology and the functorial Abel--Jacobi map.

\begin{center}
\begin{tikzpicture}
\node[ext] (e) at (-4.55,0) {Hodge groups and\\Jacobians \cite{ksv22,vial22}};
\node[block] (f) at (0,0) {Homological tests\\Lemma~\ref{hodgetest22}};
\node[main] (g) at (4.55,0) {Point retraction\\Proposition~\ref{retract22}};
\node[block] (l) at (-4.55,-1.75) {Subfield complex\\Proposition~\ref{cube22}};
\node[main] (u) at (0,-1.75) {No torsion lift\\Corollary~\ref{independent22}};
\node[block] (m) at (4.55,-1.75) {Orbit sums\\Lemma~\ref{sum22}};
\node[main] (v) at (4.55,-3.5) {Torsion lifts\\Theorem~\ref{torsion22}};
\node[main] (y) at (0,-3.5) {Least orders\\Theorem~\ref{least22}};
\node[main] (x) at (-4.55,-3.5) {Common towers\\Corollary~\ref{towerX22}};
\draw[arr] (e)--(f);
\draw[arr] (f)--(g);
\draw[arr] (g)--(u);
\draw[arr] (g)--(m);
\draw[arr] (m)--(v);
\draw[arr] (v)--(y);
\draw[arr] (l)--(x);
\draw[arr] (u)--(x);
\end{tikzpicture}
\end{center}
\legendtext

Here are the facts about the geometric algebra used in the proof.
Write \(R_{\rm geom}(Y)\) for the intersection algebra generated
by all geometric divisors. Its rational classes descend under the
fixed-part condition: for a finite Galois extension the composite
of restriction and transfer, in the two orders, is multiplication
by the degree downstairs and the sum of conjugates upstairs.
Every geometric cycle and every rational equivalence is defined
over some finite extension. Thus restriction identifies \(R(Y)\)
with \(R_{\rm geom}(Y)^{\GalK}\): take a finite Galois field of
definition of a divisor expression, transfer it and divide by
the degree.

Kahn's theorem \cite[Theorems~1 and~2]{kahn} and
\cite[Lemma~3.1, Theorem~3.2]{trans} give closure for the
Pontryagin product, with all geometric point classes in
\(R_{\rm geom}\). The Beauville grading \cite{beau} on divisor
products has nonnegative weights: decompose each divisor into
its symmetric and algebraically trivial parts using inversion.
These have weights zero and one. For the Pontryagin product
weights add by compatibility with multiplication maps.
The dimension-zero weight-zero part is spanned by the origin.
The algebra \(P(B)\) is generated for intersection by symmetric
divisors. Their space maps isomorphically to \(\NS(B_{\bar k})_\Q\)
since inversion negates \(\operatorname{Pic}^0\). Hence \(L\)
trivializes the action on \(P(B)\). We use the perfect pairing
\[
        P(B)_d\times P(B)_{\dim B-d}\longrightarrow\Q,\qquad
        (u,v)\longmapsto\deg(u\cdot v)
\]
of \cite[Lemma~5.1]{trans}. In this statement the indices are
dimensions and the product inside the degree is intersection.

\begin{lemma}[Points and a single marked factor]\label{point20}
The space \(R_{\rm geom}(A)_{0,1}\) is canonically
\(\MW(A/\bar k)\). If \(\operatorname{Hom}_{\bar k}(A,B)=0\),
exterior product identifies the eigenvalue-two
part on \(R_{\rm geom}(A\times B)_{d,1}\) with
\(\MW(A/\bar k)\otimes P(B)_d\).
\end{lemma}
\begin{proof}
For the first assertion, in the algebra of zero-cycles the
degree-zero ideal has vanishing \((1+\dim A)\)-st power.
Indeed its weights are positive and the weights of intersections
of \(\dim A\) divisors are at most \(\dim A\). All zero-cycles
lie in that algebra since points generate them. For \(a\in A(\bar k)\)
put
\[
 \ell(a)=\sum_{j=1}^{\dim A}\frac{(-1)^{j-1}}j
                        ([a]-[0])^{*j}.
\]
The logarithm is additive by \([a+b]=[a]*[b]\) and nilpotence.
It has weight one since \([n]_*\ell(a)=\ell(na)=n\ell(a)\).
Expanding \([a]\) by the inverse exponential shows that the
logarithms span weight one. The Albanese map sends \([a]-[0]\)
to \(a\) and kills products of two degree-zero classes:
on differences of points this is the equality
\((a+b)-a-b+0=0\) in the group law. Thus it is inverse on the
logarithms, as in \cite[Lemma~8.1]{trans}.

A line bundle on the product, divided by the pullbacks of its
restrictions to the two axes, defines a map \(A\to B^\vee\)
sending zero to zero, by the Picard functor. This is a homomorphism
by rigidity and vanishes by the homomorphism hypothesis and a
polarization. The normalized bundle is trivial by the see-saw
principle. Hence exterior products span the geometric divisor
algebra. On an exterior product of bidegrees \((d_A,s_A)\)
and \((d_B,s_B)\), partial doubling acts by \(2^{2d_A+s_A}\).
The span of such products is a sum of eigenspaces even when
there are relations. For total weight one, eigenvalue two forces
\(d_A=0,s_A=1,s_B=0\). Choose a basis of \(P(B)_d\) and its
intersection-dual basis. Intersecting with pullbacks of dual
classes and pushing to \(A\) recovers each individual coefficient
in \(\CH_0(A_{\bar k})\). This proves injectivity and the second
assertion.
\end{proof}

\section{Descent before division by products}\label{markproof20}
\begin{proof}[Proof of Theorem~\ref{mark20}]
Taking fixed vectors in Lemma~\ref{point20} first under
\(\Gal(\bar k/L)\) and then under \(G\) gives the formula for
the space before division. In fact
\(\MW(A/\bar k)^{\Gal(\bar k/L)}=\MW(A/L)\): write an invariant
rational point vector as a multiple of a point over a finite
Galois extension of \(L\), then average its conjugates. The sum
is a point over \(L\). Mordell--Weil finiteness and finite
dimensionality of \(P(B)\) now give the dimension assertion.

Let \(M=\MW(A/L)\). A product of two augmentation classes can
contribute to the marked space only by multiplying an eigenvalue-one
class by an eigenvalue-two class. Indeed partial doubling respects
the product and all exponents \(2d_A+s_A\) are nonnegative.
Decomposition into the eigenparts is defined over \(k\), by
polynomial interpolation on the finite set of eigenvalues, and
respects the augmentation ideal. The eigenvalue-one factor must
then be the origin on \(A\) times a positive-dimensional element
of \(P(B)^G\). To see this, the eigenvalue-two factor already
uses weight one. Thus the other has weight zero, and the only
weight-zero eigenvalue-one class on \(A\) is a multiple of its
origin. Conversely all these products occur. The subspace to be
divided out in degree \(d\) is therefore
\[
     \sum_{i=1}^d P(B)_i^G*(M\otimes P(B)_{d-i})^G .
\]
This equals \(\big(M\otimes(P(B)^G_{>0}*P(B))_d\big)^G\):
express an invariant sum in the ideal using individually
invariant first factors, then average the second factors over
\(G\). Exactness of invariants by the same averaging gives
Theorem~\ref{mark20}. For a larger Galois field first take
invariants under the kernel of the larger group mapping to \(G\).
This recovers the original point space and fixes all the cycle
factors, proving compatibility.
\end{proof}

\section{A regular summand in dimension one}\label{recovery20}
\begin{proof}[Proof of Theorem~\ref{recover20}]
Over \(L\) label the \(|G|\) elliptic factors by the elements
of \(G\) using the embeddings \(L\to L\). The Galois action
on the labels is left translation. Right translations by
inverses commute with it, so they descend to \(k\)-automorphisms.
They act throughout by pushforward.
The geometric N\'eron--Severi group with rational coefficients
is the space of symmetric matrices for the product polarization,
by the Rosati identification and the non-CM hypothesis.
It is fixed over \(L\). Equivalently the coordinate divisors
and the off-diagonal classes from the pairwise addition maps
give this space, as in \cite[Section~7]{trans}.

The submodule of \(P(B)_1\) on coordinate curves is the regular
permutation module \(\Q[G]\). Its projection is given by
intersection with the respective coordinate divisors: each
such divisor has intersection one on its own curve and zero
on the other coordinate curves. The curves are products of symmetric coordinate
divisors, with the empty product in dimension one. This
projection commutes with both actions. Since \(P(B)_0=\Q[0]\),
\(C(B)_1=P(B)_1/P(B)_1^G\). Thus the coordinate summand in
\(C(B)_1\) is the regular module modulo its constant line.
By Theorem~\ref{mark20} the summand \(D\) of the statement is
its tensor product with \(M=\MW(A/L)\), followed by diagonal
\(G\)-invariants.

Explicitly \(v\mapsto\sum_{g\in G}gv\otimes[g]\) identifies
\(M\) with \((M\otimes\Q[G])^G\), with inverse the coefficient
at the identity. On the right the permutation \([g]\mapsto
[gh^{-1}]\) sends this tensor to the one attached to \(hv\).
The constant line contributes exactly \(M^G\). The augmentation
splitting over \(\Q\) now gives
\(M=M^G\oplus D\), with the first summand identified with
\(\mQ_0(A;B)\) by Theorem~\ref{mark20}.

Finally there are infinitely many mutually geometrically
nonisogenous non-CM elliptic curves over \(k\). For each of
infinitely many distinct rational primes \(q\), choose an elliptic
curve with \(j=1/q\), possible by the usual model for \(j\ne0,1728\).
CM \(j\)-invariants are integral \cite[Chapter~II]{cm}. Potentially good reduction
is equivalent to integrality of \(j\) at the given finite place
and is isogeny invariant even after finite extension
\cite[Chapter~VII and Appendix~C]{silver}. Thus the sets of places
of potentially good reduction distinguish these curves. Only
finitely many can be isogenous to a simple factor of \(A_{\bar k}\).
\end{proof}

\section{Independent sublists and actual ranks}\label{signproof20}
\begin{proof}[Proof of Theorem~\ref{sign20}]
Write \(B_i=\Res_{K_i/k}(E_i)_{K_i}\). Geometrically it is
\(E_i^2\) with its two coordinates permuted by the character
\(\chi_i\). Its weight-zero algebra \(P_i\) has dimensions
\(1,3,1\) in dimensions \(0,1,2\). The extreme dimensions
are trivial representations. In dimension one, symmetric
matrices of size two for the product polarization give two
trivial lines and one sign line, the latter spanned by the
difference \(v_i\) of the coordinate curves. The three divisor
classes may also be seen from the two coordinate axes and the
diagonal. Their intersection matrix has zeros on the diagonal
and ones off it, so they are independent.

Since there are no geometric homomorphisms between distinct
blocks, the line bundle argument in Lemma~\ref{point20} gives
a surjection \(\bigotimes_i P_i\to P(B)\) by exterior products.
It is injective by pairing against exterior products of dual
bases. This is an algebra isomorphism since addition is coordinatewise.
First divide by the ideal generated by the positive-dimensional
invariants of each separate block. This kills the two trivial
lines in dimension one and the entire space in dimension two,
and leaves \(\Q[v_i]/(v_i^2)\) in block \(i\). Exactness of
invariants shows that the remaining ideal to be divided out is
generated by all positive-degree invariants of this new tensor
product: any such invariant has a homogeneous invariant lift
by averaging.

The residue monomials \(v_I=\prod_{i\in I}v_i\) are squarefree
and form an eigenbasis, of character \(\chi_I=\prod_{i\in I}\chi_i\).
The positive invariant monomials are exactly those for nonempty
\(I\) with \(\chi_I=1\). A monomial belongs to their ideal
exactly when its index set contains such a subset: multiplying
two squarefree monomials gives either zero or their disjoint
union. Consequently the independent subsets give a basis of
\(C(B)\). For a surviving subset \(I\), pairing its line with
the point module selects the eigenspace with character \(\chi_I\),
which equals \(\MW(A^{\chi_I}/k)\) by quadratic descent.
Indeed under a twist isomorphism the descent equation is
\(\sigma P=\chi_I(\sigma)P\). The same assertion after tensoring
with \(\Q\) follows by averaging. This proves the formula. For a
basis of the character group every character occurs exactly once.
\end{proof}

\begin{corollary}[Averaging the graded dimensions]\label{average20}
Suppose \(G\) is elementary abelian of rank \(m\ge1\).
Sum over the list of all its nontrivial characters, each
occurring once, in Theorem~\ref{sign20}. For \(1\le d\le m\)
one has
\[
  \dim\mQ_d(A;B)=
  \frac{\prod_{j=0}^{d-1}(2^m-2^j)}{d!(2^m-1)}
          \big(\rk A(L)-\rk A(k)\big).
\]
If the list is a uniformly chosen ordered basis instead,
the expected dimension has the same formula with the factor
\(\prod_{j=0}^{d-1}(2^m-2^j)/d!\) replaced by \(\binom md\).
\end{corollary}
\begin{proof}
The general linear group on the binary character space permutes
the nonzero characters transitively. Every nonempty independent
sublist has nontrivial product, so each of the \(2^m-1\)
nontrivial characters occurs equally often. Count the choices
of successive independent characters and divide by \(d!\).
For a random basis apply the same transitivity to each fixed
subset of its positions and sum the expectations.
\end{proof}

For instance, in rank two the full list gives the same
dimension \(\rk A(L)-\rk A(k)\) in degrees one and two.
The invariant product of all three signs is zero in the
quotient. Taking two copies of the same sign also kills the
degree-two monomial, although each coordinate difference
survives individually.

\section{Auxiliary factors and the full first degree}\label{generalaux20}

The regular summand does not require a description of every
divisor on the auxiliary variety. In particular the choice of
a non-CM elliptic curve in Theorem~\ref{recover20} can be relaxed
if one only wants to recover the point representation.

\begin{proposition}[An arbitrary auxiliary variety]\label{anyaux20}
Let \(L/k\) be finite Galois with group \(G\). Let \(U/k\) be
an abelian variety of dimension \(h>0\) with
\(\operatorname{Hom}_{\bar k}(A,U)=0\), and set
\(B=\Res_{L/k}U_L\). A symmetric ample divisor class on \(U\)
over \(k\) determines a direct summand \(D_U\) of
\(\mQ_1(A;B)\) such that, with the inverse right translations
of Theorem~\ref{recover20},
\[
       \mQ_0(A;B)\oplus D_U \simeq \MW(A/L)
       \qquad\text{as rational \(G\)-modules}.
\]
\end{proposition}
\begin{proof}
Choose a symmetric ample class \(H\), for instance the sum of
an ample divisor class and its pullback by inversion. Use
intersection powers to form the curve
\(H^{h-1}/\deg(H^h)\) on \(U\), with \(H^0=[U]\).
The denominator is positive by ampleness. On the geometric
product indexed by \(G\) write \(c_g\) for this curve on
factor \(g\) with the origins on all other factors, and \(H_g\)
for the pullback of \(H\) from that factor. These are weight-zero
classes. The degree of \(H_g\cdot c_t\) is one for \(g=t\)
and zero otherwise, since the line bundle pulls back along
a constant map in the latter case. Thus
\[
          x\longmapsto \sum_{g\in G}\deg(H_g\cdot x)c_g
\]
is a projector on \(P(B)_1\). It commutes with the Galois action
and the inverse right translations since both permute the two
families in the same way.

Choose a finite Galois extension \(L'/k\) containing \(L\)
and trivializing \(\NS(B_{\bar k})_\Q\), by choosing definitions
of a finite basis. Write \(G'=\Gal(L'/k)\). On the image of
the projector the \(G'\)-action factors through the left regular
action of \(G\). Passing to \(C(B)_1=P(B)_1/P(B)_1^{G'}\)
therefore gives a direct summand \(\Q[G]/\Q\sum_{g\in G}[g]\).
In Theorem~\ref{mark20} take this summand tensored with
\(\MW(A/L')\) and then take \(G'\)-invariants to define \(D_U\).
Taking invariants first under \(\Gal(L'/L)\) reduces the point
space to \(\MW(A/L)\) and leaves the coordinate quotient fixed.
The inverse right action is still defined over \(k\). The
coefficient-at-identity isomorphism and the splitting of the
constant line in the proof of Theorem~\ref{recover20} now give
the assertion, since \(\mQ_0(A;B)=\MW(A/k)\).
\end{proof}

Return to the non-CM elliptic auxiliary factor of
Theorem~\ref{recover20}. For each intermediate field \(F\) of
\(L/k\) set \(r_F=\rk A(F)\). Write
\(\mathcal T=\{s\in G:s\ne1,\ s^2=1\}\).

\begin{proposition}[The remaining first-degree summands]\label{fullone20}
With \(B=\Res_{L/k}E_L\) as in Theorem~\ref{recover20},
\[
 \dim_\Q\mQ_1(A;B)
    =\left(1+\frac{|G|-1-|\mathcal T|}{2}\right)(r_L-r_k)
      +\sum_{s\in\mathcal T}(r_{L^{\langle s\rangle}}-r_k).
\]
Here \(L^{\langle s\rangle}\) is the fixed field of the
subgroup generated by \(s\). Involutions are counted individually,
including conjugate ones.
\end{proposition}
\begin{proof}
The coordinate curves and the diagonal curves on unordered
pairs of distinct coordinates, with all remaining coordinates
zero, form a permutation basis of \(P(B)_1\), as in
\cite[Lemma~7.2]{trans}. Indeed they are cut out by independent
coordinate and difference equations. For a pair \(g,t\), let
\(p_g,p_t\) be the corresponding projections to \(E\). The divisor
\[
    (p_g+p_t)^*[0]-p_g^*[0]-p_t^*[0]
\]
pairs with the corresponding diagonal by \(4-1-1=2\), and with
all other listed curves by zero. The coordinate pairings then
prove independence. The number of curves is \(|G|(|G|+1)/2\),
which equals the dimension by duality with symmetric divisor
classes and the symmetric matrix description.

For an orbit with stabilizer \(H_0\subseteq G\), taking diagonal
invariants in \(\MW(A/L)\otimes\Q[G/H_0]\) gives
\(\MW(A/L^{H_0})\) by taking the coefficient of \(H_0\).
Its inverse places the translate by \(g\) at \(gH_0\).
Passing to \(C(B)_1\) removes the constant line on each orbit,
so exactness of invariants subtracts \(r_k\) from each
contribution. There is one free coordinate orbit. Every pair
can be translated to \(\{1,s\}\) for some \(s\ne1\).
The only representatives of this form in its orbit are
\(\{1,s\}\) and \(\{1,s^{-1}\}\), according to which endpoint
is translated to the identity. The stabilizer is trivial unless
\(s\) is an involution, when it is \(\langle s\rangle\).
Summing proves the formula.
\end{proof}

\section{Products of abelian surfaces}\label{surfsec20}

Let \(B=\prod_{i=1}^r B_i\) with \(B_i/k\) abelian surfaces,
with no nonzero geometric homomorphisms between distinct
factors or from \(A\) to any factor. Let \(L/k\) be finite
Galois with group \(G\) trivializing the geometric rational
N\'eron--Severi spaces of the factors. There is no commutativity
assumption on \(G\). Put
\[
  N_i=\NS((B_i)_{\bar k})_\Q,\qquad
  V_i=N_i/N_i^G,\qquad M=\MW(A/L).
\]
For \(I\subseteq\{1,\ldots,r\}\) write
\(V_I=\bigotimes_{i\in I}V_i\), with \(V_\varnothing=\Q\).
For each nonempty \(J\subseteq I\) let \(E_{I,J}\) on \(V_I\)
be the average over \(g\in G\) acting by the same \(g\) on all
positions in \(J\) and by the identity elsewhere. Define
\[
      W_I=\ker\left(\sum_{\varnothing\ne J\subseteq I}E_{I,J}\right),
      \qquad W_\varnothing=\Q .
\]

\begin{proposition}[One kernel for each subset]\label{surface20}
Each \(W_I\) is a \(G\)-submodule for the total diagonal action.
For every \(d\ge0\) one has
\[
        \mQ_d(A;B)\simeq
             \bigoplus_{|I|=d}(M\otimes_\Q W_I)^G .
\]
\end{proposition}
\begin{proof}
The line bundle decomposition of Lemma~\ref{point20} implies
that \(L\) also trivializes \(\NS(B_{\bar k})_\Q\).
As in Theorem~\ref{sign20}, exterior product identifies \(P(B)\)
with the tensor product of the factor algebras. Surjectivity
uses the decomposition of symmetric divisors, and injectivity
follows by pairing with exterior products of intersection-dual
bases in complementary dimensions on each factor. The products
are compatible by coordinatewise addition.

On a surface the pure algebra consists of the origin line in
dimension zero, the space \(N_i\) in dimension one and the
fundamental line in dimension two. Quotienting by the ideal
generated by positive invariants from the individual factors
therefore leaves a tensor product of the algebras \(\Q\oplus V_i\)
with \(V_i\) in dimension one and \(V_i V_i=0\).
The remaining ideal is generated by all positive invariants
in this quotient, since each such invariant lifts to a
homogeneous invariant by averaging.

In this tensor product the summand \(V_I\) uses precisely
the positive positions in \(I\). Products vanish on overlapping
positions and otherwise concatenate tensors. The diagonal group
action preserves every such summand. Consequently the part of
the remaining ideal in \(V_I\) is
\[
       \sum_{\varnothing\ne J\subseteq I}
                 V_J^G\otimes V_{I\setminus J}
          =\sum_{\varnothing\ne J\subseteq I}\im E_{I,J},
\]
using the natural reordering of factors. Indeed the invariant
generator may first be split into its components by support,
and the multiplying factor must then have complementary support
inside \(I\).

Choose rational positive definite inner products on the \(V_i\)
and average each over \(G\). For their tensor product each
\(E_{I,J}\) is an orthogonal projector, since group inversion
preserves the average. Conjugating by the total diagonal action
also preserves the average. For \(v\in V_I\),
\[
     \left\langle v,\sum_J E_{I,J}v\right\rangle
                =\sum_J\|E_{I,J}v\|^2 ,
\]
with both sums over the nonempty subsets of \(I\). Hence the
kernel of the sum is the intersection of the kernels, the
orthogonal complement of the displayed ideal component. This
argument needs no pairwise commutation of the projectors.
The quotient map thus identifies \(W_I\) equivariantly with the
corresponding part of \(C(B)\). Theorem~\ref{mark20} gives the
claimed isomorphism.
\end{proof}

Now suppose \(G\) is elementary abelian of exponent two.
For a nontrivial sign character \(\chi\) let \(m_{i,\chi}\)
be the dimension of its eigenspace in \(N_i\).

\begin{corollary}[Sign multiplicities on surfaces]\label{surfsign20}
With the preceding assumptions,
\[
 \sum_{d\ge0}\dim_\Q\mQ_d(A;B)t^d
 =\sum_{I\subseteq\{1,\ldots,r\}}t^{|I|}
   \sum_{\substack{\chi_i\ne1\ (i\in I)\\
                  (\chi_i)_{i\in I}\ {\rm independent}}}
   \left(\prod_{i\in I}m_{i,\chi_i}\right)
    \rk A^{\prod_{i\in I}\chi_i}(k).
\]
The empty assignment contributes \(\rk A(k)\).
\end{corollary}
\begin{proof}
Choose a rational eigenbasis in each \(V_i\), possible because
commuting involutions are simultaneously diagonalizable over
\(\Q\). On a basis tensor in \(V_I\) carrying the indicated
characters, \(E_{I,J}\) acts by one if
\(\prod_{i\in J}\chi_i=1\) and zero otherwise, by character
averaging. The tensor belongs to \(W_I\) exactly when the
characters are independent. There are
\(\prod_{i\in I}m_{i,\chi_i}\) such tensors for a given
independent assignment. Pairing each with \(M\) and taking
invariants selects the twist rank by the descent argument in
Theorem~\ref{sign20}. Summing in Proposition~\ref{surface20}
proves the identity.
\end{proof}

\subsection{A nonabelian example from cubic fields}

Let \(F/k\) be a cubic extension with Galois closure \(L/k\)
of group \(S_3\). For \(1\le i\le r\) choose non-CM elliptic
curves \(E_i/k\) pairwise geometrically nonisogenous and with
no nonzero geometric maps from \(A\). Put
\[
 B_i=\ker\big(\Res_{F/k}(E_i)_F\longrightarrow E_i\big),
 \qquad B=\prod_{i=1}^r B_i ,
\]
where the arrow is addition on the three geometric factors.
It descends since addition is invariant under permutations.
Its geometric kernel is \(E_i^2\), by filling the third
coordinate with the negative sum of the other two. Thus
these are abelian surfaces satisfying the preceding hypotheses.

Write \(V\) for the plane of triples of rational numbers of sum
zero, with the permutation action of \(S_3\), and \(\varepsilon\)
for the sign representation. For a rational representation \(U\)
put \(m(U)=\dim_\Q(M\otimes U)^{S_3}\).

\begin{corollary}[Trace kernels of cubic restrictions]\label{cubicblocks20}
For this product of surfaces one has
\[
 \begin{aligned}
 \sum_{d\ge0}\dim_\Q\mQ_d(A;B)t^d
  ={}&\rk A(k)+r\,m(V)t\\
     &+\binom r2\big(m(V)+m(\varepsilon)\big)t^2
        +\binom r3 m(\varepsilon)t^3 .
 \end{aligned}
\]
In particular the degree is bounded independently of the number
of surfaces.
\end{corollary}
\begin{proof}
On each surface the rational space of geometric homomorphisms
from \(E_i\) is \(V\), since the three integer coefficients
sum to zero. The rational symmetric divisor classes are
quadratic forms on this space. Indeed in two independent
coordinates the Rosati description gives symmetric matrices,
and pullback by a change of coordinates acts by congruence.
Thus \(N_i\simeq\operatorname{Sym}^2(V^\vee)\).
The characters of the trivial, sign and plane representations
on the identity, a transposition and a three-cycle are
\((1,1,1),(1,-1,1),(2,0,-1)\). These representations are
absolutely irreducible and exhaustive by character orthogonality
and the sum of squares of their dimensions. The plane is
self-dual by its invariant inner product. The symmetric square
has character \((3,1,0)\), so \(N_i\simeq\Q\oplus V\)
and each \(V_i\simeq V\).

We compute the kernels in Proposition~\ref{surface20} in order
of the size of \(I\). Singletons give \(V\). The tensor square
decomposes as \(\Q\oplus\varepsilon\oplus V\), by the same
character table. Removing the invariant line leaves
\(\varepsilon\oplus V\). The tensor cube decomposes as
\(\Q\oplus\varepsilon\oplus V^{\oplus3}\). The three pair
invariant images are independent copies of \(V\).
To check this, extend scalars to the reals and choose an
orthonormal basis of the plane. The pair invariant tensor is
the sum of the two basis vectors each tensored with itself.
A relation among the three insertions would have coordinates
\[
      \delta_{ij}x_l+\delta_{il}y_j+\delta_{jl}z_i=0
       \qquad(i,j,l\in\{1,2\}),
\]
where \(\delta\) is the Kronecker symbol. Taking exactly two
indices equal in each possible position forces every coordinate
of \(x,y,z\) to vanish. Removing these three images and the
triple invariant line leaves only \(\varepsilon\).

Let \(w\) span this last kernel in \(V^{\otimes3}\).
In four positions the kernel lies in both
\(\Q w\otimes V\) and \(V\otimes\Q w\) by imposing the
conditions on the first and last three positions separately.
Contraction of the first position of \(w\) defines a nonzero
map \(V^\vee\to V^{\otimes2}\) with stable kernel since \(w\)
transforms by sign. Irreducibility makes its rank two. Hence
the same contraction on any nonzero tensor in \(\Q w\otimes V\)
has rank two, whereas in \(V\otimes\Q w\) it has rank at most
one. The intersection is zero. Imposing the conditions on
the first four positions also gives zero in each higher degree.
Counting supports now proves the formula.
\end{proof}

\subsection{Independent cubic fields}
Let \(k\) be any number field. Choose \(u_1,\ldots,u_r\in
k^\times\) independent modulo cubes, with fixed cube roots
\(\alpha_i\) in \(\bar k\). Put
\[
 K=k(\zeta),\quad L_0=k(\alpha_1,\ldots,\alpha_r),\quad
 L=K L_0,\qquad \zeta\ \text{a primitive cube root of unity}.
\]
Use the surfaces of Corollary~\ref{cubicblocks20} with
\(F_i=k(\alpha_i)\) on the \(i\)-th factor, now also allowing
cyclic cubic fields. Keep its hypotheses on the \(E_i\) and
\(A\). For \(0\ne a=(a_i)\in\F_3^r\) put
\[
 F_a=k\left(\prod_i\alpha_i^{\widetilde a_i}\right),
       \qquad s(a)=\#\{i:a_i\ne0\},
\]
using any integer lifts \(\widetilde a_i\). Changing lifts or
negating \(a\) does not change \(F_a\).

\begin{proposition}[A cubic rank formula]\label{cubicrank20}
For these surfaces,
\[
 \sum_{d\ge0}\dim_\Q\mQ_d(A;B)t^d
   =\rk A(k)+
     \sum_{[a]\in(\F_3^r\setminus\{0\})/\{\pm1\}}
         \big(\rk A(F_a)-\rk A(k)\big)t^{s(a)} .
\]
At \(t=1\) this is \(\rk A(L_0)\).
\end{proposition}
\begin{proof}
The classes remain independent over \(K\), since taking norms
of a prospective cube relation raises its class to the power
\([K:k]\) prime to three. By Kummer theory \(N=\Gal(L/K)\)
is \(\F_3^r\), with coordinates the exponents of \(\zeta\)
multiplying the roots. From \([L_0:k]\le3^r=[L:K]\)
we get equality and linear disjointness of \(L_0,K\) over \(k\).
Thus \(G=N\rtimes T\) for \(T=\Gal(L/L_0)\simeq\Gal(K/k)\).
If present, its nonidentity element acts by inversion on \(N\).

The action on the three embeddings of \(F_i\) is by the
\(i\)-th translation coordinate and the action of \(T\).
As in Corollary~\ref{cubicblocks20}, the geometric symmetric
divisor classes on the surface form the symmetric square
of the dual permutation plane. This description restricts
from \(S_3\) to its cyclic subgroup of order three as well.
The plane has no fixed vectors for translations, so
\(V_i\) of Proposition~\ref{surface20} is exactly the plane.

Over \(\mathbb C\) the two \(N\)-characters of the plane are
the opposite nonzero characters in coordinate \(i\). Identify
a vector \(a\) with the character \(v\mapsto\zeta^{a\cdot v}\),
fixing an embedding into \(\mathbb C\). For any nonempty
support \(I\), \(V_I\) therefore has all characters of exact
support \(I\), once each. None is trivial. The same applies on
each nonempty subset of \(I\), so every partial averaging
operator on this support is zero. Hence \(W_I=V_I\).

Group the characters into pairs \(a,-a\). Each pair gives the
complexification of the rational plane \(U_a\) of the three
embeddings of \(F_a\). Indeed translations on the embeddings
are given by \(a\cdot v\). If \(T\ne1\), its involution
interchanges the character lines, so choosing a vector and
its image under the involution identifies the two actions.
If \(T=1\), the characters already determine the representation.
For computing invariant dimensions the decomposition over
\(\mathbb C\) suffices since the averaging operator has the
same rank after extension of scalars. The permutation module
on the embeddings is \(\Q\oplus U_a\). Tensoring it with
\(\MW(A/L)\) and taking invariants gives \(\MW(A/F_a)\)
by evaluation at the inclusion embedding. Removing the trivial
line gives precisely the rank difference in the statement.

Finally \(G/T\) identifies with \(N\) with its translations
and the action of \(T\). Its Fourier basis contains the
constant line and each of the above pairs once. The same
evaluation argument yields the assertion at one.
\end{proof}

\begin{corollary}[Prescribing lower bounds over any number field]\label{cubictop20}
Let \(A/k\) be any elliptic curve. For every ordered basis
\(a^{(1)},\ldots,a^{(r)}\) of \(\F_3^r\) there are infinitely
many choices with distinct \(L\) for which
\[
   \dim_\Q\mQ_d(A;B)\ \ge\
              \#\{j:s(a^{(j)})=d\}\qquad (1\le d\le r).
\]
In particular the dimension in degree \(r\) can be at least
\(r\), or one can obtain nonzero classes in all degrees one
through \(r\) simultaneously, using \(r\) surfaces.
\end{corollary}
\begin{proof}
Dokchitser \cite[Theorem~1]{dok} proves that \(A\) gains
rank in infinitely many cubic extensions obtained by adjoining
a cube root. We use this result only for existence. Choose
\(r\) independent classes \(w_j\) giving such gains. This
is possible inductively since the span of finitely many classes
is finite and each class gives at most three embedded fields.
At every new construction we can also avoid the finite list
of cubic subfields in the previous Galois fields. Conjugate
choices of a cube root give equal ranks by transport over \(k\).

The matrix with rows \(a^{(j)}\) is invertible modulo three.
Use its inverse on the column of classes \(w_j\) to define
the classes of the \(u_i\), written additively modulo cubes.
They are independent. The field \(F_{a^{(j)}}\) is generated
by a cube root of a representative of \(w_j\), so its rank
increment is positive. Proposition~\ref{cubicrank20} gives
the claim since distinct basis rows give distinct pairs and
all terms are nonnegative. For the first application take the
all-ones row and the \(r-1\) rows obtained by negating one
entry in positions \(2,\ldots,r\). Subtracting the first row
proves independence. For the second use the triangular basis
whose rows have initial strings of ones of lengths \(1,\ldots,r\),
followed by zeros.
\end{proof}

When \(\zeta\in k\), the two nontrivial characters on each
cyclic cubic have equal multiplicities by rationality. Every
positive increment in the preceding proof is then at least
two and the displayed lower bounds double.

\paragraph{An explicit source of the growing classes.}
For \(k=\Q\) and \(A:y^2+y=x^3-1\) one can also construct
the inputs \(w_j\) of Corollary~\ref{cubictop20} directly.
Write \(w(t)=t^2+t+1\). We can choose \(r\) positive integers
\(t_j\), arbitrarily large, with the \(w(t_j)\) independent
modulo cubes. Given previously used values, choose a large
multiple \(b\) of three and of all their prime divisors.
Any prime \(q\) dividing \(w(b)>1\) is outside this list and different
from three. The root modulo this prime is simple since the discriminant
is \(-3\). Choose \(t_j\equiv b\bmod q\) avoiding the unique
root lift modulo \(q^2\). Then \(v_q(w(t_j))=1\), proving
independence by working backwards through the choices.
Avoiding also the primes of previous constructions gives
distinct splitting fields, since the new cubic is ramified
at this prime by Eisenstein and the old splitting fields
are unramified outside three and the primes of their radicands.

The point \(P_j=(\sqrt[3]{w(t_j)},t_j)\) lies on \(A\).
In fact the torsion group over \(F=\Q(\sqrt[3]{w(t_j)})\)
is trivial. The integer \(w(t_j)\) is odd, so its cube root
has a lift in \(\Q_2\) by Hensel's lemma at one. This embeds
\(F\) into \(\Q_2\). There is no point of order two there:
its abscissa would satisfy \(x^3=3/4\), impossible by valuation.
The equation has discriminant \(-243\) and good reduction at
two with three points on the reduced curve, so odd torsion
has order dividing three by injectivity of reduction on it.
After completing the square, the curve has equation
\(Y^2=x^3-3/4\). At a nonzero point of order three the
tangent formula gives \(x(2P)=x(P)\), hence
\(9x^4=12x(x^3-3/4)\). Thus \(x=0\) or \(x^3=3\).
The first is impossible in the chosen real embedding. The
second would give \(F=\Q(\sqrt[3]3)\), impossible because
\(F\) is ramified at \(q\ne3\), whereas the discriminant
of \(X^3-3\) is supported at three.

A conjugate of \(P_j\) is obtained by multiplying the abscissa
by \(\zeta\). This automorphism fixes the origin and hence is
a group homomorphism. Its difference from the identity is a
nonzero endomorphism with finite kernel, so the difference
of the two points is nontorsion. The vector of \(P_j\) cannot
belong to \(\MW(A/\Q)\). Taking \(w_j=w(t_j)\) supplies
the required gains without any large-height proviso.

More generally the lower bounds of Corollary~\ref{cubictop20}
also hold for every marked abelian variety admitting a nonzero
\(k\)-homomorphism from an elliptic curve over \(k\).
An increment in rank of that curve survives under the map:
its kernel is finite, so it is injective on point vectors.
If the image vector is fixed over \(k\), injectivity and
equivariance imply that the original vector is fixed too.
Apply the same independent-class construction to this curve.

\section{Common geometric factors and integral transfers}\label{sharedproof21}

Here \(Y=A\times B\) is arbitrary, with \(g=\dim Y\). Take
\(L/k\) finite Galois so that all geometric N\'eron--Severi
classes on \(Y^2\) have divisor representatives over \(L\).
Such a field exists by finite generation. Again write
\(G=\Gal(L/k)\). Denote by \(P_{d,e}\) the subspace of
\(P(Y)_d\) on which \(([2]_A\times1_B)_*\) acts by \(2^e\).
Write \(U_d=P_{d,1}\), \(M_A=\MW(A/L)\), \(M_B=\MW(B/L)\).
All out-of-range indices give zero.

\begin{lemma}[Partial degrees zero and one]\label{partials21}
All partial degrees \(e\) on \(P(Y)\) are nonnegative.
Identifying cycles on \(B\) with their pushforward along
\(b\mapsto(0,b)\), we have
\[
 P_{d,0}=P(B)_d,\qquad
 U_1\simeq\operatorname{Hom}_{\bar k}(A,B^\vee)_\Q^\vee,
 \qquad U_d=U_1*P(B)_{d-1}.
\]
The last equality denotes a span of products.
\end{lemma}
\begin{proof}
By \cite[Theorem~2]{kahn}, weight zero is generated under
Pontryagin product by weight-zero curves and the unit.
The intersection pairing of Section~\ref{background}
identifies the curve space with the dual of the symmetric
divisor space. By the projection formula partial pushforward
is dual to partial pullback. A divisor class splits into the
two restrictions to the axes and a class trivial on the axes.
The latter determines the morphism from \(A\) to \(B^\vee\)
by restriction to fibers over \(A\), and conversely comes
from the normalized Poincar\'e bundle by pullback along
this morphism times the identity. These constructions are
inverse by the universal property of the rigidified Picard
variety. The mixed part of \(\operatorname{Pic}^0(Y)\) is
zero, so the description passes to N\'eron--Severi classes.
The pullback eigenvalues are respectively four on the \(A\)
part, one on the \(B\) part and two on the mixed part.
The curves pushed from \(B\) pair perfectly with the second
part and annihilate the others. Since partial degrees add
under Pontryagin product, a monomial of partial degree one
contains exactly one mixed curve and all other curves come
from \(B\). This proves the assertions.
\end{proof}

For \(d\ge0\) form the rational spaces
\[
\begin{split}
 S_{d,1}&=\big((M_A\otimes P_{d,0})\oplus(M_B\otimes U_d)\big)^G,\\
 S_{d,0}&=(M_B\otimes P_{d,0})^G,\\
 Z_d&=\sum_{i=1}^d\big(P_{i,0}^G*S_{d-i,1}
                      + U_i^G*S_{d-i,0}\big)\ \subseteq S_{d,1}.
\end{split}
\]
Products in this formula act on the cycle entry. For a
point vector \(m\) embedded on its axis, send \(m\otimes x\)
to \(\ell(m)*x\), where \(\ell\) is the logarithm of
Lemma~\ref{point20}. Denote this map by \(\Psi\).
Choose a basis \(R_j\) of the span of symmetric divisor products
in codimension \(g+d\) on \(Y_{\bar k}^2\), using the first
projection as source. Define the finite linear test
\[
 \Theta_d(v)=
 \left(\operatorname{Alb}_Y\big((R_j)_*\Psi(v)\big)\right)_j
 \quad\text{in}\quad \bigoplus_j\MW(Y/L).
\]
The Albanese map takes the sum of the points with multiplicities,
using the origin as base point.

\begin{proposition}[All relations with a common factor]\label{shared21}
For arbitrary \(A,B\) we have
\[
 \mQ_d(A;B)\simeq \Theta_d(S_{d,1})/\Theta_d(Z_d).
\]
In particular its dimension is the difference of two matrix
ranks on point spaces. The isomorphism is independent of the
test basis via the quotient on the left.
\end{proposition}
\begin{proof}
The geometric weight-one space is generated by one point
logarithm times a weight-zero cycle, by the generation theorem
used above and the decomposition of a point into its weights.
The logarithm is additive, so it splits along the two axes
with partial degrees one and zero. Lemma~\ref{partials21}
leaves precisely the indicated two types in partial degree
one and just the \(B\)-point type in partial degree zero.
To descend a preimage of an invariant vector, first work in
a finite Galois field of definition containing \(L\), average
over the subgroup fixing \(L\), then over \(G\). The first
average acts only on points and gives rationalized \(L\)-points
by the trace. Thus \(\Psi\) maps the two displayed source spaces
onto the respective parts of \(R_{d,1}(Y)\).
Every product in the square of the augmentation ideal of
total weight one has a weight-zero factor of positive dimension.
Partial degrees are nonnegative, so precisely the two
distributions in \(Z_d\) occur. The factors must descend
separately. The product subspace is therefore \(\Psi(Z_d)\).

We give the test argument explicitly, following the splitting
of the point presentation in \cite[Sections~6--8]{trans}.
For a basis \(x_i\) of \(P(Y)_d\) use the row \(T\) of
correspondences \(T_i=\delta^*x_i\) in codimension \(g-d\),
where \(\delta(y,z)=z-y\). The substitution
\((y,z)=(y,y+w)\) shows that \(T_i\) sends a zero-cycle \(z_0\)
to \(z_0*x_i\). In the numerical Lefschetz category the row,
with a Tate twist on the target, admits a column \(W\)
satisfying \(TWT=T\). Indeed, split off the kernel and image by
semisimplicity \cite[Theorem~3]{kahn} and invert the induced
isomorphism on a complement. The entries of \(W\) have
codimension \(g+d\). The weight-zero lifting of numerical
Lefschetz correspondences \cite[Lemma~2.4 and Theorem~4]{kahn}
respects composition, so the identity holds in rational
Chow with the same \(T\). Each lifted entry is a linear
combination of the \(R_j\).

For \(z\) of dimension \(d\) and weight one in the divisor
algebra, the zero-cycle \((R_j)_*z\) has weight one. Indeed
it is the pushforward of \(p_1^*z\cdot R_j\) along the second
projection, with \(p_1\) the first projection. Flat pullback
here preserves weight, intersection adds weights, and
pushforward along a homomorphism commutes with simultaneous
multiplication. All these operations preserve divisor algebras
by \cite[Theorem~1]{kahn}. Thus Lemma~\ref{point20} detects
this zero-cycle by its Albanese image. If \(\Theta_d(v)=0\),
we obtain \(W_*\Psi(v)=0\). Since \(\Psi(v)\) is in the
image of the row, \(TWT=T\) gives \(\Psi(v)=0\).
The converse is immediate. All tests are defined over \(L\)
by the choice of field, and rational restriction to the
algebraic closure is injective by transfer. This proves the
formula. Matrix entries can also be evaluated by applying
\(R_jT_i\) to a point minus the origin and taking its Albanese
image, since other weights are killed by that map.
\end{proof}

The use of a finite list of tests is related to the distinction
between finding generators and recognizing the span of their
images in \cite{hodge21,cycles21}. Here the splitting is needed
in Chow. A test on cohomology alone would lose the point
logarithms, which are homologically trivial.

\begin{corollary}[An extra quadratic twist]\label{sharedexample21}
Let \(E/k\) be a non-CM elliptic curve, \(\chi\) a nontrivial
quadratic character and \(F/k\) an elliptic curve geometrically
nonisogenous to \(E\). Then
\[
     \mQ_1(E;E^\chi\times F)\simeq\MW(F^\chi/k).
\]
\end{corollary}
\begin{proof}
Put \(S=E\times E^\chi\). The curves from the two axes of
\(B=E^\chi\times F\) span \(P(B)_1\) and both descend.
The mixed curve space \(U_1\) is a line of character \(\chi\)
supported on \(S\times\{0\}\), so has no fixed vectors.
Consequently the entire \(M_E\)-term is a product. The term
from \(M_{E^\chi}*U_1\) is supported on the same surface.
There it is a divisor of weight one, hence in
\(\operatorname{Pic}^0(S)_\Q\). Partial pushforward eigenvalue
two selects the pullbacks from \(E\), since the pullbacks
from \(E^\chi\) have eigenvalue four. The invariant part is
therefore already a product of a rational point logarithm on
\(E\) and the second axis.

The remaining term consists of exterior products of a generator
of \(U_1\) with logarithms on \(F\). Intersect on \(S\) with
a dual mixed divisor of pairing one and push to \(F\). This
recovers these logarithms. On the product term supported on
\(S\) the degree on \(S\) vanishes by weight, and on the
other product term a divisor meets a zero-cycle on \(S\),
giving zero. The test thus proves injectivity modulo all
products. Taking invariants of \(U_1\otimes M_F\) gives the
claimed twist, after fixing the geometric twist identification.
\end{proof}

\subsection{The lattice obtained by projection}
For \(0\le d<g\) let \(\pi_d\) project a dimension-\(d\)
class in the transferred algebra first to weight one and
partial degree one, then to \(\mQ_d(A;B)\). Let \(\Lambda_d\)
be the additive subgroup generated by these projections of
transfers of intersections of integral divisors from all finite
extensions. This specifies an integral structure inside a
rational space. Torsion of the original Chow group is discarded.

For a geometric N\'eron--Severi class \(\lambda\) write
\(\lambda^+=(D+[-1]^*D)/2\) in additive divisor notation,
using any representative \(D\). This is independent of \(D\).
For every subgroup \(H\le G\), put \(K=L^H\). Let \(J_d\)
be generated, as \(H\) varies, by the images under \(\pi_d\) of
\[
 \sum_{\sigma\in G/H}\sigma\left(
    z\cdot\lambda_1^+\cdots\lambda_{g-d-1}^+\right),
 \quad z\in Y^\vee(K),\quad \lambda_i\in\NS(Y_{\bar k})^H .
\]
Here \(z\) represents a line bundle rigidified at the origin.
The orbit sum is a rational Chow class over \(k\) by descent.

\begin{proposition}[Denominators and descent]\label{lattice21}
Both groups are full lattices and
\[
                \gcd(|G|,2^{g-d-1})J_d\ \subseteq\ \Lambda_d\
                       \subseteq\ \tfrac12 J_d .
\]
Thus the lattices agree locally at every odd prime.
For each \(K=L^H\), take a basis of the image of
\(\operatorname{Pic}(Y_K)\to\NS(Y_{\bar k})^H\)
and choose integral lifts. The quotient
\((\Lambda_d+J_d)/J_d\) is generated by the projections
modulo \(J_d\) of transfers of products of \(g-d\) such
lifts over each \(K\), allowing repetitions.

If every fixed class for each \(H\) has a divisor representative
over \(L^H\), one may replace the left side by \(J_d\).
In that case \(\Lambda_d\) is generated exactly by \(J_d\)
and the projections of the transfers from \(L^H\) of all
products of \(g-d\) chosen lifts of basis classes of the fixed
N\'eron--Severi groups, allowing repetitions. If symmetric
integral lifts exist for every such basis, then
\(\Lambda_d=J_d\).
\end{proposition}
\begin{proof}
There are finitely many subgroups. Finite generation of
N\'eron--Severi and Mordell--Weil groups and multilinearity
make \(J_d\) finitely generated. For its lower inclusion use
integral representatives over \(L\) for all the \(\lambda_i\).
In the presence of \(z\) of weight one, only the symmetric
parts of those representatives contribute. Transfer from
\(L\) thus produces \(|H|\) times the displayed generator.
Also
\(D+[-1]^*D\) is independent of the representative in the
integral Picard group since inversion negates algebraically
trivial bundles. For a fixed class this bundle thus descends
to \(K\): rigidify at the origin, so the normalized descent
isomorphisms are unique and obey the cocycle condition.
It represents \(2\lambda^+\). Using these \(g-d-1\)
bundles over \(K\) yields the power of two in the lower
bound, which combines with \(|G|\) by B\'ezout.
With representatives over \(K\), transfer from \(K\) gives
the generator itself.

For the upper inclusion consider divisors \(D_i\) over a finite
extension \(F/k\), put \(K=F\cap L\), and let \(H=\Gal(L/K)\).
Their classes \(\lambda_i\) are \(H\)-invariant because the
absolute Galois group of \(F\) maps onto \(H\). Write
\(D_i=\lambda_i^++D_i^-\), where \(2D_i^-=D_i-[-1]^*D_i\)
belongs to \(Y^\vee(F)\). Weight one selects exactly one
minus part. On summing over the embeddings above \(K\),
the plus parts stay fixed and each \(2D_i^-\) gives an
integral trace in \(Y^\vee(K)\). The remaining sum is over
\(G/H\). This proves the upper inclusion. The rational span
of the transfers projects onto the entire quotient by
definition, proving fullness.

Put \(n=[F:K]\). If \(n\) is even, then
\(\operatorname{Tr}_{F/K}(D_i^-)=\operatorname{Tr}_{F/K}(D_i)
 -n\lambda_i^+\) is represented by an integral algebraically
trivial bundle over \(K\), using the descended doubles.
The projection lies in \(J_d\). For odd \(n\), the class
\(\operatorname{Tr}_{F/K}(D_i)-(n-1)\lambda_i^+\)
is an integral lift of \(\lambda_i\) over \(K\). Thus in the
odd case, or whenever all classes lift, expand every \(D_i\) as
an integral sum of those lifts plus an element of \(Y^\vee(F)\).
Two such latter entries give weight at least two. A single
one gives a generator of \(J_d\) after trace, and a product
of lifts alone contributes \([F:K]\) times the indicated
transfer. Conversely each listed product is an actual
transfer. For symmetric lifts its projection vanishes.
\end{proof}

\section{A subfield profile in arbitrary degrees}\label{coordinateproof21}

Let \(F_1,\ldots,F_r\) be finite separable extensions of \(k\)
in a common finite Galois extension \(L/k\), initially with
no disjointness requirement. Put \(G=\Gal(L/k)\),
\(n_i=[F_i:k]\), \(\Omega_i=\operatorname{Hom}_k(F_i,L)\).
Take \(E_i/k\) as in Theorem~\ref{sign20} with the same
geometric nonisogeny assumptions and put
\(B_i=\Res_{F_i/k}(E_i)_{F_i}\), \(B=\prod_iB_i\). In this
section \(A\) and \(B\) have no common geometric factor.
For \(I\subseteq\{1,\ldots,r\}\), let
\(\Omega_I=\prod_{i\in I}\Omega_i\) and
\(F_I\) be the compositum of the indicated fields, using
a singleton and \(k\) for the two empty conventions.
The coordinate space for \(I\) means the span of exterior
products of one coordinate curve from each \(B_i\) for
\(i\in I\), with the origin in every other position.
It occurs in degree \(|I|\).

For a \(G\)-set \(\Omega\) and \(G\)-module \(M\), denote
equivariant functions by \(\operatorname{Map}_G(\Omega,M)\).
Use point lattices \(M_\Z(K)=A(K)/A(K)_{\rm tors}\).
Let \(H_I\) be the direct sum, over orbit representatives
\(\omega\in\Omega_I\), of \(M_\Z(L^{G_\omega})\), where
\(G_\omega\) is the stabilizer. We regard it as a subgroup of
\(\operatorname{Map}_G(\Omega_I,M_\Z(L))\) by transport.
Points fixed only up to torsion are not automatically in \(H_I\).
For \(\varnothing\ne J\subseteq I\) and an orbit \(O\) in
\(\Omega_J\), let
\[
  u_{J,O}:H_{I\setminus J}\to H_I,\qquad
  h\longmapsto \big(\omega\mapsto
                  {\bf1}_O(\omega_J)h(\omega_{I\setminus J})\big).
\]
These maps preserve the specified field-of-definition condition
because stabilizers can only decrease on adding coordinates.
Define
\[
          D_I=H_I\Big/\sum_{J,O}\im u_{J,O}.
\]

\begin{proposition}[Integral coordinate presentation]\label{coordinate21}
The spaces \(D_I\otimes\Q\) are simultaneous direct summands
of \(\mQ_{|I|}(A;B)\), indexed by the multidegrees.
Let \(A\) be a product over \(k\) of elliptic curves.
Put \(c_I=\prod_{i\in I}(n_i-1)!\prod_{i\notin I} n_i!\).
Writing \(D_I^{\rm fr}\) for the torsion-free quotient, we have
\[
 c_I D_I^{\rm fr}\subseteq
   \operatorname{pr}_I\Lambda_{|I|}\subseteq D_I^{\rm fr}.
\]
The left factor can be omitted if the stabilizer of each
tuple fixes all unused geometric coordinates. For the lattice
also allowing transfers of the coordinate cycles themselves
and their exterior products with point differences, the
unsaturated quotient by the projected products of pure and
marked generators is exactly \(D_I\), for every \(A\).
Here pure means weight zero and partial degree zero, and
marked means weight one and partial degree one. We take
these components before forming products.
\end{proposition}
\begin{proof}
Since the \(B_i\) are pairwise geometrically orthogonal, their
weight-zero algebra is the tensor product of the separate
algebras as in Theorem~\ref{sign20}. On dimension one of each
block, intersection against the origin divisor of a single
coordinate followed by degree extracts that coordinate. Indeed
on the corresponding axis it has degree one and on every other
axis the pullback line bundle is trivial. This gives a
\(G\)-equivariant retraction to the permutation subspace.
Use the tensor product of these maps in the indicated
multidegree and zero on other multidegrees. A Pontryagin
product contributing to that multidegree splits the active
coordinates into disjoint sets, since dimensions add.
Consequently its projection is the external product of the
two projections. In Theorem~\ref{mark20} before division by
products we obtain the rationalizations of \(H_I\), and for
the pure terms we obtain functions constant on each orbit.
The image of the product subspace is exactly the span of
the maps \(u_{J,O}\), and the coordinate inclusions carry these
images back into products. This gives the rational splitting.

For the integral assertion choose a tuple \(\omega\). Over
its fixed field intersect an actual transferred cycle with
the origin divisors of the chosen coordinates and push the
zero-cycle to \(A\), then apply the Albanese map. This gives
an actual point there. The operation extracts precisely
the required marked component: the test divisors have weight
zero and are pulled from \(B\), pushing to \(A\) commutes with
partial multiplication, and Albanese on zero-cycles kills
all weights except one. More explicitly, on the \(B\) blocks
doubling the \(i\)-th block scales the test divisor by four
if \(i\in I\) and leaves the other divisors fixed. By the
projection formula only multidegree \(I\) survives on
the marked part. For pure terms take the degree instead.
This gives integral values on each orbit. No choice of a
rational projector introduces denominators in these values.

Conversely the coordinate cycle indexed by \(\omega\) is
defined over its fixed field. Its unused geometric
coordinates in each block form a stable set of size \(m_i\),
equal to \(n_i-1\) or \(n_i\). The sum of the corresponding
origin divisors descends. Its \(m_i\)-th intersection power
equals \(m_i!\) times the simultaneous origin condition:
each square vanishes by pullback from a curve. For \(m_i=0\)
use the unit for intersection. Thus \(c_I\) times the desired
coordinate cycle is an integral divisor product. If all
coordinates are individually fixed, use the distinct divisors
directly. For a product of elliptic curves a point and the
origin are themselves intersections of integral divisors
over their field of definition. Transfer of their difference
times the coordinate class, with the indicated multiplier,
sums over the tuple orbit once. This gives the lower bound.
Without the multiplier the same argument for the enlarged
list realizes all of \(H_I\) and all integral orbit indicators
for every subset. Since their products project by the maps
\(u_{J,O}\), the last assertion follows. In particular one
must distinguish a fixed product of geometric divisors from
a product of individually descended divisors.
\end{proof}

Here Proposition~\ref{lattice21} also gives \(\Lambda_d=J_d\)
for the whole product if all fixed N\'eron--Severi classes on
\(A\) admit symmetric integral lifts over all intermediate
fields, for instance for an elliptic \(A\). Indeed on a power of
a non-CM elliptic curve the product principal polarization
identifies N\'eron--Severi classes with symmetric integral
matrices. The diagonal generators lift by the origin divisors.
For an off-diagonal pair take the pullback of the origin by
the sum of the two coordinates minus both origin divisors.
These classes realize the elementary symmetric matrices and
the lifts are permuted with the indices. Their orbit sums
descend as symmetric integral divisors. There are no mixed
classes between different blocks or between \(A\) and \(B\).

\begin{proposition}[The subfield polynomial]\label{mobius21}
Suppose \([F_{\{1,\ldots,r\}}:k]=\prod_i n_i\). Then
\[
\begin{split}
 D_I&=M_\Z(F_I)\Big/\sum_{i\in I}M_\Z(F_{I\setminus\{i\}}),\\
 d_I:=\rk D_I&=\sum_{J\subseteq I}(-1)^{|I|-|J|}\rk A(F_J),\\
 \sum_I d_I t^{|I|}&=\sum_J\rk A(F_J)t^{|J|}(1-t)^{r-|J|}.
\end{split}
\]
In particular all coefficients on the left are nonnegative,
and evaluation at one recovers the rank over the compositum.
For nonempty \(I\) the torsion in \(D_I\) is killed by
\(n_I=\prod_{i\in I}n_i\). If \(A(L)[n_I]=0\), it is killed
by \(n_I/\operatorname{lcm}_{i\in I}n_i\).
\end{proposition}
\begin{proof}
The embeddings of every \(F_I\) are all the possible tuples
of embeddings of its constituent fields, since the injection
into the product is bijective by degree. Hence each tuple
set is transitive. The orbit indicators are constant, and
omitting one index at a time suffices for the sum of images.
This proves the first formula.

On functions on \(\Omega_I\) let \(T_i\) sum over the
\(i\)-th coordinate, repeating the result along that coordinate.
These are commuting integral operators on \(H_I\), since
at the inclusion embedding this is the field trace of a point
to \(F_{I\setminus\{i\}}\). Over \(\Q\) the operators
\(e_i=T_i/n_i\) are commuting projectors onto the subspaces
from those smaller fields. The quotient is identified with
the image of \(\prod_{i\in I}(1-e_i)\). In its trace expansion
the product of the averages for indices outside \(J\)
projects onto the functions factoring through \(\Omega_J\),
of dimension \(\rk A(F_J)\). This proves the second identity.
Summing and using the binomial theorem gives the third.

For a torsion class choose a lift \(x\in H_I\). The product
\(\prod_{i\in I}(n_i-T_i)\) kills \(x\) rationally and hence
integrally in the torsion-free group \(H_I\). Modulo smaller
fields this product equals \(n_I\). If \(A(L)[n_I]=0\), fix
\(j\in I\) and omit its factor in this product. The resulting
element \(y\) belongs rationally to the smaller field omitting
\(j\), since \(T_jy=n_jy\). The last equality gives a point
over that smaller field representing \(n_jy\) modulo torsion.
Multiplication by \(n_j\) is invertible on the torsion of
\(A(L)\), so adjust the representative of \(y\) by torsion
to obtain this equality on points. Its \(n_j\)-division
point in \(A(L)\) is unique and fixed by the subgroup fixing
the smaller field. Thus \(y\) already comes from that field.
Each \(n_I/n_j\) kills the class, giving the stated gcd.
\end{proof}

\subsection{Trace kernels for arbitrary separable extensions}

Keep \(\Omega_i,E_i,G\) as above, with \(n_i\ge2\), but
replace the auxiliary product by \(B^\circ=\prod_i B_i^\circ\)
where \(B_i^\circ\) is the kernel of the sum map \(B_i\to E_i\).
For an unordered pair \(\omega\) of distinct elements in
\(\Omega_i\), let \(K_\omega=L^{G_\omega}\), where the
stabilizer may exchange the two entries. Write
\(\Delta_i\) for this set of pairs.

\begin{proposition}[Pair fields and mixed differences]\label{pairs21}
For all extension degrees and intersections,
\[
 \dim\mQ_1(A;B^\circ)=
 \sum_i\sum_{\omega\in G\backslash\Delta_i}
                 \big(\rk A(K_\omega)-\rk A(k)\big),
\]
where one representative is used per orbit. In every
multidegree with entries zero or one, the whole rational
quotient has the presentation of
Proposition~\ref{coordinate21} with \(\Omega_i\) replaced
by \(\Delta_i\).

If the \(F_i\) are jointly linearly disjoint and all
\(n_i\ge3\), the multidegree with ones on \(I\) and zeros
elsewhere contains a direct summand of dimension \(d_I\)
from Proposition~\ref{mobius21}. In particular
\[
  \sum_d\dim\mQ_d(A;B^\circ)t^d
   \ \ge_{\rm coeff}\ \sum_I d_I t^{|I|},
\]
where the inequality is coefficient by coefficient. For
degrees all equal to three it is equality.
\end{proposition}
\begin{proof}
The kernel is geometrically \(E_i^{n_i-1}\), by eliminating
one coordinate. Let \(V_i\) be the augmentation subspace
of \(\Q[\Omega_i]\), consisting of vectors whose coefficients
sum to zero. Its symmetric square is the curve space in the
kernel, by the matrix description and the perfect pairing.
A permutation basis of this symmetric square consists of
\((e_x-e_y)^{\otimes2}\) for \(\{x,y\}\in\Delta_i\),
with \(e_x\) the coordinate vectors. The off-diagonal entries
prove independence, and the dimensions agree.
The first assertion now follows by evaluation on orbits,
subtracting the constant line per orbit. In a multidegree
with entries zero or one every product relation comes from
a disjoint partition of the active slots. The same proof as
in Proposition~\ref{coordinate21} therefore works rationally
using the pair basis. This argument needs no integral
statement about the pairing.

For \(n_i\ge3\) the map \(e_x\mapsto\sum_{y\ne x}[\{x,y\}]\)
into the pair module is injective. Indeed \(b_x+b_y=0\)
for all distinct \(x,y\) forces all coefficients to vanish
by using three distinct indices. Restrict to \(V_i\) and
choose an equivariant retraction by averaging. For any
nonempty subset \(J\), the tensor product of the \(V_i\)
on \(J\) has no invariants: it sits in the permutation
module on \(\Omega_J\), whose only fixed line by disjointness
is the constant vector, orthogonal to that tensor product.
Thus projection onto \(\bigotimes_{i\in I}V_i\) kills the
ideal generated by every positive invariant in the indicated
multidegree. This makes the projected space a summand of the
coinvariant algebra. Pairing with the point module gives
exactly the dimension \(d_I\), by taking the complementary
averages of Proposition~\ref{mobius21}. For degree three the
incidence map is an isomorphism and its complementary trivial
line is killed. Each block is a surface with invariant top
class, leaving no other multidegrees. This gives equality.
\end{proof}

For example, if \(F/k\) has degree \(n\) and full symmetric
Galois group in its action on embeddings, the answer in
degree one is the rank increment of a single field of
degree \(\binom n2\). For \(n=5\) it is the increment of
a degree-ten field and contains the quintic increment. No
assumption that the quintic is pure is involved.

\section{Prime degree and all homogeneous components}\label{primeproof21}

Let \(p\) be an odd prime, \(u_1,\ldots,u_r\in k^\times\)
independent modulo \(p\)-th powers, with chosen roots
\(\alpha_i^p=u_i\) and \(r\ge1\). Set
\[
 K=k(\zeta_p),\quad L_0=k(\alpha_1,\ldots,\alpha_r),
 \quad L=KL_0,\quad F_i=k(\alpha_i)
\]
for a primitive \(p\)-th root of unity \(\zeta_p\). Put
\(G=\Gal(L/k),\ N=\Gal(L/K),\ T=\Gal(L/L_0)\).
Taking norms proves independence over \(K\)
since \([K:k]\) divides \(p-1\). Kummer theory gives
\(N=\F_p^r\) using the multipliers of the \(\alpha_i\), and
the degree argument of Proposition~\ref{cubicrank20} gives
\[
 G=N\rtimes T,\qquad T\simeq\Gal(K/k)\ \subseteq\ \F_p^\times .
\]
The action of \(T\) on \(N\) is by scalar multiplication.
For \(a\in\F_p^r\setminus\{0\}\) write \(I(a)=\{i:a_i\ne0\}\)
and \(F_a=k(\prod_i\alpha_i^{\widetilde a_i})\), with integral
lifts. This field depends only on the line \([a]\), since
raising a chosen root to an exponent prime to \(p\) does not
change the generated field. Define
\(\delta_a=\rk A(F_a)-\rk A(k)\).

Choose non-CM elliptic curves \(E_i/k\), pairwise geometrically
nonisogenous and with no nonzero geometric homomorphism from
\(A\). Use \(B_i=\ker(\Res_{F_i/k}(E_i)_{F_i}\to E_i)\)
for the sum map and \(B=\prod_i B_i\). The geometric kernel
is isomorphic to \(E_i^{p-1}\) by eliminating one coordinate.
Hence \(L\) trivializes the N\'eron--Severi action on \(B\).
Let \(P_i=P(B_i)\). The tensor product argument in the proof
of Theorem~\ref{sign20} gives \(P(B)=\bigotimes_iP_i\).
For \(N_i\) the \(i\)-th translation group of order \(p\), set
\[
 D_i=P_i^{N_i},\quad D=\bigotimes_iD_i,\quad
 D'=D/(D^T_{>0}*D).
\]
Write \(U_{a,d}\) for the character-\(a\) space of
\(C(B)_d\otimes\mathbb C\) under \(N\), where the character
is \(v\mapsto\zeta_p^{a\cdot v}\) under a fixed embedding.
For nonempty \(I\) let \(w_I(t)=\sum_d\dim_{\mathbb C}
U_{a,d}\,t^d\) for any \(a\) with \(I(a)=I\).
For a graded module \(H\) write \(\operatorname{Hilb}(H,t)
=\sum_d\dim H_d\,t^d\).

\begin{proposition}[The full polynomial for trace kernels]\label{allprime21}
The polynomials \(w_I\) are well defined and
\[
\begin{aligned}
 \sum_d\dim\mQ_d(A;B)t^d
   ={}&\operatorname{Hilb}\big((\MW(A/K)\otimes D')^T,t\big)\\
      &+\sum_{[a]\in\mathbb P^{r-1}(\F_p)}\delta_a\,w_{I(a)}(t).
\end{aligned}
\]
For \(s=|I|\) the polynomial \(w_I\) has
no term below \(s\), and
\[
                  [t^s]w_I(t)=((p-1)/2)^s .
\]
The first summand also uses only subfield ranks and geometric
multiplicities. Set \(m=|T|\) and for \(e\mid m\) let
\(K^{[e]}\) be the unique subfield of \(K\) of degree \(e\)
over \(k\). Let \(\beta_j(t)\) record the graded multiplicity
in \(D'\otimes\mathbb C\) of any one character of \(T\) of
order \(j\mid m\). With \(\mu_{\rm ar}\) the arithmetic
M\"obius function, this first summand equals
\[
  \sum_{j\mid m}\beta_j(t)\sum_{e\mid j}
                   \mu_{\rm ar}(j/e)\,\rk A(K^{[e]}),
       \qquad \beta_1(t)=1 .
\]
If \(T=1\), it is the constant \(\rk A(k)\).
For \(p=3\) the formula specializes to
Proposition~\ref{cubicrank20}.
\end{proposition}
\begin{proof}
The invariants of \(N\) on the tensor product equal \(D\)
by independent averaging in the \(r\) factors. The ideal
defining \(C(B)\) is generated by \(D^T_{>0}\). Since each
generator is \(N\)-fixed, averaging the coefficients in the
ideal shows \(C(B)^N=D'\). This accounts for the first
summand by Theorem~\ref{mark20}.

Since \(T\) is cyclic, the complex characters of each
order \(j\) are conjugate over \(\Q\), so rationality of
\(D'\) makes their multiplicities equal. Exactness of taking
\(T\)-invariants leaves just the constants in \((D')^T\).
In the complex point module for \(K\), let \(b_j\) be the sum
of the multiplicities over all characters of order \(j\).
The characters trivial on \(\Gal(K/K^{[e]})\) have precisely
the orders dividing \(e\). Point descent thus gives
\(\rk A(K^{[e]})=\sum_{j\mid e} b_j\). Pairing each character
with its inverse gives \(\sum_{j\mid m} b_j\beta_j(t)\),
as asserted by M\"obius inversion.

Independently on each block, label the \(p\) geometric
coordinates by \(\F_p\) and multiply their labels by any
nonzero scalar. These permutations preserve the trace kernels
and normalize the action of the affine group \(G\), commuting
with its scalar subgroup \(T\). They act on the divisor algebra,
preserve its \(G\)-invariants and their ideal, and induce every
coordinatewise rescaling on characters. Thus each multiplicity
depends only on the support, in every multidegree.

Put \(M=\MW(A/L)\) and write \(M_a\) for its complex character
spaces under \(N\). For a nonzero character the stabilizer in
\(T\) is trivial. In the sum over a \(T\)-orbit of
\(M_a\otimes U_{-a,d}\), taking \(T\)-invariants amounts to
choosing one vector at an orbit representative and transporting
it. Its dimension is \(\dim M_a\cdot\dim U_{-a,d}\).
The permutation module on the embeddings of \(F_a\) has,
upon restriction to \(N\), exactly the characters in the line
\([a]\), including the constant character, each once. Indeed
its translation action is via \(v\mapsto a\cdot v\) on
\(\F_p\). The Fourier basis is permuted by \(T\), with fixed
constant vector. Tensor this permutation module with \(M\)
and take \(G\)-invariants. Evaluation at the inclusion
embedding gives \(\MW(A/F_a)\). Removing the constant term
therefore gives
\[
        \delta_a=\sum_{b\in([a]\setminus\{0\})/T}\dim M_b ,
\]
where we use one representative per orbit on the punctured
vector line. Multiplying by the common multiplicity gives the
formula. Extension of scalars preserves the rank of each
rational averaging matrix.

Each nonzero coordinate requires positive dimension on
its factor. In total dimension \(s\), all these dimensions
must be one and the others zero. A positive-dimensional
invariant multiplier has positive dimension in some slot and
zero character everywhere. Its cofactor could not then
realize the prescribed character at this minimal degree.
Consequently no relation from the invariant ideal occurs there.

Let \(V\) be the augmentation subspace in the regular
permutation module on \(\F_p\). As in the proof of
Corollary~\ref{cubicblocks20}, symmetric matrices give
\(\NS((B_i)_{\bar k})_\Q\simeq\operatorname{Sym}^2(V^\vee)\).
The perfect pairing of Section~\ref{background} identifies
\(P(B_i)_1\) with the dual of this divisor space.
Each nonzero character \(b\) occurs in the symmetric square
with multiplicity the number of unordered pairs of nonzero
elements of \(\F_p\) of sum \(b\). There are \(p-2\) ordered
pairs with exactly one diagonal pair, hence \((p-1)/2\)
unordered pairs. Multiplication proves the leading formula.

For \(T=1\) all the positive part of \(D\) is removed.
When \(p=3\), the translation invariants in each surface have
trivial scalar action, including the single invariant divisor
line. After quotienting only the unit and the two nonzero
characters in dimension one remain in each block. This
proves the specialization.
\end{proof}

For example, put \(K^\circ=k(\zeta_p+\zeta_p^{-1})\),
\(m^\circ=[K^\circ:k]=m/\gcd(m,2)\), and denote the
coordinate vectors of \(\F_p^r\) by \(\epsilon_i\). Then
\[
 \dim\mQ_1(A;B)
  =\frac{p-1}{2}\sum_{i=1}^r\delta_{\epsilon_i}
   +\frac{r(p-1)}{2m^\circ}
        \big(\rk A(K^\circ)-\rk A(k)\big).
\]
Indeed, in the Fourier basis of the permutation representation
the translation-fixed part of \(\operatorname{Sym}^2 V\)
has basis indexed by the unordered pairs \(\{b,-b\}\) for
\(b\ne0\). Scalars permute this basis, freely after quotienting
by \(T\cap\{1,-1\}\). The quotient is the Galois group of
\(K^\circ/k\), since the stabilizer in \(T\) of the sum of
a root and its inverse is exactly that intersection.
Hence each block contributes
\((p-1)/(2m^\circ)\) regular modules of this quotient before
removing invariants. In degree one only the constant line in
each such module is removed. Point descent gives the last term
and the leading coefficients give the first.

\begin{corollary}[The first occurrence of each support]\label{slice21}
Retain for each nonzero \(N\)-character only its first
possible degree in the geometric coinvariant algebra, and for
the trivial character only degree zero. After tensoring with
the point module and taking invariants, the resulting graded
direct summand has polynomial
\[
   \rk A(k)+\sum_{[a]}\delta_a
                  \left(\frac{p-1}{2}t\right)^{|I(a)|}.
\]
It has value \(\rk A(L_0)\) at \(t=2/(p-1)\).
Every \(\delta_a\) is divisible by \(c=(p-1)/|T|\).
\end{corollary}
\begin{proof}
The partition by support is defined over \(\Q\): on each
coordinate use the average over \(N_i\) or its complement.
These projectors commute with \(G\), so selecting the indicated
degrees gives a direct summand. The preceding proof computes
its polynomial. On the embeddings of \(L_0\) the permutation
module is that on \(N\) with the translation and scalar actions.
Its Fourier basis contains the constant vector and a copy of
each punctured line, stable under \(T\). These are exactly the
augmentation modules on the embeddings of the \(F_a\).
Evaluation at the chosen embedding now proves the assertion at
\(2/(p-1)\). All nontrivial characters in any one line occur
with equal multiplicity in \(M\otimes\mathbb C\) by rationality
of \(M\), since the automorphisms of \(\Q(\zeta_p)\) over
\(\Q\) rescale the characters by all nonzero scalars.
There are \(c\) free \(T\)-orbits on that punctured line,
so the formula for \(\delta_a\) proves divisibility.
\end{proof}

\begin{corollary}[Prescribed degrees for every odd prime]\label{primegain21}
Keep \(c=(p-1)/|T|\).
Suppose \(A/k\) receives a nonzero homomorphism over \(k\)
from the Jacobian of the smooth projective model of
\(y^p=x(x-1)\). For every basis \(a^{(1)},\ldots,a^{(r)}\)
of \(\F_p^r\) there are infinitely many choices of the radical
extensions, with distinct \(L\), such that for \(1\le d\le r\)
\[
 \dim\mQ_d(A;B)\ \ge\
      c\,((p-1)/2)^d\,\#\{j:|I(a^{(j)})|=d\}.
\]
In particular for this fixed \(A\) the dimension in degree
\(r\) can be at least \(cr((p-1)/2)^r\). There is an example
for each \(p\) over every number field.
\end{corollary}
\begin{proof}
Write \(C\) for the model and \(J_C\) for its Jacobian.
The covering of the line is totally ramified at \(0,1,\infty\)
and nowhere else, since the three orders are \(1,1,-2\).
Riemann--Hurwitz gives genus \((p-1)/2\).
The point \(O\) above infinity is rational by uniqueness.
Use the given map after \(P\mapsto[P-O]\) to obtain
\(f:C\to A\). It is nonconstant since these differences
generate the Jacobian geometrically. Over \(K\), let \(\sigma\)
multiply \(y\) by \(\zeta_p\). The map \(f\circ\sigma-f\)
is nonconstant. A constant would be zero at \(O\), so that
\(f\) would factor through the quotient line. Every map from
the projective line to an abelian variety is constant, since
invariant differentials span its cotangent spaces and the
characteristic is zero.

Only finitely many points of \(C\) of degree at most \(p\)
over \(K\) have torsion image under this difference map.
Indeed at two good places of \(A\) over distinct rational
primes, reduction bounds the prime-to-residue-characteristic
torsion orders by the sizes of the reduction groups in
residue degrees at most \(p\). These two bounds together
bound the full order, so only finitely many torsion points
are possible. Nonconstant maps from the projective curve
have finite fibers.

Take \(x=q\) a rational prime unramified in \(K\), larger
than all prime divisors of the previously chosen values
of \(q(q-1)\). Valuation one above this new prime proves
independence modulo \(p\)-th powers, working backwards.
Outside finitely many choices of \(q\), a point above \(q\)
has nontorsion difference as above. Its \(y\)-coordinate
generates a degree-\(p\) extension over \(K\), so \(\sigma\)
on this fiber is realized by a Galois element fixing \(K\).
Thus the point vector \(f(P)\) over \(k(\sqrt[p]{q(q-1)})\)
does not belong to \(\MW(A/k)\). This works for any choice
of the root. Fresh ramified primes distinguish the resulting
normal closures.

Use the inverse of the prescribed basis matrix on these
\(r\) independent radical classes as in Corollary~\ref{cubictop20}.
Each chosen line then has positive rank increment, hence
increment at least \(c\) by Corollary~\ref{slice21}. The
lines are distinct, so their leading terms alone give the
claimed lower bound. The all-ones
row and the \(r-1\) single sign changes in positions two
through \(r\) are independent over any field of odd
characteristic. Taking \(A=J_C\) proves existence.
\end{proof}

For \(p>3\) the last argument uses a specific source curve.
It does not give infinitely many pure degree-\(p\) rank gains
for every elliptic curve. The representation formulas require
no such existence assertion.

\subsection{A finite calculation in exterior powers}

For a rational vector space \(W\) of dimension \(n\) define
\[
 \mathcal H_d(W)=
 \operatorname{span}_{\Q}\{z\otimes z :
             z=v_1\wedge\cdots\wedge v_d,\ v_i\in W\}
       \ \subseteq\ \bigwedge^d W\otimes\bigwedge^d W.
\]
The empty wedge gives the unit. Use the product obtained by
wedging in each tensor factor, with no sign between factors.
It is commutative on the sum of the indicated bidegrees.

\begin{lemma}[A model and a degree bound]\label{exterior21}
Let \(V\) denote the augmentation representation on the \(p\)
labels of a trace kernel. Its geometric algebra \(P_i\) is
equivariantly isomorphic to \(\mathcal H_\bullet(V)\).
Thus the polynomials in Proposition~\ref{allprime21} that
record geometric multiplicities are computable by rational
linear algebra and depend only on \(p,r,T\) and, for \(w_I\),
on \(|I|\). In the quotient \(C(B)\) every multidegree
\((d_1,\ldots,d_r)\) with some \(d_i>(p-1)/2\) vanishes.
\end{lemma}
\begin{proof}
Over the algebraic closure write a block as \(E^n\), with
\(n=p-1\) and \(E\) non-CM. Its rational homomorphism space
from \(E\) is \(W=V\), with an integral basis given by
eliminating one coordinate. For an integral covector \(\ell\),
write \(H_\ell\) for the pullback of the origin divisor along
the homomorphism \(\ell:E^n\to E\), using divisor classes.
These generate the symmetric divisors rationally, since the
rank-one forms \(\ell^2\) span all symmetric matrices.
For an integral vector \(v\), write \(Z_v\) for pushforward
of the fundamental class of \(E\) by \(v:E\to E^n\).
It lies in \(P(E^n)_1\). Indeed a primitive vector gives
the intersection of \(n-1\) coordinate divisors after an
integral change of basis, a nonzero multiple scales the
class by the square of that multiple, and \(Z_0=0\).

For integral \(v_i,\ell_j\), the projection formula gives
\[
 \deg\big((Z_{v_1}*\cdots*Z_{v_d})\cdot
                     H_{\ell_1}\cdots H_{\ell_d}\big)
           =\det(\ell_j(v_i))^2 .
\]
In fact the composite map \(E^d\to E^n\to E^d\) has this
degree if the matrix is nonsingular, by Smith form. Otherwise
pushforward of the fundamental class along that composite
is zero. These products of curves span \(P(E^n)_d\).
To check this, pair a product of \(n-d\) divisors of the
above kind against \(d\) more. The answer is the squared
determinant of all \(n\) rows. If the first \(n-d\) rows are
dependent, perfectness gives zero for the class. Otherwise
take integral vectors forming a rational basis of their common
kernel. The determinant of the last \(d\) rows evaluated on
these vectors is a fixed nonzero multiple of the full determinant,
as is seen by completing the vectors to a basis. Perfectness
therefore identifies the class with a rational multiple of
the corresponding product of curves.

The same determinant square is the pairing of
\((v_1\wedge\cdots\wedge v_d)^{\otimes2}\) with
\((\ell_1\wedge\cdots\wedge\ell_d)^{\otimes2}\).
Evaluation between \(\mathcal H_d(W)\) and
\(\mathcal H_d(W^\vee)\) is perfect. In an orthonormal
coordinate basis the two spaces are identified by the dot
product and restriction of the tensor inner product is positive
definite. One may clear denominators in each vector or covector.
The two perfect pairings now give exactly the same relations,
and the correspondence preserves products and the action on
vectors. In particular, coordinate permutations of identical
models permute the blocks as an abstract graded algebra,
intertwining the corresponding permutations of translation
coordinates. No geometric isogenies between blocks are required.

For the degree bound extend scalars to \(\R\) and take an
orthonormal basis \(v_1,\ldots,v_n\) of \(V\) for the metric
induced from the permutation space. Multiplication by
\(\sum_i v_i\otimes v_i\) defines an operator \(L_+\).
This tensor is invariant under the full permutation group.
Let \(e_i\) denote left exterior multiplication by \(v_i\)
and \(f_i\) contraction with its dual. Then
\[
      L_+=\sum_i e_i\otimes e_i,\qquad
      L_-=\sum_i f_i\otimes f_i
\]
are adjoint, and both preserve the sum of the spaces
\(\mathcal H_d\). Indeed contraction of a decomposable wedge
by a covector is decomposable or zero, by choosing a basis
adapted to its kernel. Since \(f_i e_j+e_j f_i=\delta_{ij}\)
and \(\sum_i e_i f_i=d\) on the \(d\)-th exterior power,
expansion gives
\[
       L_- L_+-L_+ L_-=(n-2d)\,1
                   \qquad\text{on }\mathcal H_d .
\]
Consequently \(L_+\) is injective on degree \(d<n/2\) and
\(L_-\) is injective on degree \(d>n/2\), by taking the
inner product with the input vector. Hence every degree
\(d>n/2\) is the image of \(L_+\) from degree \(d-1\).
The multiplier is invariant in its single block and is
therefore killed in \(C(B)\). The same vanishing holds
over \(\Q\) by extension of scalars.

Finally, the spaces \(\mathcal H_d\) can be built by
multiplying a basis of \(\mathcal H_1=\operatorname{Sym}^2 W\)
and taking spans. Multiplication and averaging give the
invariant ideal by finite matrices. The rational support
projector from Corollary~\ref{slice21} has graded image of
dimension series \((p-1)^{|I|}w_I(t)\). For \(\beta_j\)
one uses the kernel of the \(j\)-th cyclotomic polynomial
of a generator of \(T\) on \(D'\) and divides each dimension
by the number of primitive \(j\)-th roots. This proves all
the assertions.
\end{proof}

\begin{corollary}[Dependence on the number of blocks]\label{bounded21}
Fix \(p,T\) and \(s\ge1\). With \(m=|T|\), there are
polynomials \(\omega_{s,h}(t)\) with nonnegative integer
coefficients, independent of \(r\), such that for every
\(r\ge s\) and every support of size \(s\),
\[
   w_I(t)=\sum_{h=0}^{\min(r-s,m-1)}
                  \binom{r-s}{h}\omega_{s,h}(t).
\]
The terms of \(\omega_{s,h}\) occur only in degrees from
\(s+h\) through \((s+h)(p-1)/2\). Similarly, \(\beta_j(t)\)
uses only \(\binom rh\) for \(0\le h\le m-1\), with coefficient
polynomials supported between \(h\) and \(h(p-1)/2\).
In particular, for fixed character support the coefficients
are polynomial in the number of blocks, of degree at most
\(m-1\).
\end{corollary}
\begin{proof}
Separate each multidegree according to the set of slots
of positive dimension. Its quotient is unchanged if slots
of dimension zero are omitted. In fact each invariant
generator of a relation may be taken multihomogeneous and
can involve only the positive slots, since multiplication
adds multidegrees and the unit spans degree zero.

In a character space of support \(I\), all slots of \(I\)
must have positive dimension. Each additional positive slot
is translation-fixed. Over \(\mathbb C\), expand these
additional factors in eigenvectors for \(T\). If at least
\(m\) occur, some nonempty subset of their characters has
product one. Indeed the first \(m+1\) partial products,
including the empty product, cannot all differ in the
character group of order \(m\). The corresponding subproduct
of vectors in distinct slots is then a positive invariant
under \(G\), killing the tensor in the quotient.

For exactly \(h\) additional slots, take \(\omega_{s,h}\)
to be the series for this character on \(s+h\) blocks,
retaining only multidegrees positive in every slot.
Lemma~\ref{exterior21} and the rescaling argument give the
same series for each choice of slots and the stated bounds.
Counting choices proves the formula. For \(D'\) use the
same proof with empty translation support, projecting onto
the specified \(T\)-character. The empty set of slots gives
only the trivial character in degree zero.
\end{proof}

\subsection{All the quintic coefficients}

\begin{proposition}[Quintic trace kernels]\label{quintic21}
Suppose \(p=5\). Set \(q(t)=2t+t^2\), \(z(t)=t+t^2\) and
\(s=|I|\ge1\). If \(m=|T|\le2\), then \(D'=\Q\) and
\(w_I(t)=q(t)^s\). If \(m=4\), then
\[
\begin{aligned}
 w_I(t)&=q(t)^s\big(1+(r-s)z(t)\big)+s\,t^2 q(t)^{s-1},\\
 \operatorname{Hilb}\big((\MW(A/K)\otimes D')^T,t\big)
   &=\rk A(k)+r z(t)\big(\rk A(K^{[2]})-\rk A(k)\big).
\end{aligned}
\]
\end{proposition}
\begin{proof}
Work over \(\mathbb C\) in one block. Label a Fourier basis
of \(V\) by \(x_i\), \(i=1,2,3,4\), with translation weights
\(i\bmod 5\). Choose the usual sums of roots of unity times
coordinate vectors, so that scalars permute these vectors
without additional constants. Denote the symmetric tensor
\((x_i\otimes x_j+x_j\otimes x_i)/2\) by \([ij]\).
The translation-fixed part in degree one has basis
\(a_0=[14]\), \(b_0=[23]\). The invariant multiplier from
Lemma~\ref{exterior21} is a nonzero multiple of
\(\ell_0=a_0+b_0\), since the full scalar group interchanges
these two vectors. Its multiplication is injective on
degree one. Only degrees zero, one and two need be examined.

In degree two sort products \([ij]*[kl]\) by the multiset
of the four labels. This splits the space by coordinate
multiplicities in the two exterior factors. No label can
occur more than twice. For a repeated label \(i\), with
\(j,k\) distinct from \(i\) but possibly equal to each
other, the multiset \(i,i,j,k\) gives one dimension.
Indeed the ambient symmetric tensors on the two exterior
factors have just the symmetric product of
\(x_i\wedge x_j\) and \(x_i\wedge x_k\) there. Both
\([ii]*[jk]\) and \([ij]*[ik]\) are nonzero multiples of
that product by expansion. With four different labels the
three pairings satisfy
\[
       [12]*[34]+[13]*[24]+[14]*[23]=0 ,
\]
by taking the multilinear part of
\((v\otimes v)*(v\otimes v)=0\). The first two are
independent. In the ambient basis the first has a nonzero
component on the pair of wedges indexed by \(13,24\) and
none on \(12,34\), with the reverse for the second.
Hence the dimension is \(6+12+2=20\), counting two pairs,
one pair and four distinct labels, respectively.

The translation-fixed multisets are \(1144,2233,1234\),
by summing labels modulo five. On the first two lines a
generator of the full scalar group interchanges the squares
of \(a_0,b_0\). On the last two-dimensional space it fixes
one pairing and interchanges the others, modulo their sum.
Thus the fixed part for translations consists of two trivial
and two quadratic lines for the full scalar group. In degree
one the corresponding counts are one and one. Every nonzero
translation weight has dimension two in degree one and four
in degree two by rescaling and subtraction.

First divide each block by the ideal of its own positive
invariants under translations and \(T\), as in the proof
of Theorem~\ref{sign20}. For \(m=4\) this kills the invariant
line in degree one, leaving the quadratic line spanned by the
image of \(a_0-b_0\) at weight zero. In degree two and weight
zero the invariant subspace is killed, together with the
single quadratic line \(\ell_0*(a_0-b_0)\). This line is
nonzero by injectivity. One quadratic line remains. At any
nonzero weight, only the image of multiplication by
\(\ell_0\) is killed in degree two, leaving two dimensions.

Multiplication by the surviving quadratic line in degree
one maps the weight-one part of degree one to that of
degree two with rank one. In fact for
\(X=[24]\), \(Y=[33]\), a basis at that weight, the products
\(a_0*X,b_0*X,a_0*Y\) are nonzero in distinct multisets
and \(b_0*Y=0\) by the triple label. Modulo
\(\ell_0*X,\ell_0*Y\), the difference multiplier is therefore
nonzero on \(X\) and zero on \(Y\). By rescaling, the same
rank holds at every nonzero weight. When \(m\le2\), the
quadratic character of the full scalar group restricts
trivially. Killing the two remaining weight-zero lines then
removes one further dimension in degree two at every nonzero
weight. There are no positive translation invariants left in
any block and thus none in the tensor product, proving the
first case.

For \(m=4\), let \(S_i\) be the sum of the two residual
weight-zero quadratic lines in the \(i\)-th block, and let
\(J_i\) be the ideal they generate in that block after the
first division. The remaining global ideal is generated by
\(S_i*S_j\) for \(i\ne j\). Indeed averaging lifts invariants
through the first division. Independence of translations
requires weight zero in every slot, and a positive invariant
then uses an even positive number of quadratic lines in
distinct slots. The subspace killed is therefore the sum of
tensor subspaces having \(J_i\) in at least two slots.
Choose graded complements to the \(J_i\) separately by
translation weight. Exactly the tensors with zero or one
ideal slot survive in this direct decomposition.

At weight zero the complement has series \(1\) and the
ideal has series \(z(t)\). At nonzero weight the complement
has series \(q(t)\) and the ideal has series \(t^2\), by
the rank-one calculation above. Selecting the possible
ideal slot yields the asserted \(w_I\). At total character
zero the quotient consists of the unit and the \(r\) copies
of the quadratic lines in degrees one and two. Pairing these
with the point space proves the second formula.
\end{proof}

For example, let \(r=1\), \(k=\Q\) and \(u_1=2\), with the
positive real fifth root. In this case the full series is
\[
 \rk A(\Q)+(t+t^2)\big(
       2\delta_1+\rk A(\Q(\sqrt5))-\rk A(\Q)\big).
\]
Thus even the first positive degree can detect the quadratic
subfield of the cyclotomic extension in addition to the
quintic increment.

\section{Twists in two simultaneous families}\label{families20}
Take \(k=\Q\) and
\[
 A_{37}:\ y^2+y=x^3-x,\qquad
 A_{243}:\ y^2+y=x^3-1 .
\]
Let \(\mathcal P\) be the primes \(q\notin\{2,3,7,23,37\}\)
splitting in both quadratic fields of discriminants \(-7,-23\)
for which \(X^3-4X+2\) and \(X^3-6\) are both irreducible
modulo \(q\). Put \(q^*=(-1)^{(q-1)/2}q\).
For an ordered character basis of a multiquadratic extension
of degree \(2^m\), choose the auxiliary blocks of
Theorem~\ref{sign20} away from both curves, and write \(H_A(t)\)
for the polynomial there. A character is positive if its square
class is positive, equivalently if it is trivial on complex
conjugation.

\begin{proposition}[Profiles over real and imaginary fields]\label{profiles20}
Let \(L\) be any finite subfield of
\(\Q(\sqrt{q^*}:q\in\mathcal P)\).
If \(L\) is real, both profiles are \((1+t)^m\).
If it is imaginary, arrange that the first \(m-1\) characters
form a basis of the positive subgroup. Then
\[
 H_{A_{37}}(t)=(1+t)^{m-1},\qquad
 H_{A_{243}}(t)=(1+t)^m.
\]
For \(A=A_{37}\times A_{243}\) the profile is their sum. Both
types of fields occur for every \(m\ge1\).
\end{proposition}
\begin{proof}
We give the arithmetic input explicitly. In the notation of
Kriz and Li \cite[Definition~4.1, Theorem~4.3, Examples~6.1
and~6.2 and Table~1]{kl}, the curves are \(37{\rm a}1\) and
\(243{\rm a}1\). They have rank one. Their condition (F) is
the cited Heegner computation for discriminants \(-7,-23\),
respectively. In each case two and the unique bad prime split
in the corresponding field, by quadratic reciprocity. Twice
the abscissa of a nonzero point of order two satisfies the
corresponding cubic above, by substituting \(y=-1/2\).
Both cubics are Eisenstein at two, and Frobenius at each of
the chosen primes acts on each triple as a three-cycle.

Every character has squarefree representative \(u\) a product
of distinct \(q^*\), congruent to one modulo four. In particular
it is an allowed signed parameter. Since the cubic discriminants
are \(148\) and \(-972\), even permutations give
\((q/37)=(37/q)=1\) and \((q/3)=(-3/q)=1\).
For the quadratic character \(\chi_u\) this yields
\[
     \chi_u(-37)=\operatorname{sgn}(u),\qquad
     \chi_u(-243)=\operatorname{sgn}(u)(u/3)=1 .
\]
Thus parts (2) and (3) of the cited theorem give rank one on
the positive classes and zero on the negative classes for
\(A_{37}\), and rank one on all the classes for \(A_{243}\).
This is the twist calculation used also in \cite{strict}.
In the imaginary case a product of basis elements is negative
precisely when it uses the last one. The profile formulas now
follow from Theorem~\ref{sign20} and additivity of the rank.

The two splitting fields have group \(S_3\) with distinct
quadratic subfields, hence intersect trivially since every
nontrivial quotient of \(S_3\) has a quotient of order two.
The square classes \(-7,-23,-1\) are independent modulo
\(37,-3\) by valuations and signs. Chebotarev gives density
\((2/6)^2/8=1/72\) in each odd residue modulo four.
Choose \(m\) distinct primes of residue one, or replace one
of them by a prime of residue three. The classes are independent
by their valuations.
\end{proof}

For a real field and either single curve, the geometric dimension
of the product carrying these cycles is \(2m+1\). Its marked
indecomposables in dimension \(m\) form a line. The sign
construction in \cite[Corollary~3.3]{trans} already detects
independent signs. The calculation here specifies every
intermediate dimension for fixed curves and gives a different
top degree in the imaginary case.

\subsection{Three curves and torsion from complex conjugation}

Set \(A_{43}:y^2+y=x^3+x^2\). Restrict \(\mathcal P\)
further to \(q\ne43\) such that \(X^3+2X^2+2\) is irreducible
modulo \(q\). Choose distinct such primes \(q_1,\ldots,q_r\)
and put \(F_i=\Q(\sqrt{q_i^*})\). For \(I\subseteq\{1,\ldots,r\}\)
write \(a_I\) for the number of negative \(q_i^*\) in \(I\).
Here \(D_I\) is the integral point quotient in
Proposition~\ref{mobius21}, prior to saturation.

\begin{corollary}[Integral profiles on the common tower]\label{threeX21}
For \(A_{243}\) and \(A_{43}\), \(D_I\simeq\Z\) for every \(I\).
For \(A_{37}\) we have
\[
 D_I\simeq
 \begin{cases}
 \Z & a_I\text{ even},\\
 0 & a_I=1,\\
 \Z/2\Z & a_I\ge3\text{ odd}.
 \end{cases}
\]
Thus if there are \(a\) negative and \(b\) positive radicands,
the rational profile for \(A_{37}\) is
\[
 (1+t)^b\frac{(1+t)^a+(1-t)^a}{2}.
\]
The series counting the multiplicities of \(\Z/2\Z\) in
the unsaturated quotients is
\[
 (1+t)^b\left(\frac{(1+t)^a-(1-t)^a}{2}-at\right).
\]
These are elementary divisors of the point presentation,
whose integral Chow interpretation is proved separately
in Corollary~\ref{independent22}.
\end{corollary}
\begin{proof}
Use the three-curve result and the integral module calculation
of \cite[Section~9, in particular the corollaries on relative
indices and on three different conductors]{strict}.
For clarity, the input at \(D=F_I\) is the following.
All groups of points have odd torsion. The completed free
lattice at two for each of the last two conductors \(243,43\)
is the regular module for \(G_I=\Gal(D/\Q)\). For conductor
\(37\) it is the regular module for \(G_I/\langle c\rangle\)
inflated to \(G_I\), where \(c\) denotes complex conjugation.
Indeed the real subfield has the regular module, and the
rank over it equals the rank over \(D\). Conjugation thus
acts trivially on the free lattice, and fixed vectors come
from actual fixed points by averaging on odd torsion.
The hypotheses for conductor \(43\) include the additional
irreducibility and use the Heegner field of discriminant
\(-7\). The rank input here is via Kriz and Li, without the
general finiteness assertion for Tate--Shafarevich groups.

Let \(g_i\) flip only the \(i\)-th radical. In the completed
free lattice the subgroup from the field omitting \(i\)
is the fixed submodule of \(g_i\) by the same odd-torsion
argument. In a regular group ring \(\Z_2[H]\), a nonidentity
involution \(g\) fixes exactly the ideal \((1+g)\), by
pairing basis elements. If \(g=1\) the whole module is fixed.
In the full regular case quotienting sets every \(g_i=-1\),
giving \(\Z_2\). In the inflated case the only further relation
is \(\prod_{q_i^*<0,\ i\in I}g_i=1\). If \(a_I=1\) a generator
is already trivial. Otherwise all the \(g_i\) are nontrivial
in the quotient group, and imposing their values gives
\(\Z_2\) for even \(a_I\) and \(\Z_2/(2)\) for odd \(a_I\).
Proposition~\ref{mobius21} rules out odd torsion. This proves
the integral result, including \(I=\varnothing\) by base rank
one. The two series follow by separating even and odd subsets
and removing the singleton negative choices in the latter.
For quadratic blocks the coordinate calculation gives the
whole rational profile by Theorem~\ref{sign20}.
\end{proof}

For a concrete comparison consider the two triples of
radicands
\[
 (8353,23041,31873),\qquad (-127,-18127,-37423).
\]
The six absolute values are primes. In that order the residues
\(51,3028,2244,10,2691,2884\) have sixth power two modulo
the corresponding prime. The following exhaustive test
reproduces the remaining small arithmetic checks, with
\({\tt range}(a,b)\) excluding \(b\).
\begin{verbatim}
from math import isqrt
for p in [8353,23041,31873,127,18127,37423]:
    assert all(p%d for d in range(2,isqrt(p)+1))
    assert all(pow(d,(p-1)//2,p)==1 for d in [-7,-23])
    for x in range(p):
        assert (x**3-4*x+2)%p and (x**3-6)%p
        assert (x**3+2*x*x+2)%p
\end{verbatim}
In the first compositum the ranks in conductor order
\(37,243,43\) are \(8,8,8\), and the three full-support
quotients are infinite cyclic. In the second the ranks are
\(4,8,8\). For conductor \(37\) the polynomial is
\(1+3t^2\), but the full-support point quotient still has
order two. Indeed its three proper maximal subfields together
contribute a sublattice of index two. The rank statements
follow from the three-curve theorem, not from the residue
checks alone.

\subsection{Fluctuations under a height cutoff}
For \(T>e^e\) choose uniformly a distinct signed squarefree
integer \(u\), \(0<|u|\le T^6\), with
\[
   x^6-2y^6=u a^2,\qquad x,y,a\in\Z,\quad a\ne0,\quad
   \gcd(x,y)=1,\qquad \max(|x|,|y|)\le T(\log T)^{1/4}.
\]
Let \(W_T\) be the least such maximum divided by \(T\).
Take \(L\) to be the maximal totally real subfield generated
inside \(\Q(\sqrt{q^*}:q\in\mathcal P,\ q\mid u)\).
Let \(m=\log_2[L:\Q]\), \(b=(\log\log T)/36\). For
\(A=A_{37}\times A_{243}\), choose a degree \(J\), conditional
on the integer, with probabilities
\([t^j]H_A(t)/H_A(1)\) for \(J=j\), where \([t^j]\)
extracts the indicated coefficient. All choices of the auxiliary
basis give the same law.

\begin{corollary}[Two sources of fluctuations]\label{fluct20}
In this sampling model, with the ramification limit theorem of
\cite{genus} as input,
\[
 \left(\frac{\log_2 H_A(1)-1-b}{\sqrt b},
       \frac{2J-b}{\sqrt b}, W_T\right)
       \ \Longrightarrow\ (Z_1,Z_1+Z_2,W_\infty),
\]
where \(Z_1,Z_2\) are independent standard normals and
\(W_\infty\) has the limiting least-height law and is independent
of the pair.
\end{corollary}
\begin{proof}
The precise input is the proposition on random support and
prescribed genus in \cite{genus}, with genus dimension zero,
which applies the ramification statistics for distinct twists
of \cite[Theorem K and Proposition~7.10]{heights}. Namely
\(((m-b)/\sqrt b,W_T)\) converges to \((Z_1,W_\infty)\)
with independent coordinates. To identify the field, the positive
products are precisely those involving an even number of primes
\(3\bmod4\). These are all the positive classes unramified at
two on the chosen support. The proposition applies with probability
tending to one, so exceptional samples do not affect convergence.
In particular \(m/b\to1\) in probability. Each integer is counted
once throughout.

By Proposition~\ref{profiles20}, \(H_A=2(1+t)^m\) and \(J\)
is conditionally binomial with parameters \(m,1/2\).
For fixed real \(v\) the conditional characteristic function of
\((2J-m)/\sqrt b\) is \(\cos(v/\sqrt b)^m\). Taking logarithms
for large \(b\) gives \(-mv^2/(2b)+O_v(m/b^2)\), converging
in probability to \(-v^2/2\). The characteristic functions are
bounded by one, so convergence to the constant also holds in
mean absolute difference. Multiplication by any joint
characteristic function integrand for \(m,W_T\) of modulus one
preserves this error bound. Taking expectations gives joint
convergence with one additional independent standard normal.
Adding the first coordinate to this normal proves the assertion.
\end{proof}

\begin{corollary}[Three simultaneous profiles]\label{fluct21}
Use the same model with the three-curve prime set of
Corollary~\ref{threeX21} in place of \(\mathcal P\), and take
\(A=A_{37}\times A_{243}\times A_{43}\). The limit in
Corollary~\ref{fluct20} holds with \(b=(\log\log T)/108\)
and with \(\log_2 3\) replacing the centering constant one.
For both results one may drop the height bound if the
truncated Vojta inequality on the powers of the line and
their resolutions in \cite[Section~9.9]{genus} is assumed.
\end{corollary}
\begin{proof}
Each admitted prime with a root of \(X^6-2\) has six roots
because irreducibility of \(X^3-6\) forces \(q\equiv1\bmod3\).
Their density is \(1/648\) by the three-curve corollary in
\cite{strict}. Thus the prime-sum coefficient for this set
is \(6/648=1/108\), as in \cite[Section~9.8]{genus}.
The real condition changes the dimension by at most one.
On a real field all three profiles equal \((1+t)^m\)
by Theorem~\ref{sign20} and the rank formula over all
subfields. Indeed every twist then has rank one by taking
the difference between the rank over its quadratic field
and the base rank. Therefore \(H_A=3(1+t)^m\), and the
conditional characteristic function is unchanged. For the
last assertion use the corollary on unrestricted sampling in
\cite{genus} to obtain the same joint input with the new
sample, after which the argument is identical.
\end{proof}

\begin{corollary}[Larger supports for the profile laws]\label{wideprofile24}
In Corollaries~\ref{fluct20} and \ref{fluct21} replace
the two prime sets by all common three-cycle primes for
the two and the three curves, respectively, outside the
same finite exclusions. For \(x^6-a y^6\) assume the square
class of \(a\) independent of \(-3,-1,37,-43\) over
\(\Q\) and \(a,6\) independent modulo cubes over
\(\Q(\zeta_3)\). The same two limits then hold with
\(b=(\log\log T)/9\) and \(b=(\log\log T)/27\),
respectively. This includes \(a=2\).
\end{corollary}
\begin{proof}
Use the proposition on two and three simultaneous ranks
in \cite{genus}. Its prime sums give the two new centers
up to bounded errors and both signs have divergent
sums. The height is that for the new sextic.
Proposition~9.36 of \cite{strict} gives full rank equal
to the degree over every totally real subfield here,
since all characters have even valuation at two.
Taking differences over quadratic subfields gives one
point dimension for every character including the trivial
one. Thus the two profile polynomials are again
\(2(1+t)^m\) and \(3(1+t)^m\). The characteristic
function proof of Corollary~\ref{fluct20} now applies.
The height window can also be removed under the single
cover hypothesis of \cite[Corollary~7.23]{heights}
for this sextic: it supplies the same joint input by
the unrestricted sampling argument of \cite{genus}.
\end{proof}

\section{An integral retraction on the full Chow group}\label{fullchow22}

Retain the notation \(F_i,\Omega_i,L,G,\Omega_I\) of
Section~\ref{coordinateproof21}. For this section \(E_i\)
may also have complex multiplication. We require them to be
pairwise geometrically nonisogenous, with no geometric
homomorphisms to the marked abelian variety \(A\) other than
zero. The auxiliary factors are full Weil restrictions, not
trace kernels. All Chow groups in this section and the next
have integral coefficients. Put
\[
 \widetilde H_I=\operatorname{Map}_G(\Omega_I,A(L)),\qquad
 \widetilde D_I=\widetilde H_I\Big/
     \sum_{\varnothing\ne J\subseteq I,\ O\in G\backslash\Omega_J}
                    {\bf1}_O\widetilde H_{I\setminus J}.
\]
Here a function on a subtuple is composed with projection.
The value at an orbit representative \(\omega\) lies in
\(A(k_\omega)\), where \(k_\omega=L^{G_\omega}\).
In contrast with \(D_I\), torsion has not been removed.

\subsection{Why arbitrary cycles can be tested}

Fix an embedding of \(\bar k\) into \(\mathbb C\) and use
singular homology. For \(I\) of size \(d\), put
\(C=\prod_{i\in I}E_i\), and let \(C_J\subset C\) use full
factors indexed by \(J\) and the origin elsewhere.

\begin{lemma}[Two homological tests]\label{hodgetest22}
An integral algebraic \(b\)-cycle on \(C\) has homology class
an integral linear combination of the classes of \(C_J\),
\(|J|=b\). For \(0\le b\le d\), every algebraic correspondence
from \(C\) to \(A\) sending \(b\)-cycles to zero-cycles induces
the zero map on their Abel--Jacobi tori with target the
Albanese of \(A\).
\end{lemma}
\begin{proof}
The Hodge group of \(C\) is the product of the individual
Hodge groups, each a special linear group or a norm-one
torus \cite[Proposition~7.13]{ksv22}. In the integral
K\"unneth splitting the terms with any factor \(H_1(E_i)\)
have no rational fixed vector, because its own Hodge group
acts without invariants there and acts trivially on the
other factors. The terms using just \(H_0,H_2\) are integral
lines with the indicated generators. The splitting is
integral with no torsion terms. This proves the first claim.

For the second claim the map on homology, after the degree
shift by a Tate twist, goes from \(H_{2b+1}(C)\) to
\(H_1(A)\). We show that there is no rational Hodge morphism
of that type. In any source summand there are an odd number
\(t\) of distinct factors of type \(H_1(E_i)\). Tate twists
do not affect differences of Hodge indices. If \(t=1\) the
assertion follows from the homomorphism hypothesis: a rational
Hodge map between the first homologies of complex abelian
varieties, after clearing denominators, gives a complex-linear
map preserving period lattices and thus an algebraic
homomorphism. Such homomorphisms do not change on extending
one algebraically closed ground field to another.

For \(t>1\), a nonzero Hodge image would have Hodge index
differences only \(1,-1\). Its kernel is a Hodge substructure
and hence stable under the Hodge group of the source product.
Over a splitting field, irreducible constituents use the
standard representations for the \(h\) non-CM factors,
and a choice of one of the two inverse characters for each
CM factor. A rational quotient containing one constituent
contains all its Galois conjugates. The differences of Hodge
indices occurring there therefore include all values
\[
  \epsilon_1+\cdots+\epsilon_h+
       \sum_{i=1}^{t-h}s_i\chi_i(\gamma),
 \qquad \epsilon_j=\pm1 .
\]
Here \(s_i\) are the initial CM signs, and \(\chi_i\)
are the quadratic characters of the CM fields on their
common Galois compositum, with \(\gamma\) ranging over its
group. These characters are distinct, since elliptic curves
with the same CM field are geometrically isogenous (their
lattices are homothetic up to commensurability). The mean
square over the independent signs and over \(\gamma\) is
\(h+(t-h)=t\) by character orthogonality, even for dependent
quadratic characters. Some absolute difference thus exceeds
one. This proves the vanishing, including the case with no
CM factors. For \(b=d\) the source is already zero.

Both homology lattices are torsion free, so the induced
integral map is zero. Functoriality of the integral
Abel--Jacobi map for correspondences
\cite[Section~3, diagram (3.1)]{vial22} gives the stated
vanishing on the intermediate Jacobian. In particular every
homologically trivial \(b\)-cycle maps to a zero-cycle
of degree zero with Albanese image exactly zero, including
its possible torsion component.
\end{proof}

For \(\omega\in\Omega_I\) the indicated embeddings select
a projection \(p_\omega:Y_{k_\omega}\to A\times C\)
to the marked factor and one elliptic coordinate per active
block. Write \(p_A,p_C\) for the projections on \(A\times C\).
Define
\[
 B_\omega(z)=\operatorname{Alb}_A(p_A)_*
       \big((p_\omega)_*z\cdot p_C^*[0_C]\big)
       \quad\text{in } A(k_\omega),\qquad z\in\CH_d(Y).
\]
Base change is implicit in this formula. The sum of points
on the marked variety, with the origin as base point, is
used on zero-cycles of any degree. These values assemble
equivariantly.

\begin{proposition}[The integral point quotient]\label{retract22}
For \(1\le d\le r\) there is a surjection
\[
    Q^{\rm int}_d(Y)\ \longrightarrow\
        \bigoplus_{|I|=d}\widetilde D_I
\]
induced by the \(B_\omega\). It is split if \(A\) is an
elliptic curve. More generally it is split whenever the
Albanese map on degree-zero cycles of \(A\) admits additive
sections on finite extensions compatible with extension of
scalars and Galois transport. This holds for direct factors
over \(k\) of products of Jacobians of curves with rational
base points, where the inclusion and retraction have composite
the identity over \(k\).
\end{proposition}

\begin{proof}
Let \(\alpha,\beta\in\mathfrak b_Y\) be homogeneous of
dimensions \(a,b\) with \(a+b=d\). Projection is a homomorphism
of abelian varieties, so its proper pushforward commutes
with Pontryagin products. Write \(x=(p_\omega)_*\alpha\),
\(y=(p_\omega)_*\beta\), and let \(v=(p_C)_*y\).
Over \(\mathbb C\) the point sum after addition splits into
the two sums contributed by the two \(A\)-coordinates. We
give the first one. Put
\[
 T_x=(p_3,p_1)_*
       \big((x\times[C])\cdot(p_2+p_3)^*[0_C]\big)
                          \quad\text{on } C\times A,
\]
where the projections numbered \(1,2,3\) are from
\(A\times C\times C\). This cycle has dimension \(a=d-b\).
The first sum is \(\operatorname{Alb}_A((T_x)_*v)\).
Indeed on \((A\times C)^2\) intersect \(x\times y\) with
the pullback of \([0_C]\) by addition of the two \(C\)
coordinates. The pushforward of this zero-cycle by addition
on \(A\) gives the required test. Its Albanese is the sum
of the Albanese images of its two individual projections
by the group law. Forgetting the second \(A\) coordinate
before computing the first summand gives precisely the
formula for \(T_x\) by the projection formula. These are
intersection operations on smooth varieties and require
no transversality of the chosen representatives.

By Lemma~\ref{hodgetest22}, in this sum we can replace \(v\)
by \(\sum_{|J|=b}n_J[C_J]\) with its exact integral homology
class. The integer \(n_J\) is the degree of the pushforward
of \(\beta\) to the selected coordinates in \(J\), meaning
the coefficient of their fundamental class. It therefore
depends only on \(\omega_J\), and is constant on each orbit
there. For \(v=[C_J]\), addition with the free \(J\) coordinates
forces them to be the negatives of those of \(x\), while
the complementary coordinates of \(x\) must be zero.
Equivalently the addition equation on these free factors
cuts out the graph of inversion after projection. Its
projection onto the first factor is an isomorphism, giving
multiplicity one. This term is exactly
\(B_{\omega_{I\setminus J}}(\alpha)\), using the same
definition on the smaller support, including the empty one.
If \(b=0\) the coefficient is the degree of \(\beta\), hence
zero. If \(b>0\) the sum is a defining relation for
\(\widetilde D_I\). Interchanging \(\alpha,\beta\) treats
the second point sum. The equalities of points hold over
the tuple field since extension to \(\mathbb C\) is
injective on points. Thus every product, including products
of cycles outside the transferred divisor algebra, is killed
in the indicated quotient.

For a representative \(\omega\) of a tuple orbit and
\(P\in A(k_\omega)\), take the transfer to \(k\) of
\[
       ([P]-[0_A])\times C_\omega ,
\]
where \(C_\omega\) is the coordinate subproduct in the
auxiliary variety with all unused coordinates set to zero.
This subvariety is defined over \(k_\omega\) by descent.
After base change the transfer sums over the orbit exactly
once. Projection to a different support of the same size
or to a different tuple loses positive dimension and gives
zero. Projection to the chosen tuple recovers \(P\). This
proves surjectivity without any section hypothesis.

Now replace the point difference by its additive lift
\(\lambda(P)\) as in the statement. To see that the resulting
map factors through the quotient, fix \(J\ne\varnothing\),
an orbit \(O\) on \(J\) and one orbit \(O'\) on the complement
support carrying a point function. Take the pure transfer
of the coordinate subproduct on \(O\) and the marked
transfer of \(\lambda(P)\) times the complementary
coordinate subproduct on \(O'\). Their product is the sum
of marked transfers on the orbits in \(O\times O'\).
This identity holds over \(k\) integrally: the product
of the two finite separable spectra is the disjoint union
of spectra of the tuple fields in these orbits. Flat base
change and proper pushforward on this disjoint union give
the formula, since addition embeds the two disjoint sets
of axes as their product. The pure transfer has positive
dimension and the marked transfer has degree zero when
its dimension is zero. Thus their product is in
\(\mathfrak b_Y^2\). This argument avoids inferring equality
of integral Chow classes from equality after extension.
The composite with the detector is the identity.

For an elliptic curve the original difference is additive
in \(\CH_0\) by the identification of degree-zero divisor
classes with points. For a Jacobian, use a degree-zero
divisor class on the curve and push forward by its Abel
map based at the rational point. This construction is
additive, commutes with extension and gives a section by
the definition of the Jacobian. For a product sum the axis
sections. For a direct factor compose with the inclusion
on points and the pushforward by the retraction.
\end{proof}

\subsection{A quotient class with no torsion lift}

Use the signed quadratic fields and curves of
Corollary~\ref{threeX21}, and keep the auxiliary curves
geometrically disjoint as above.

\begin{corollary}[The independent quadratic tower]\label{independent22}
For each of the three marked curves and every nonempty \(I\)
the coordinate summand of Proposition~\ref{retract22} is
exactly \(D_I\) of Corollary~\ref{threeX21}. For conductor
\(37\) and odd \(a_I\ge3\), its nonzero element has order
two in \(Q^{\rm int}_{|I|}(Y)\). No torsion cycle on \(Y\)
can even map to this nonzero element under the retraction.
For \(r\) negative radicands this gives a split copy of
\[
      (\Z/2\Z)^{\binom rd}\quad\text{in }Q^{\rm int}_d(Y)
      \quad(3\le d\le r,\ d\text{ odd}).
\]
\end{corollary}
\begin{proof}
We check that the three point groups on every subcompositum
are torsion free. At two the residue degree is at most two.
There is no two-torsion by the irreducible rational cubics
of degree three and the power-of-two extension degrees.
Prime-to-two torsion injects into the group over \(\F_4\)
at good reduction. For conductors \(37,43,243\) the counts
over \(\F_2\) are \(5,5,3\), respectively, by substitution.
The counts over \(\F_4\) are \(5,5,9\), using
\(\#E(\F_{p^2})=(p+1)^2-(p+1-\#E(\F_p))^2\).
For the first two curves the counts over \(\F_3\) are
\(7,6\), so those over \(\F_9\) are \(7,12\). Neither is
divisible by five. For conductor \(243\) the three-division
polynomial is \(3x(x^3-3)\), by the tangent formula. The
cubic cannot have a root in a multiquadratic field, and
\(x=0\) requires \(\sqrt{-3}\), excluded by unramifiedness
at three. This proves the assertion on torsion.

The tuple sets are transitive, so the argument of
Proposition~\ref{mobius21} identifies \(\widetilde D_I\)
with the quotient by the point groups from the fields omitting
one radical. These point groups equal their free quotients.
Apply Corollary~\ref{threeX21} and Proposition~\ref{retract22}.
If \(P\) represents a surviving binary class, twice \(P\) is
a sum of points from the proper fields. Thus twice the
transferred cycle belongs to the product subgroup by the
integral transfer identity in the proof above. On the
other hand each \(B_\omega\) lands in a torsion-free point
group before taking the quotient. It must vanish on every
torsion cycle. This proves the assertion about lifts and
the simultaneous multiplicities.
\end{proof}

In particular the three negative radicands of
Section~\ref{families20} give a class of exact order two
modulo products on a seven-dimensional variety. The next
construction gives a different answer to the lifting question
in the same ambient dimension.

\section{Torsion lifted from repeated extensions}\label{repeated22}

Let every \(F_i=K\) be the same separable extension of \(k\)
of degree \(m\), with Galois closure contained in \(L\). Write
\(\Omega=\operatorname{Hom}_k(K,L)\), and choose its inclusion
\(\iota\). The auxiliary elliptic curves remain geometrically
distinct up to isogeny. The group of products in our quotient
still uses all cycles.

\begin{lemma}[Summation with one fixed embedding]\label{sum22}
For any nonempty support \(I\), choose \(i_0\in I\). There
is a surjection
\[
 \widetilde D_I\ \longrightarrow\
 A(K)/(A(k)+mA(K)),\qquad
 f\longmapsto\sum_{\omega_{i_0}=\iota} f(\omega).
\]
The function supported on the diagonal orbit with value
\(P\) at the all-inclusion tuple maps to the class of \(P\).
\end{lemma}
\begin{proof}
The sum is fixed by the stabilizer of \(\iota\).
For a relation \({\bf1}_Oh\) supported on a cut \(J\)
containing \(i_0\), this sum is the size of the fiber of
\(O\) over \(\iota\) times the sum of \(h\) over all
complementary coordinates. The latter is fixed by \(G\),
including for an empty complement. If \(i_0\notin J\), the
sum is \(|O|\) times a sum in \(A(K)\). Projection from
\(O\) onto any single coordinate of \(J\) has equal-sized
fibers and image \(\Omega\), so \(m\mid |O|\). Both kinds
of relation vanish in the target. Only one diagonal tuple
has its chosen coordinate equal to \(\iota\), proving
surjectivity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{torsion22}]
Fix a compatible torsion basis. Write \(\mathcal G\) for
the adelic image and \(G_n\) for its reduction modulo \(n\).
The index of \(G_n\) in \(\operatorname{GL}_2(\Z/n\Z)\)
is at most two. For \(n>2\) the scalar \(-1\) together with
the upper unipotents gives a subgroup of order \(2n\).
Thus \(n\mid |G_n|\). For \(n=2\) an image of odd order
would have order three by the index bound. The two-division
field would then be abelian over \(\Q\), hence contained
in a cyclotomic field by Kronecker--Weber. Since the
determinant is the cyclotomic character by the Weil pairing,
every element of \(\mathcal G\) of determinant one would act
trivially modulo two. But
\[
    \sigma=\begin{pmatrix}0&-1\\1&1\end{pmatrix}
           =U(-1)V(1)\in\mathcal G,
\]
where \(U(s),V(s)\) are the upper and lower elementary
shears with entry \(s\). Indeed the two factors are conjugate
in the full group and therefore their product belongs to
every index-two subgroup. This matrix has determinant one
and acts nontrivially modulo two. This proves the divisibility
also for \(n=2\).

An index-two subgroup contains all squares. For \(s=n\)
when \(n\) is even and \(s=2n\) otherwise, both \(U(s),V(s)\)
belong to \(\mathcal G\) and act trivially modulo \(n\).
On a vector \((x,y)\) modulo \(n^2\), simultaneous fixedness
implies \(sx=sy=0\bmod n^2\), hence \(n\mid x,y\).
Consequently
\[
                 A(K)[n^2]=A[n].
\]
The part of \(A(K)_{\rm tors}\) supported at primes dividing
\(n\) is exactly \(A[n]\). A point of larger prime-power
order would give a point of order \(\ell^{v_\ell(n)+1}\)
in \(A(K)[n^2]\) for some \(\ell\mid n\).

Choose an additive retraction \(\rho:A(K)/nA(K)\to A[n]\)
by splitting the free part of the finitely generated group
of points and projecting onto its indicated torsion part.
Write \(\sigma\) also for its action on \(K\).
Since \(m=[K:\Q]\) is divisible by \(n\) and
\(\det(\sigma-1)=1\), the rule
\[
  [P]\ \longmapsto\
    (\sigma-1)^{-1}\rho\big((\sigma-1)P\bmod nA(K)\big)
\]
defines a homomorphism from \(A(K)/(A(\Q)+mA(K))\) to
\(A[n]\). Only the final inverse acts on \(A[n]\).
This rule is the identity on inputs from \(A[n]\), since
\(\rho\) is a retraction. No equivariance of \(\rho\) is
required. Combine it with the maps of
Proposition~\ref{retract22} and Lemma~\ref{sum22}.

For each support \(I\) of size \(d\) lift \(P\in A[n]\)
by the transfer of its point difference times the coordinate
subproduct for the all-inclusion tuple. This is additive
in integral Chow. Since \(K/\Q\) is Galois, all coordinates
split over \(K\), and each unused origin condition is an
individual divisor. Hence this lift uses intersections of
divisors. The composite with the preceding detection is
the identity on each copy and zero across distinct supports.
The lifts are killed by \(n\) and preserve all orders by
this left inverse. They are algebraically trivial: use
the connected parameter variety \(\Res_{K/\Q} A_K\), the
evaluation morphism over \(K\) at the inclusion coordinate,
and the transfer of its graph times the fixed coordinate
subproduct. The difference of the fibers at the rational
parameters \(P,0\) is the required lift. Over \(K\) each
term in the transfer is the product of a degree-zero cycle
and a positive-dimensional cycle. This proves the theorem.
\end{proof}

Serre curves exist by \cite[Theorem~4]{jones22}. For
\(37{\rm a}1\) the adelic image is recorded at level \(74\)
and index two in \cite{lm37new}, giving a concrete choice
of the same marked curve as in Corollary~\ref{independent22}.
The existence argument does not depend on the database.

\begin{corollary}[A smaller auxiliary field]\label{smaller22}
For the split injection and order-preserving lifts in Theorem~\ref{torsion22} one can replace \(K\) by a
subfield \(K'\) of degree at most \(nJ_2(n)\), where
\(J_2(n)=n^2\prod_{\ell\mid n}(1-\ell^{-2})\) with the
product over primes, retaining a split copy of
\((\Z/n\Z)^{\binom rd}\).
\end{corollary}
\begin{proof}
Use the fixed field of the intersection of \(G_n\) with
\(H=\{\operatorname{diag}(1,u):u\in(\Z/n\Z)^\times\}\).
The full index of \(H\) is \(nJ_2(n)\): the first column
can be any primitive vector, counted by \(J_2(n)\) by
inclusion--exclusion, and after its choice there are \(n\)
second columns up to scaling by units. The actual degree
is that index or half of it by the index bound on \(G_n\).
For \(n>2\), \(J_2(n)\) is even, by pairing a primitive
vector with its negative. For \(n=2\) the full image was
proved above. Thus \(n\mid[K':\Q]\). The first basis vector
is defined over \(K'\). Include the resulting point values
in \(A(K)\) before applying the retraction using
\(\sigma-1\), and then take the first coordinate on \(A[n]\).
The formula annihilates \(A(\Q)+[K':\Q]A(K')\), without
requiring that \(\sigma\) preserve \(K'\).
Lemma~\ref{sum22} gives the result. The coordinate subproducts
are defined over the tuple fields, even when they are not
intersections of individually defined divisors.
\end{proof}

\begin{corollary}[Actual two-torsion in dimension seven]\label{small22}
Let \(A:y^2=x^3-2x\) over \(\Q\) and \(K=\Q(\sqrt2)\).
Use \(r\) auxiliary quadratic blocks from this same field
as in Lemma~\ref{sum22}. For \(1\le d\le r\) there is a
split copy of \((\Z/2\Z)^{\binom rd}\) in \(Q^{\rm int}_d(Y)\)
lifted by cycles of order two. In particular \(r=d=3\)
gives such a cycle of dimension three on a variety of
dimension seven.
\end{corollary}
\begin{proof}
Use \(P=(\sqrt2,0)\). If \(P\) belonged to \(A(\Q)+2A(K)\),
subtracting its conjugate would make \((0,0)\) a double
over \(K\), since the three nonzero two-torsion points
sum to zero. For a half with abscissa \(x\), the duplication
formula forces \((x^2+2)^2=0\), impossible in the real
field \(K\). Thus \(P\) gives a nonzero vector in the binary
space of Lemma~\ref{sum22}. Choose any linear functional
taking this vector to one. Composing with the detector and
using the diagonal orbit transfer gives the required split
classes. Their lifts have order two by additivity on the
elliptic curve.
\end{proof}

\subsection{The least order of a representative}

Here \(A/k\) is any abelian variety of positive dimension
\(g\) over a number field. For \(n\ge2\) let \(t_n\)
be the exponent of the subgroup of \(A(k)_{\rm tors}\)
supported at primes dividing \(n\), with exponent one for
the zero group. Put \(N=nt_n\), and write
\(M=A[N](\bar k)\), \(B_0=A(k)[N]\). For \(r\) auxiliary
curves as in Section~\ref{fullchow22} write
\(u_d=\binom rd\). The choice of curves is possible for any
\(r\): elliptic curves with integral \(j\) at all but one
fresh prime and nonintegral \(j\) there have distinct
geometric isogeny classes by potential good reduction.
Use rational \(j\)-invariants with distinct prime denominators,
and discard the finitely many classes among the factors
of \(A_{\bar k}\).

\begin{theorem}[The exact kernel and least order]\label{arbitrary22}
There exists a finite Galois extension \(K/k\) such that
for \(Y=A\times\prod_i\Res_{K/k}(E_i)_K\) and every
\(1\le d\le r\) the diagonal transfers induce injections
\[
       M^{u_d}\longrightarrow\CH_d(Y;\Z),\qquad
       (M/B_0)^{u_d}\longrightarrow Q^{\rm int}_d(Y)
\]
commuting with the quotient maps. The lifts in the first
map are algebraically trivial and become products or sums
of products over \(K\). For any class in the second image,
the least order of a torsion representative in the full
Chow group equals the least order of a lift of its tuple
to \(M^{u_d}\). This minimum divides the order of every
torsion representative.

In particular \(Q^{\rm int}_d(Y)\) contains
\((\Z/n\Z)^{2gu_d}\) represented by torsion cycles.
Among its elements of order \(n\), the largest least order
of a torsion representative is exactly \(nt_n\). When
\(A(k)[n]=0\) there are additive lifts preserving orders.
\end{theorem}

\begin{proof}
First we obtain additivity on a finite list of points.
Over \(\bar k\), for \(P\in M\) write \(z(P)=[P]-[0_A]\).
The logarithm in Lemma~\ref{point20} is additive with
rational coefficients, hence zero on torsion points.
The truncated exponential inverts it on the nilpotent
ideal. Thus \(z(P)\) is zero rationally and is torsion
integrally. The difference \(z(P+Q)-z(P)-z(Q)\) is then
a torsion zero-cycle of degree zero and Albanese zero.
It vanishes integrally by Roitman's theorem \cite{roit22}.
All these finitely many equalities already hold over a
finite Galois extension \(K_0/k\) containing the coordinates
of \(M\): for each rational equivalence adjoin the coefficients
of its finitely many curves and rational functions and
then take a common normal closure. Thus \(z\) on \(M\)
is additive over \(K_0\). This step neither assumes integral
descent of arbitrary relations nor inverts the order of
the points.

Let \(e\) be the exponent of the part of
\(A(K_0)_{\rm tors}\) supported at primes dividing \(n\).
Choose a rational prime \(q\equiv1\bmod e\) unramified
in \(K_0\), prime to \(n\), with good reduction at all
places of \(k\) above \(q\), by Dirichlet's theorem.
Let \(K\) be the compositum of \(K_0\) and the degree-\(e\)
subfield of \(\Q(\zeta_q)\). The latter field is totally
ramified at \(q\), so \(K/K_0\) has degree \(e\) and is
totally ramified at the places above \(q\). The extensions
of \(K_0\) obtained by adjoining all \(n\)-power torsion are
unramified there by good reduction and the finite \'etale
torsion group schemes. Their intersection with \(K\) is
therefore \(K_0\). The indicated primary torsion has not
grown, and its exponent divides \(m=[K:k]\).

We record the resulting intersection:
\[
   A(K)_{\rm tors}^{(n)}\cap\big(A(k)+mA(K)\big)=B_0 ,
\]
where the superscript means support at primes dividing
\(n\). Indeed if \(T=P_0+mR\) lies on the left, then
\(\tau T-T=m(\tau R-R)\) for every \(\tau\in\Gal(K/k)\).
Thus \(\tau R-R\) is torsion. Its indicated primary part
is killed by \(m\), whereas \(\tau T-T\) has only this
primary part. Consequently \(\tau T=T\). The reverse
inclusion follows from the definition of \(t_n\).

Transfer \(z(P)\) times the coordinate subproduct of the
all-inclusion tuple for each support. The result is additive
on \(M^{u_d}\). The detector before taking the quotient
recovers \(P\) at that tuple and zero on distinct supports.
This proves the first injection. The parameter variety and
the factorization over \(K\) in the proof of
Theorem~\ref{torsion22} work without change for an abelian
marked factor. A rational \(P\in B_0\) gives a product over
\(k\) of \(z(P)\) with the pure transfer of the coordinate
subproduct by the projection formula. Conversely if the
image is a sum of products, apply Proposition~\ref{retract22}
and Lemma~\ref{sum22} on each support. The original
\(P\) lies in \(A(k)+mA(K)\), hence in \(B_0\) by the
intersection just proved. This gives the exact kernel.

Now suppose a torsion cycle \(w\) of order \(h\) represents
the quotient image of a tuple \((P_I)_I\). Replacing \(w\)
by a multiple congruent to one modulo \(N\) and zero
modulo the prime-to-\(n\) part of \(h\) keeps its quotient
image and removes those primes from its order. Apply the
sum of the \(B_\omega\) with one fixed embedding, as in
Lemma~\ref{sum22}, before reducing modulo \(A(k)+mA(K)\).
On support \(I\) this gives a point \(R_I\) of order
dividing \(h\), supported at primes dividing \(n\).
Since \(R_I-P_I\in A(k)+mA(K)\), the intersection identity
shows \(R_I-P_I\in B_0\). In particular \(R_I\in M\).
Every torsion representative thus yields a tuple lift
of order dividing its own order. Conversely every tuple
lift has a transferred cycle of exactly its order.

To evaluate the minimum, work at a prime \(p\mid n\) and
put \(s=v_p(N)\). In Smith coordinates for one copy,
\[
 M_p=(\Z/p^s\Z)^{2g},\qquad
 (B_0)_p=\bigoplus_{i=1}^{2g}p^{s-a_i}\Z/p^s\Z,
 \qquad \max_i a_i=v_p(t_n).
\]
Indeed apply Smith reduction to the preimage of the subgroup
in the free lattice, which contains \(p^s\) times that
lattice. In the quotient a coordinate of order \(p^{b_i}>1\)
has valuation \(s-a_i-b_i\) modulo \(p^{s-a_i}\).
Every lift retains this valuation, so has order
\(p^{b_i+a_i}\). A zero coordinate can be lifted by zero.
Taking the maximum of \(b_i+a_i\) over nonzero coordinates
and all supports, with empty maximum zero, gives the
exponent of \(p\) in the least order. These minima combine
independently over primes and divide all possible orders.

Each cyclic quotient coordinate has order \(p^{s-a_i}\)
divisible by \(p^{v_p(n)}\). Thus the subgroup killed by
\(n\) in the displayed quotient image is the claimed free
module over \(\Z/n\Z\). At every prime choose a coordinate
with maximal \(a_i\) and take a class of order \(p^{v_p(n)}\)
there. The combined minimum is \(nt_n\), and no minimum
is larger. If \(A(k)[n]=0\), then \(t_n=1\) and the
first injection itself supplies the additive lifts.
\end{proof}

For instance, take again \(A:y^2=x^3-2x\). Over \(\Q\)
the torsion has order two: the point \((0,0)\) is rational,
and direct counts at \(3,5\) give \(4,10\) points respectively.
Injection on prime-to-residue-characteristic torsion at
these good primes gives the bound two, including exclusion
of the primes three and five by the other reduction.
For \(n=2\) the group for one support in
Theorem~\ref{arbitrary22} is therefore
\(\Z/2\Z\oplus\Z/4\Z\). In the Smith coordinates above,
the generator in the first factor has least lift order
four, while twice a generator in the second has least lift
order two. Thus even on one variety and in one degree
two classes of order two need not have the same least lift
order. Corollary~\ref{independent22} gives the remaining
possibility of no torsion lift at all.

\subsection{All finite least orders in bounded dimension}\label{realize22}

\begin{proof}[Proof of Theorem~\ref{least22}]
In any abelian group quotient an element of finite order
\(n\) represented by an element of order \(h\) has
\(n\mid h\). If \(p\mid h\) but \(p\nmid n\), multiplying
the representative by an integer congruent to one modulo
\(n\) and zero modulo \(p^{v_p(h)}\) gives a representative
of strictly smaller order. This proves necessity.

For sufficiency put \(m=h/n\). Fix a rational prime
\(\ell\equiv1\bmod12\) not dividing \(n\), so it is also
prime to all the allowed \(h\). We use the same elliptic curve
\[
           A:\quad y^2=x^3-3x+2+\ell
\]
over \(\Q\) for all \(h\). Its discriminant is
\(-432\ell(\ell+4)\), of valuation one at \(\ell\), and
\(c_4=144\) is a unit there. Its reduction has
\(y^2=(x-1)^2(x+2)\). The slopes at the node are the two
square roots of three, present over \(\F_\ell\) by quadratic
reciprocity. Thus the reduction is split multiplicative.
Choose \(E/\Q\) with integral \(j\)-invariant, for example
\(y^2=x^3-x\). Potential good reduction at \(\ell\) separates
it geometrically from \(A\).

We give the Galois input directly. Tate uniformization
\cite[Appendix~C, Theorem~14.1(a)--(c)]{silver} at \(\ell\) identifies
\(A(\overline{\Q}_\ell)\) equivariantly with
\(\overline{\Q}_\ell^\times/q_A^\Z\) for a parameter \(q_A\)
with valuation \(-v_\ell(j(A))=1\). On \(A[h]\) take the
basis \(e_1,e_2\) given by a primitive \(h\)-th root of
unity and an \(h\)-th root of \(q_A\). Roots of unity of
this order are unramified. Over the maximal unramified
extension the polynomial \(X^h-q_A\) has degree \(h\)
and is irreducible by its root valuation \(1/h\).
All its roots lie in the field of any one root. Thus inertia
contains an element fixing \(e_1\) and sending \(e_2\)
to \(e_2+e_1\). This local action occurs in the global
division field \(K=\Q(A[h])\), by choosing a place over
\(\ell\) and using its decomposition group.

Let \(\tau\) be the \(m\)-th power of that element as an
automorphism of \(K\). Its order is exactly \(n\) since
the action on \(A[h]\) is faithful. Take
\(k=K^{\langle\tau\rangle}\). For \(P=e_2\) the order of
its class in \(A(K)/A(k)\) is exactly \(n\): the difference
\(\tau P-P=m e_1\) has that order, and \(nP\) is fixed.
For the one block \(Y=A_k\times\Res_{K/k}E_K\), the target
of Proposition~\ref{retract22} in dimension one is exactly
\(A(K)/A(k)\), since the only cut uses the whole transitive
set. Transfer the point difference times the chosen
coordinate curve. This gives a torsion cycle of exact order
\(h\), by additivity on the elliptic curve and evaluation
at the chosen embedding. Its quotient class has order
\(n\) by the section in that proposition. The lift is
algebraically trivial and decomposes over \(K\) as in the
proof of Theorem~\ref{torsion22}.

For an arbitrary torsion representative \(w\) of this
class, evaluation before passing to the quotient gives
\(R\in A(K)_{\rm tors}\) of order dividing the order of
\(w\) and satisfying
\[
                   (\tau-1)R=m e_1.
\]
Fix \(p\mid h\) and put \(s=v_p(h)\), \(a=v_p(m)<s\).
If the \(p\)-part of \(R\) had order at most \(p^{s-1}\),
it would lie in \(A[h]\). On this subgroup the difference
map is the shear difference \((x,y)\mapsto(my,0)\).
Its value on such a point has order at most
\(p^{\max(0,s-1-a)}\), whereas the \(p\)-part of \(m e_1\)
has order \(p^{s-a}\). This is impossible. Thus \(h\)
divides the order of every torsion representative. The
construction keeps \(A,E\) fixed for given \(n\), and
\(Y_{\bar k}\simeq A_{\bar k}\times E_{\bar k}^{\,n}\),
as asserted.
\end{proof}

One may also take any fixed elliptic curve over \(\Q\)
having multiplicative reduction of discriminant valuation
one at a prime away from \(n\). In the nonsplit case the
splitting twist is unramified and so does not change inertia.
In particular \(37{\rm a}1\) works for every \(n\) prime
to \(37\), including \(n=2\). In this example the discriminant
is \(37\) and \(c_4=48\). Taking \(h=2^j\) with \(j\ge1\)
gives unbounded least orders on forms of a fixed geometric
threefold as the number field varies.

\subsection{All relations among the subfield maps}

We refine the point calculation to include relations in
lower degrees. Let \(F_1,\ldots,F_s\) be independent quadratic
fields over \(\Q\), \(s>0\), with compositum \(D\). For
\(J\subseteq\{1,\ldots,s\}\) use \(F_J\) as before. Write
\(G_D=\Gal(D/\Q)\), with generators \(g_i\) flipping one
square root each. Use an elliptic curve \(A\) with
\(A(D)[2]=0\). Form the bounded complex
\[
  C^j_A=\bigoplus_{|J|=j} M_\Z(F_J),\qquad 0\le j\le s.
\]
From \(J\) to \(J\cup\{i\}\), \(i\notin J\), use inclusion
times \((-1)^{\#\{h\in J:h<i\}}\). The two possible orders of
adjoining two distinct indices have opposite signs, giving
a differential. Top cohomology is \(D_{\{1,\ldots,s\}}\).
Assume the following integral condition for some
\(c\in G_D\), possibly the identity:
\[
 M_\Z(D)\otimes\Z_2\simeq\Z_2[G_D/\langle c\rangle]
       \qquad\text{as \(G_D\)-modules}.                    \tag{P}
\]
Write \(a\) for the support size of \(c\) in the given
generators and put \(b=s-a\).

\begin{proposition}[Subfield cohomology and the regulator]\label{cube22}
If \(a=0\) the only nonzero cohomology is \(\Z\) in degree
\(s\). If \(a>0\) then, as abelian groups,
\[
         H^j(C_A^\bullet)\simeq
         \widetilde H^{j-b-1}(\mathbb {RP}^{a-1},\Z).
\]
In particular there is a copy of \(\Z/2\Z\) in each degree
\(b+1+2i\) with \(1\le i\le\lfloor(a-1)/2\rfloor\).
There is in addition a free line in degree \(s\) for even
\(a\), and no other cohomology. If \(a\) is odd then
\[
  \prod_{J\subseteq\{1,\ldots,s\}}
          {\rm Reg}_{\rm abs}(A/F_J)^{(-1)^{s-|J|}}
      =2^{1-a}
      =\left(\prod_j\# H^j(C_A^\bullet)\right)^{-2}.
\]
Regulators use the absolute canonical height, with the
empty determinant equal to one.
\end{proposition}
\begin{proof}
At an odd prime, projection to each character is integral
over the local integers. The completed subfield lattices
are the fixed lattices: averaging a lift and dividing by
the subgroup order works there. At two the same assertion
holds because the point torsion has odd order: a fixed
point modulo torsion has a fixed lift by vanishing of
first cohomology of a two-group on a finite odd group.
Completion is flat and commutes with taking the kernels
defining fixed points. For a character of support \(U\)
the associated complex at an odd prime contains its lattice
once for each \(J\supseteq U\), with signed identity maps.
If some index is missing from \(U\), deleting that index
when present with the incidence sign gives a contracting
homotopy. Only the full character can contribute, and only
in degree \(s\), freely. Its rank is one or zero according as
\(a\) is even or odd by (P) and the rational character.

At two view the regular lattice as functions on the binary
cube invariant under the flip \(c\). Its subfield lattices
are functions of the coordinates in \(J\) invariant under
the corresponding flip. Ignoring the flip temporarily,
these form the augmented simplicial cochain complex of
the join of \(s\) pairs of vertices, shifted so the empty
simplex is in degree zero. A simplex picks at most one
vertex in each pair. Its chosen slots specify \(J\), and
the chosen vertices specify the binary tuple. Order vertices
by slot, so the signs agree. The join is the boundary of
the cross-polytope with vertices \(\pm e_i\) and hence is
a sphere. The invariant cochains are exactly the cellular
cochains of the quotient with the same shift: a stabilizer
fixes each chosen vertex, and the quotient has a cell for
each orbit of open simplices. The boundary of each representative
attaches by the ordinary face maps followed by passage to
orbits, adding their incidence numbers. This proves the
identification without averaging by two.

For \(a=0\) the quotient is the sphere itself. Otherwise the
join on the moved pairs has antipodal action and quotient
\(\mathbb {RP}^{a-1}\). The other \(b\) pairs have trivial
action. Joining successively with them suspends the quotient
\(b\) times. Equivalently the quotient is obtained by
identifying antipodal points on the moved sphere before
forming the join, since the action fixes all remaining
join coordinates. In the usual cell structure of real
projective space there is one cell in each dimension zero
through \(a-1\). The boundary in positive dimension \(i\)
is multiplication by \(1+(-1)^i\), from the two hemispheres
of the attaching sphere and the degree of the antipodal map.
Taking the reduced cochain complex gives exactly the listed
groups, also for \(a=1\). These local computations determine
the finitely generated integral groups.

For the last identity the lattice on \(F_J\) at two is
regular on a quotient of order
\[
 h_J=\begin{cases}
 2^{|J|}&\text{if \(J\) contains no moved index},\\
 2^{|J|-1}&\text{otherwise}.
 \end{cases}
\]
Indeed functions on the corresponding tuples are constant
on flip orbits. The integral sum of character lattices has
index \(h_J^{h_J/2}\) in the free point lattice. At odd
primes it is the entire lattice, and at two its basis
matrix in the regular basis is the character table, whose
transpose times itself is \(h_J\) times the identity.
Each integral eigenlattice is the image of the rational
points of the corresponding quadratic twist modulo torsion:
for an eigenvector modulo torsion, twist the action by its
character and lift the resulting fixed vector using odd
torsion as above. Distinct eigenspaces are orthogonal for
the absolute height pairing by Galois invariance. Therefore
the regulator for \(F_J\) is the product of its constituent
twist regulators divided by \(h_J^{h_J}\).
Every twist factor cancels in the alternating product for
odd \(a\), because the full character is absent and the
alternating coefficient of a proper support is zero.

For an explicit evaluation put
\(P(z)=\sum_J(-1)^{s-|J|}h_J^z\). Separating the subsets
missing all moved indices gives
\[
 P(z)=2^{-z}(2^z-1)^s
             +(-1)^a(1-2^{-z})(2^z-1)^b .
\]
For odd \(a\), \(P'(1)/\log 2=(s-1/2)-(b+1/2)=a-1\).
The base-two logarithm of the regulator product is its
negative. There are precisely \((a-1)/2\) groups of order
two and no free part, proving the formula.
\end{proof}

For five negative independent generators, for instance,
there are groups of order two in degrees three and five.
The regulator quotient is \(1/16\). The top quotient alone
would account for only one of these groups.
Condition (P) can also be imposed on several disjoint
summands with different \(c\)'s: the computation of the
cohomology at two applies to each summand by additivity.
The regulator conclusion above was stated for one regular
summand.

\begin{corollary}[Simultaneous integral quotients]\label{towerX22}
For \(37{\rm a}1\) in Corollary~\ref{threeX21} take \(c\)
equal to complex conjugation, and for \(243{\rm a}1,43{\rm a}1\)
take \(c=1\). Proposition~\ref{cube22} holds on every chosen
finite set of independent quadratic generators in the
tower. Using the rational low-corank Selmer converse as
in \cite[Theorem~Y]{strict}, it holds on a common infinite
tower for two infinite lists of pairwise geometrically
nonisogenous curves, with \(c\) respectively complex
conjugation and the identity. In particular one can fix the
same \(r\) negative generators for all curves of positive
discriminant in that list and obtain the binary summands
of Corollary~\ref{independent22} separately for each of them.
\end{corollary}
\begin{proof}
In the first case the integral input is exactly the completed
lattice used in Corollary~\ref{threeX21}. For the other
lists the input of \cite[Theorem~Y]{strict} is a tower built
by successively choosing new twists and finite batches of
primes of both signs. Over any finite layer its finite-level
Selmer groups are the compatible regular modules for the
full group or its quotient by complex conjugation, respectively
for negative or positive discriminant. There is no two-torsion
by the cubic test, and the cited rank input makes the
two-primary Tate--Shafarevich group zero. Taking inverse
limits in the Kummer sequences gives (P). The kernel of
\(\widetilde D_I\to D_I\) is a quotient of the point torsion,
of odd order. Thus the two-primary summand is unchanged.
Its nonzero elements cannot come from torsion cycles because
the prequotient detector lands in a point group with no
two-primary torsion. Apply Proposition~\ref{retract22}.
\end{proof}

There is an unconditional Selmer version for the two infinite
lists, independent of the converse. Replace each lattice by
\(\varprojlim_n\Sel_{2^n}(A/F_J)\) and take restriction maps.
At every finite level restriction is injective by
inflation--restriction, since \(A(D)[2^n]=0\). Its target
in the invariants has precisely the order of the source:
in the regular permutation model invariant functions are
constant on the cosets of the image of the subgroup, and
their number of free coordinates is \(h_J\). Thus the
two-adic cochain calculation above applies verbatim. The
converse is used to identify this complex with the completed
point complex in the new families.

\section{Auxiliary curves in the same geometric isogeny class}\label{isogaux23}

Here the coordinates of Section~\ref{fullchow22} are retained,
with integral coefficients. We allow repetitions among the
geometric isogeny classes of the \(E_i\), still requiring
\(\operatorname{Hom}_{\bar k}(E_i,A)=0\). For example, on a
square of one curve the diagonal minus the two axes has zero
coordinate degrees but nonzero homology, since its square has
degree \(-2\). Thus the first test of Lemma~\ref{hodgetest22}
cannot be applied unchanged. We give two different remedies.
One uses the action on the mixed homology classes and the other
modifies the integral test itself.

\begin{lemma}[Repetition and the point test]\label{albrepeat23}
For any product \(C\) of the auxiliary elliptic curves, with
arbitrary repetitions, the Abel--Jacobi vanishing in
Lemma~\ref{hodgetest22} holds. In particular for
\(x\in\CH_a(A\times C)\) the map
\[
  D\longmapsto\operatorname{Alb}_A (p_A)_*(x\cdot p_C^*D),
       \qquad D\in\CH^a(C)
\]
depends only on the integral homology class of \(D\).
\end{lemma}
\begin{proof}
Replace each isogeny class by one representative in rational
homology. The Hodge group acts diagonally on its copies,
independently for distinct classes by
\cite[Proposition~7.13]{ksv22}. Over a splitting field,
each irreducible constituent of the odd homology is a tensor of
symmetric powers of degrees \(u_i\ge0\) for the non-CM classes
and characters of exponents \(v_j\in\Z\) for the CM classes.
Indeed in each repeated tensor of a plane, multiplication
from the plane tensored with its \(u\)-th symmetric power to
the next symmetric power has kernel the preceding symmetric
power times the determinant, by inserting the alternating
tensor and comparing dimensions. In characteristic zero this
sequence splits by symmetrization. For a torus the exponents
simply add.

For a rational Hodge quotient containing such a constituent,
take all Galois conjugates and for each non-CM factor both
extreme weights. As in Lemma~\ref{hodgetest22}, averaging the
squared differences of Hodge indices over these choices gives
\(\sum_i u_i^2+\sum_j v_j^2\). Orthogonality uses only the
distinct CM fields, after grouping repetitions. To map
nontrivially to \(H_1(A)\) after a Tate twist, the mean square
must be one. The resulting rational simple constituent is the
first homology of a single auxiliary isogeny class up to twist.
Indeed the one nonzero exponent is \(1\) or \(-1\), and over
the splitting field the corresponding simple representation
occurs in the first homology of that class. A nonzero
intertwiner descends in the sense that the space of rational
intertwiners is nonzero, since its defining linear equations
commute with extension of scalars. At equal weight these
intertwiners respect Hodge types. This contradicts the
homomorphism hypothesis, exactly as in the original test.
Torsion freeness of the homology lattices and integral
functoriality of Abel--Jacobi finish the argument. The last
assertion applies the vanishing to the correspondence \(x\)
from \(C\) to \(A\).
\end{proof}

\subsection{Eliminating the mixed classes by descent}

Suppose first that the \(E_i\) in each geometric class are
quadratic twists of one model over \(k\), with characters
\(\chi_i\). Write \(L'\) for the compositum of \(L\) and
the CM fields of the models, inside \(\bar k\). For each
nonempty set \(S\) of indices meeting every geometric
isogeny class in even cardinality assume
\[
 \left.\prod_{i\in S}\chi_i\right|_{\operatorname{Gal}(\bar k/L')}
       \ne 1 .                                              \tag{T}
\]
Independent square classes over \(L'\) suffice. In fact within
each class one character may be trivial if all the other
characters together are independent over \(L'\).

\begin{proposition}[Separated twists]\label{twistaux23}
Under \textup{(T)} Proposition~\ref{retract22} holds integrally
with its original maps. This also holds for cubic twists of
one model \(E:y^2=x^3+1\) if the twisting cube classes are
independent over \(L(\zeta_3)\). Consequently all the conclusions
of Theorems~\ref{torsion22} and~\ref{arbitrary22} admit choices
with all auxiliary curves geometrically isomorphic to one
elliptic curve.
\end{proposition}
\begin{proof}
Consider the projection \(v\) of a pure cycle in the product
calculation of Proposition~\ref{retract22}. It is defined over
the tuple field, hence over \(L'\). In its K\"unneth expansion
let \(S\) be the slots of degree one. In each geometric class
the central element \(-1\) of the Hodge group shows that the
number of these slots is even. For the untwisted models all
Hodge classes are rational combinations of products of divisor
classes defined over \(L'\). To see this, the non-CM part
uses the alternating pairings of a plane, as proved below in
Lemma~\ref{matrixaux23}. For a CM torus, each invariant word
pairs every positive weight with a negative weight. On two
slots the two invariant lines together are spanned over a
splitting field by the corrected diagonal and the corrected
graph of a nonscalar CM endomorphism, whose two eigenvalues
are distinct. Here correction removes the components of
degrees zero and two on the first slot by subtracting the
corresponding multiples of the axes. These endomorphisms
are defined over \(L'\), since their action on the invariant
differential is faithful in characteristic zero and its
scalars lie in the CM field. Products give the assertion,
by extension and descent of linear span.

Use comparison with \(\ell\)-adic cohomology, with the
cycle class Tate twist, to act on these classes by Galois.
The untwisted span just described is fixed. On identifying
the twisted curves with their models, the action on the
component indexed by \(S\) is therefore multiplied by
\(\prod_{i\in S}\chi_i\). Condition \textup{(T)} eliminates
every nonempty \(S\). For cubic twists, over \(L(\zeta_3)\)
independence gives an automorphism acting by a primitive
cube root in any one selected slot and trivially on the
others, by Kummer theory. Its two eigenvalues on first
homology are primitive cube roots, again excluding fixed
vectors. This proves the same vanishing.

Only coordinate subproducts remain in the homology class of
\(v\), with integral coefficients by the integral K\"unneth
splitting. Apply Lemma~\ref{albrepeat23} and the original
product calculation. The coordinate transfers and their
relations used only disjointness of the coordinate positions.
They are unchanged. For the last assertion choose a non-CM
model geometrically disjoint from \(A\), then choose the
quadratic twists after fixing the fields in each construction.
Infinitely many independent square classes over a fixed
finite extension are available by taking distinct rational
primes unramified there.
\end{proof}

\subsection{A matrix of tests for identical curves}

Now let all \(E_i\) be \(k\)-isogenous to one non-CM
elliptic curve \(E/k\), with chosen isogenies
\(\phi_i:E_i\to E\). The fields \(F_i\) are arbitrary.
For \(d\ge1\) put
\[
 D_d^*=\operatorname{lcm}_{0\le j\le d}\binom dj,\qquad
 c_d^*=(d+1)D_d^*=\operatorname{lcm}(1,\ldots,d+1),
\]
using Farhi's identity \cite[Theorem~1]{farhi23}.
The following test uses two rows of \(d\) slots.

\begin{lemma}[Integral symmetric pairing]\label{matrixaux23}
There is a class \(W_d\in\CH^d(E^{2d})\), given over \(k\)
by an integral combination of divisor products, with the
following cohomological properties.
\begin{enumerate}
\item Every slot has degree one, and the underlying ordinary
tensor is symmetric in the first \(d\) factors.
\item On the simultaneous diagonal
\((z_1,\ldots,z_d,z_1,\ldots,z_d)\) its degree is \(c_d^*\).
\end{enumerate}
\end{lemma}
\begin{proof}
Fix a symplectic integral basis \(e,f\) of \(H^1(E)\)
with \(e\smile f\) of degree one. The tensor
\(e\otimes f-f\otimes e\) is the class of the origin
divisor pulled back by addition minus the two origin
divisors, by the primitive coproduct on \(H^1\).
Place copies on pairs of slots in a perfect matching,
choosing signs to put the ordinary tensor in slot order.
This realizes each matching by a product of divisors.

We recall the integral basis argument for these tensors,
cf.\ \cite[Theorem~3.5]{lehner23}. In \(2d\) slots the
dimension of the invariant space over \(\Q\) is
\(\binom{2d}d-\binom{2d}{d-1}\), by subtracting weight two
from weight zero in the symmetric power decomposition.
For noncrossing matchings the lexicographically first word,
with \(e<f\), has an \(e\) at each left endpoint and an
\(f\) at each right endpoint, with coefficient one. These
words are distinct: each right endpoint closes the latest
unmatched left endpoint. They are the balanced words with
no initial excess of \(f\)'s. Reflecting the prefix up to
the first excess counts the excluded words by
\(\binom{2d}{d-1}\). The resulting triangular minor with
diagonal ones proves spanning over \(\Q\) and saturation
over \(\Z\).

Take the average of the ordinary pairing tensors matching
the first row bijectively to the second row, multiplied by
\((-1)^{d(d-1)/2}D_d^*\). For a first-row word with \(j\)
letters \(e\), a second-row word contributes only with \(j\)
letters \(f\). The coefficient before multiplication has
absolute value \(j!(d-j)!/d!=1/\binom dj\), with sign
\((-1)^{d-j}\). Thus the tensor is integral. Saturation
realizes it by integral combinations of the indicated
divisor products, with no division in Chow. Its symmetry
is in ordinary tensor notation, before cohomological
permutation signs. On restricting to the simultaneous
diagonal only the complementary word in the second row
survives. The signs from interleaving the rows and from
each \(f\smile e\) cancel the two signs above. Summing
the \(\binom dj\) equal contributions at each \(j\)
gives \(c_d^*\).
\end{proof}

For \(I\) of size \(d\), list its indices in increasing
order. Let \(q_\omega:Y_{k_\omega}\to E^{2d}\) have
first row the sums of all coordinates in each block
indexed by \(I\), followed by \(\phi_i\), and second row
the single coordinates selected by \(\omega\), followed
by the same maps. The first row is defined over \(k\).
Set
\[
 B_\omega^*(z)=\operatorname{Alb}_A(p_A)_*
                 (z\cdot q_\omega^* W_d)\in A(k_\omega),
 \qquad c_I^*=c_d^*\prod_{i\in I}\deg\phi_i .
\]

\begin{theorem}[Repeated auxiliary factors]\label{repaux23}
The maps \(B_\omega^*\) induce a homomorphism
\[
    Q_d^{\rm int}(Y)\longrightarrow
                   \bigoplus_{|I|=d}\widetilde D_I .
\]
On the coordinate transfer of a point difference at a tuple
the value is \(c_I^*\) times the corresponding point function
on that orbit, zero elsewhere. With the additive section
hypothesis of Proposition~\ref{retract22}, the coordinate
transfers thus give a split injection after inverting all
\(c_I^*\). In particular, for identical curves the coordinate
summands split over \(\Z_p\) for every \(p>d+1\).
\end{theorem}
\begin{proof}
We check the product assertion, including mixed terms between
blocks. Let the two factors in the augmentation ideal be
\(\alpha,\beta\) of dimensions \(a,b\), respectively,
\(a+b=d\). Compute the contribution to the point sum from
the marked coordinate of \(\alpha\). As in the proof of
Proposition~\ref{retract22}, the other contribution follows
by exchange. Over the tuple field, push the first factor
to \(A\times E^{2d}\) and the second to \(E^{2d}\), using
the selected rows. Test their exterior product against the
pullback of \(W_d\) by addition of the two copies of
\(E^{2d}\). By Lemma~\ref{albrepeat23} this test depends
only on the homology class of the pullback, since the
auxiliary product is now \(E^{4d}\).

In cohomology the pullback is the sum over assignments of
each slot to the first or second copy, of \(W_d\) pulled
back by the corresponding coordinate selection. This uses
degree one in every slot and the formula \(v\mapsto
v\otimes1+1\otimes v\) on first cohomology under addition.
Each summand is an actual algebraic test. Retain at the
second copy the assigned slots \(T\) and at the first copy
the complementary slots, always retaining the first
marked coordinate. Denote the pushforward of \(\beta\)
to \(E^T\) by \(v_T\). The resulting test on the first
copy is intersection against the correspondence \(W_d\)
contracted with \(v_T\), by the projection formula.
Its cohomology is zero unless \(|T|=2b\), by degree on
\(E^T\), so the other assignments contribute zero on
points by Lemma~\ref{albrepeat23}. For \(b=0\) the only
remaining test has the factor \(\deg\beta=0\).

Suppose \(b>0\) and \(|T|=2b\). If \(T\) uses only the
first row, the contraction is zero. Indeed the corresponding
homology component of \(v_T\) is invariant under the
special linear group, while the test tensor is symmetric
on these slots. Symmetrizing that homology component
over \(\Q\) gives an invariant in a positive symmetric
power of the plane, hence zero. The resulting vanishing
in rational cohomology is integral by torsion freeness.
Again Lemma~\ref{albrepeat23} gives exact vanishing on
points.

In every other case let \(J\) be the nonempty subset of
\(I\) whose second-row slots lie in \(T\). The homology
class of \(v_T\) depends only on the orbit of \(\omega_J\).
In fact its projections use only the indicated variable
coordinates and traces over \(k\). Galois conjugates have
equal homology classes, since all Hodge classes on a power
of \(E\) are spanned by classes over \(k\) by the matching
argument and the origin classes in degree two. Equivalently,
pair against complementary Hodge classes over \(k\) and
use the perfect pairing on Hodge classes, which follows
from polarization. Thus on such an orbit the contracted
class can be evaluated with a fixed integral geometric
representative of \(v_T\). The first factor now involves
only \(\omega_{I\setminus J}\) and the traces. The resulting
value is a function of that complementary tuple alone.
To check equivariance, extend a transport of complementary
tuples to an element of \(\operatorname{Gal}(\bar k/k)\).
It takes the fixed representative to a homologous one.
The value is unchanged by this replacement, by the lemma
applied to the contracted class. In particular the value
is fixed by the stabilizer of the complementary tuple and
lies in its field of definition, even for an empty complement.
We have obtained precisely an orbit indicator on \(J\)
times an element of \(\widetilde H_{I\setminus J}\).
This proves factorization for arbitrary products.

On a coordinate transfer, a different support or tuple
makes at least one second-row coordinate identically zero.
The pulled back cohomology class is then zero, so the
degree on that coordinate subproduct vanishes. On the
matching tuple the two rows agree. Lemma~\ref{matrixaux23}
and the degrees of the isogenies give the claimed multiplier.
The integral product identity for transfers in the proof
of Proposition~\ref{retract22} only needs disjoint positions.
Thus additive coordinate lifts still factor through
\(\widetilde D_I\), and after rescaling the tests the
composite is the identity.
\end{proof}

For example, even with two identical blocks the original
point test can fail on products. Let \(F_1=F_2=K\) be
Galois over \(k\) and \(E_1=E_2=E\). In the two blocks
take the sum over all ordered pairs of geometric coordinates,
one per block, of the corrected diagonal curve
\(\Delta-E\times0-0\times E\), supported at the origins
elsewhere. This sum is a cycle over \(k\), by transfer.
Multiply by the transfer of the corrected diagonal on the
all-inclusion pair marked by \([P]-[0_A]\) for \(P\in A(K)\).
Under the original \(B_\omega\) the pure sum projects to
one corrected diagonal, since either one-coordinate
pushforward of a corrected diagonal vanishes. The marked
curve contributes only on the diagonal orbit, where the
test gives \(-2P\) up to transport, by the self-intersection
of the corrected diagonal and invariance under inversion.
Choose \(k=\Q\), a Serre curve \(A\), \(K=\Q(A[3])\)
and a nonzero \(P\in A[3]\). The sum test of
Lemma~\ref{sum22} detects \(-2P\), since the proof of
Theorem~\ref{torsion22} gives a left inverse on \(A[3]\).
Thus \(B_\omega\) gives a nonzero answer in the point
quotient on an actual product. The multiplier six in
Lemma~\ref{matrixaux23} for \(d=2\) avoids this contradiction.
The example concerns that choice of tests and proves no
universal lower bound on possible multipliers.

\subsection{Torsion on a power of a single restriction}

\begin{corollary}[Identical non-CM blocks]\label{reporders23}
Let \(A/k\) have dimension \(g>0\), \(E/k\) be non-CM
and geometrically disjoint from \(A\), and \(r\ge1\).
For every \(n\ge2\) a finite Galois extension \(K/k\) can
be chosen so that for
\(Y=A\times(\Res_{K/k}E_K)^r\) the group
\(Q^{\rm int}_d(Y)\) contains
\[
             (\Z/n\Z)^{2g\binom rd}
                       \qquad (1\le d\le r)
\]
represented by torsion cycles. If \(n\) is prime to
\((r+1)!\), the exact kernel and least order conclusion
of Theorem~\ref{arbitrary22} holds. With this coprimality
Theorem~\ref{torsion22} also holds with identical blocks
and its specified field.
\end{corollary}
\begin{proof}
Take \(n'=nc_r^*\) in Theorem~\ref{arbitrary22}, and use
the extension constructed there. The construction of the
point differences over that extension and the intersection
identity in its proof are independent of the auxiliary
curves. Let \(M'\) and \(B'_0\) denote the corresponding
torsion groups. Transfer the differences in the repeated
blocks. Their image in the Chow quotient is finite, and
the new tests followed by Lemma~\ref{sum22} map this image
onto
\[
            \big(c_d^*(M'/B'_0)\big)^{\binom rd}.
\]
Indeed the multiplier is \(c_d^*\) and the intersection
identity identifies the point image before multiplication
with \(M'/B'_0\). Every cyclic factor in the Smith description
of \(M'/B'_0\) is divisible in order by \(n'\), so the
new image contains a subgroup of the required rank and exponent \(n\)
since \(c_d^*\mid c_r^*\). A finite abelian group contains
a subgroup isomorphic to any quotient: dualize the surjection
into \(\Q/\Z\) and use elementary divisors to identify
each group with its dual. This proves the assertion about
torsion representatives.

Under coprimality, instead take \(n'=n\). Multiplication
by \(c_d^*\) is invertible on all groups supported at
primes of \(n\). The intersection test for the kernel is
therefore unchanged. For the minimum order, first discard
the other primary parts of a putative torsion lift as in
Theorem~\ref{arbitrary22}. Multiply the point output of
the new tests by an integer inverse to \(c_d^*\) modulo the
exponent of the relevant torsion in \(A(K)\). The original
argument gives the same lower bound on every representative,
while the point transfers supply the upper bound. For a
Serre curve, use the retraction to \(A[n]\) in the proof
of Theorem~\ref{torsion22} and invert \(c_d^*\) modulo
\(n\) on its output.
\end{proof}

The next construction removes the coprimality condition for
the exact orders by changing the auxiliary curve. It uses
the two different automorphism orders available at \(j=0\).

\begin{theorem}[Exact orders on identical CM blocks]\label{cmrepeat23}
Let \(E:y^2=x^3+1\) over a number field \(k\).
For every abelian variety \(A/k\) of positive dimension
geometrically disjoint from \(E\), every \(n\ge2\) and
\(r\ge1\), there is a finite Galois field \(L/k\) such
that for \(Y=A\times(\Res_{L/k}E_L)^r\) the two injections
and the formula for the least order of every torsion lift
in Theorem~\ref{arbitrary22} hold, with the maps constructed
below. In particular this gives all the stated least orders
on powers of a single auxiliary restriction, including at
two and three.
\end{theorem}
\begin{proof}
Use \(N,M,B_0\) of Theorem~\ref{arbitrary22}, choosing the
initial Galois field \(K_0\) there to contain \(\zeta_3\).
Let \(K\) be the extension of \(K_0\) constructed in that proof.
For \(j=2,3\) take \(r\) distinct rational primes \(q_{j,i}\)
with all \(2r\) primes different, unramified in \(K\), prime to
\(6n\), and lying below only good places of \(A\). Put
\[
       K_j=K(q_{j,i}^{1/j}:1\le i\le r),\qquad L=K_2K_3 .
\]
These are Galois over \(k\). The valuations at the selected
primes give independent Kummer classes over \(K\) and
\([K_j:K]=j^r\). The two groups form a direct product by
coprimality. Inertia above \(q_{j,i}\) generates the
corresponding cyclic factor and fixes all other roots:
the indicated radical is totally ramified there by its
valuation, and the other polynomials have unit discriminant.
Thus any subextension of \(L/K\) unramified at all these
places is trivial. By good reduction, adjoining \(L\) adds
no torsion to \(A(K)\) at primes dividing \(n\). The proof
of the intersection identity of Theorem~\ref{arbitrary22}
therefore works over either \(K_j\), since the needed
torsion exponent still divides \([K_j:k]\).

For \(j=2,3\) choose \(r\) twists \(E_{j,i}\) of \(E\)
split by the corresponding \(j\)-th radicals. Explicitly put
\[
  E_{j,i}:\ y^2=x^3+q_{j,i}^{6/j}.
\]
Over \(L\) scaling \(x,y\) by the inverse square and inverse
cube of the radical identifies this curve with \(E\).
The Galois changes of this identification have order \(j\).
Set \(H_j=K_{5-j}\) and
\(Y_j=A\times\prod_i\Res_{H_j/k}(E_{j,i})_{H_j}\).
Over \(H_j\) the twisting classes are independent, by the
same valuations. Proposition~\ref{twistaux23} applies.
The proof of Theorem~\ref{arbitrary22}, using the intersection
identity just verified, gives additive transfers into
\(\CH_d(Y_j)\) from \(M^{\binom rd}\), with kernel
\(B_0^{\binom rd}\) after passage to the quotient and
the prescribed minimum orders.

There are homomorphisms
\[
       Y_j\xrightarrow{u_j}Y\xrightarrow{v_j}Y_j
\]
acting as the identity on \(A\). The first extends each
coordinate from \(H_j\) to \(L\) and applies the displayed
isomorphism. The second applies the inverse isomorphism and
takes the trace from \(L\) to \(H_j\). Thus \(v_j u_j\)
multiplies each auxiliary coordinate by
\(b_j=[L:H_j]=j^r\). These proper pushforwards preserve
augmentation and Pontryagin products. On each transferred
cycle of dimension \(d\), \((v_j u_j)_*\) acts by
\(b_j^{2d}\), since the auxiliary part is a product of \(d\)
coordinate elliptic curves with all other coordinates zero.
This equality holds before descent on each defining
coordinate subproduct over \(H_j\), and commutes with
transfer.

Use \(j=3\) for the two-primary part of \(M\) and \(j=2\)
for its odd part. Push the transfers in the corresponding
\(Y_j\) by \(u_j\), then add. On each chosen part the
multiplier \(b_j^{2d}\) is invertible. Pushing back shows
injectivity in Chow and the exact asserted kernel in the
quotient, separately at each prime. For any torsion
representative in \(Y\), take its primary components and
push each back by the corresponding \(v_j\). Multiplying
by an inverse of \(b_j^{2d}\) modulo \(N\) on the relevant
primary part recovers a representative on \(Y_j\) whose
order divides that of the original component. The lower
bound on \(Y_j\) therefore holds on \(Y\), and the indicated
pushforwards attain it by choosing minimizing tuple lifts.
The lifts are algebraically trivial and become sums of
products over \(L\), since both properties are preserved
by proper pushforward along homomorphisms.
\end{proof}

If \(n\) is odd, the exact orders hold for an arbitrary
elliptic \(E/k\) geometrically disjoint from \(A\). Indeed take
\(L=K_2\), use only the quadratic twists and take \(H_2=K\).
In applying \textup{(T)}, choose the new primes also unramified
in the compositum of \(K\) and the CM field if present.
The multiplier is a power of two.

\begin{corollary}[Split torsion with one auxiliary restriction]\label{splitcm23}
For every Serre curve \(A/\Q\) and every \(n\ge2,r\ge1\),
the conclusion of Theorem~\ref{torsion22} holds with
\(Y=A\times(\Res_{L/\Q} E_L)^r\), for a finite Galois field
\(L/\Q\) and \(E:y^2=x^3+1\).
\end{corollary}
\begin{proof}
A Serre curve cannot have CM, since an open subgroup
would then centralize a nonscalar endomorphism on a Tate
module, whereas commuting with upper and lower shears of
a fixed nonzero depth forces a matrix to be scalar.
Put \(n_0=\operatorname{lcm}(3,n)\) and take \(K=\Q(A[n_0])\), which contains \(\zeta_3\) by
the Weil pairing. Choose the radicals as above with
primes away from \(6n\). The proof of
Theorem~\ref{torsion22} at level \(n_0\) shows that
\(n_0\mid [K:\Q]\) and that the torsion in \(A(K)\) supported
at primes dividing \(n_0\) is exactly \(A[n_0]\).
Both properties persist over \(H_j\) by the inertia argument.
The automorphism of \(K\) used in that theorem extends to
\(H_j\) by normality. Hence the same proof with
Lemma~\ref{sum22}, Proposition~\ref{twistaux23} and the
point retraction of Theorem~\ref{torsion22} gives a split
copy of \(A[n_0]^{\binom rd}\) in the quotient for each
\(Y_j\) there. Retain its primary components at the primes
of \(n\), using only the two-part for \(j=3\) and the odd
parts for \(j=2\). This is precisely \(A[n]^{\binom rd}\).
Push each summand by \(u_j\). For its retraction push by
\(v_j\), apply the corresponding point retraction and project
to that summand, then invert \(b_j^{2d}\) there. Cross terms
between the two retained summands vanish by coprimality.
Orders are preserved already on cycles by the same
composition. After extension to \(L\) a coordinate curve
maps to the graph of a tuple of isomorphisms of elliptic
curves, with all other coordinates set to zero. Each graph
is cut out by setting the differences from a distinguished
coordinate, transported by these isomorphisms, equal to
zero. These equations are coordinate divisors after an
invertible triangular change of coordinates, so their
intersection has multiplicity one. To transfer from \(L\)
instead of \(H_j\), base change the defining point-marked
cycle over \(H_j\) to \(L\) and transfer all the way to
\(\Q\). This multiplies its original transfer by \(b_j\),
by flat pullback and proper pushforward. Multiply by an
integer inverse of \(b_j\) modulo the order of the chosen
primary point. Thus the lifts remain integral combinations
of transfers of intersections of divisors.
\end{proof}

\section{Uniform orders in codimension two}\label{bounded23}
For an abelian variety \(Y/k\) of dimension \(g\ge3\) over
a number field write
\[
 D_Y=(\mathfrak b_Y^2)_{g-2},\qquad
 U_Y=\im\big(\CH^2(Y)_{\tor}\longrightarrow Q^{\rm int}_{g-2}(Y)\big).
\]
Thus \(U_Y\) consists of the classes admitting a torsion lift.
The issue is to bound the order of a lift itself. We do not
assume finiteness of \(\CH^2(Y)_{\tor}\). The uniform finiteness
results of Charles and Pirutka \cite{cp23} impose vanishing
of the second coherent cohomology of the structure sheaf in
their families. Here that cohomology is nonzero. We pass to a
quotient and impose a geometric restriction for uniformity.
For torsion phenomena in the Albanese kernel of products of
curves see also Gazaki and Love \cite{gl23}. Here we test
positive-dimensional cycles modulo products over the base.

\subsection{An integral correspondence criterion}
Write \(H^j_m=H^j_{\rm et}(Y_{\bar k},\Z/m)\), with twists
indicated in parentheses, and \(G_k=\Gal(\bar k/k)\).
An integral correspondence is a class in \(\CH^g(Y\times Y)\)
acting by pullback from the first factor, intersection and
pushforward to the second. All correspondences are over \(k\).

\begin{lemma}[Killing the positive filtration]\label{filter23}
Suppose an integral correspondence \(R\) acts as zero on
\(H^j_m\) for \(0\le j\le2\) and all \(m\), and
\(Rw-cw\in D_Y\) for all torsion \(w\), for an integer \(c>0\).
Let \(P\) be an integral projector with \(Pw-w\in D_Y\)
for all such \(w\). The identity is allowed. Suppose for
\(m=\ell^a,\ a\ge1\), that
\((P H^3_m(2))^{G_k}\) is killed by an integer \(B>0\)
independent of \(a\). Then the \(\ell\)-primary part of
\(c^3 U_Y\) has representatives killed by \(B\) and has
order at most \(\ell^{v_\ell(B)t}\), where \(t\) is the
rank of \(P\) on geometric third \(\ell\)-adic cohomology.
If \(\ell\nmid c\) this applies to the entire
\(\ell\)-primary part of \(U_Y\).
\end{lemma}
\begin{proof}
Lift \(w\) killed by \(m\) to
\(x\in H^3_{\rm M}(Y,\Z/m(2))\) by the boundary for
multiplication by \(m\) in motivic cohomology, using
\(H^4_{\rm M}(Y,\Z(2))=\CH^2(Y)\). In characteristic zero
the comparison
\[
 H^3_{\rm M}(Y,\Z/m(2))\lhook\joinrel\longrightarrow
 H^3_{\rm et}(Y,\mu_m^{\otimes2})
\]
is injective by \cite[Proposition~2.11]{kahmot23}. This is
the codimension-two input. Both maps commute with Chow
correspondences. Indeed these act by endomorphisms of the
motive \cite[(7.13) and proof of Theorem~7.18]{kahact23}.
Precomposition commutes with the coefficient triangle and
with change of topology, whose finite coefficient realization
is the indicated \'etale theory.

In total degree three the Hochschild--Serre spectral
sequence has second terms \(H^i(G_k,H^{3-i}_m(2))\).
A correspondence acts through its geometric action on these
terms, since it gives a degree-zero endomorphism of the
geometric cohomology complex with Galois action, and truncation
before taking derived invariants is functorial.
Write \(F^\bullet\) for the induced decreasing filtration
in total degree three. For \(1\le i\le3\) the endomorphism
of \(H^i(G_k,H^{3-i}_m(2))\) induced by \(R\) is zero.
The corresponding limiting term is a functorial subquotient,
so \(R\) vanishes on \(F^i/F^{i+1}\). Consequently
\[
 R(F^1)\subseteq F^2,\qquad R^2(F^1)\subseteq F^3,\qquad
 R^3(F^1)\subseteq F^4=0 .
\]
This uses only the first-quadrant condition, which holds
including over real places at two. The kernel of geometric
restriction is \(F^1\) by the edge map. By the invariant
bound, \(BPx\) has zero geometric restriction. It follows
that \(BR^3Px=0\) first in \'etale and
then in motivic cohomology. Taking the boundary gives
\(BR^3Pw=0\) in the Chow group itself. All intermediate
classes are torsion, so \(R^3Pw\) represents \(c^3[w]\).

The map \(x\mapsto[R^3Pw]\) factors through geometric
restriction of \(Px\) by the same argument. This image of
restriction lies in the invariants in the statement.
Geometric integral cohomology is an exterior algebra on
a free module by comparison with a complex torus. Hence
\(PH^3_m(2)\) is free of rank \(t\) modulo \(m\), by
reduction of the integral idempotent. Its subgroup killed
by \(B\) has at most the stated order. The images on the
Chow side for increasing \(a\) are nested. Every primary
quotient class admitting a torsion lift has a primary lift
by taking that component. This proves the bound on the
union. Multiplication by \(c^3\) is invertible on every
finite cyclic group of order prime to \(c\).
\end{proof}

\begin{lemma}[Uniformity in forms]\label{forms23}
Fix an abelian variety \(Y_0/k_0\) over a number field and
an integer \(d_0\ge1\). For all \(k\) of absolute degree
at most \(d_0\) and all \(Y/k\) geometrically isomorphic to
\(Y_0\) as abelian varieties there is one integer
\(B=B(Y_0/k_0,d_0)\) annihilating \((H^3_m(2))^{G_k}\)
for every \(m\).
\end{lemma}
\begin{proof}
Over \(kk_0\) adjoin both groups of three-torsion points.
The resulting field has degree over \(k_0\) at most
\(M=d_0\,|\operatorname{GL}_{2g}(\F_3)|^2\).
Every geometric homomorphism \(Y\to Y_0\) descends to it.
Their lattice is free of finite rank by complex homology
and Galois acts through a finite group since a basis
descends to a finite extension. Restriction to three-torsion
is injective modulo three by factoring a map that kills
that kernel through multiplication by three. A finite
subgroup acting trivially modulo three is trivial.
Otherwise write a nonidentity element of prime order \(p\)
as \(1+3^uT\) with \(u\ge1\) and \(T\) nonzero modulo
three. In its \(p\)-th power the first nonconstant term
has valuation \(u\) for \(p\ne3\) and \(u+1\) for \(p=3\),
strictly below the later terms. This contradicts the order.
In particular a geometric isomorphism descends.

Choose two good finite places \(v\) of \(k_0\) of distinct
residue characteristics. Multiply the absolute numerators
in lowest terms of
\[
 \det(1-\mathrm{Fr}_v^{\,j}\mid
 H^3_{\rm et}((Y_0)_{\bar k_0},\Q_\ell(2))),\qquad
 1\le j\le M,\quad \ell\nmid\#\kappa(v),
\]
over both places and all \(j\) to obtain \(B\). Here
\(\kappa(v)\) is the residue field and Frobenius is geometric.
These numbers are rational and independent of the auxiliary
prime by the Weil theorem for abelian varieties. They are
nonzero since the twisted eigenvalues before taking powers
have absolute value \((\#\kappa(v))^{-1/2}\).
For a given \(\ell\) use a place of other characteristic.
Over the field just constructed the residue degree at a
place above it is some \(j\le M\). Good reduction of \(Y_0\)
makes inertia trivial even if that extension is ramified.
After the isomorphism every invariant is fixed by this
power of Frobenius. The adjugate matrix kills the invariant
by the determinant, whose denominator is an \(\ell\)-adic
unit. This proves the assertion for all prime powers.
\end{proof}

\subsection{Using the polarization}

Let \(\theta\in\CH^1(Y)\) be ample, set
\(\delta=\deg(\theta^g)/g!\), and write \(\theta^{[i]}\)
for the geometric cohomology class of \(\theta^i/i!\).
No division is made in the integral Chow group.

\begin{theorem}[Bounded representatives in fixed geometry]\label{uniform23}
In the family of Lemma~\ref{forms23}, suppose the polarization
is principal and the classes \(\theta^{[2]},\theta^{[g-2]},
\theta^{[g-1]}\) are realized by integral cycles over \(k\).
Then every element of \(U_Y\) has a representative killed
by \(B\) and \(\# U_Y\le B^{\binom{2g}{3}}\).
For arbitrary ample \(\theta\) without the cycle assumption
the same conclusions hold for
\(\big(2!(g-2)!(g-1)!\,\delta\big)^3 U_Y\).
For principal polarizations in dimension three it suffices
to have a curve class realizing \(\theta^{[2]}\).
The first assertion applies in every dimension to products
of Weil restrictions of elliptic curves along finite separable
extensions, under the same geometry and field degree bounds.
\end{theorem}
\begin{proof}
For \(a=g-2,g-1\) choose cycles \(D_a,C_a\) of codimensions
\(a,g-a\) with classes \(\theta^{[a]},\theta^{[g-a]}\)
when available, and put
\(T_a(w)=(w\cdot D_a)*C_a\).
To check that these are degree-preserving integral
correspondences, let \(m:Y\times Y\to Y\) be addition,
let \(p_i\) be the projections and set
\(\rho=(p_1,m)\). The map \(\rho\) is an isomorphism
with inverse \((x,z)\mapsto(x,z-x)\). For cycles
\(D\in\CH^a(Y)\) and \(C\in\CH^{g-a}(Y)\), put
\(\Gamma_{D,C}=\rho_*(D\times C)\in\CH^g(Y\times Y)\).
Since \(p_1\rho=p_1\) and \(p_2\rho=m\), the projection
formula gives
\[
 (p_2)_*(p_1^*w\cdot\Gamma_{D,C})
 =m_*\big((w\cdot D)\times C\big)=(w\cdot D)*C .
\]
The same calculation holds in cohomology. In particular,
the two input codimensions must add to \(g\). On \(\CH^2\)
the operator \(T_{g-1}\) vanishes since \(w\cdot D_{g-1}\)
would have codimension \(g+1\). For torsion \(w\)
the first is decomposable over \(k\) because \(w\cdot D_{g-2}\)
is a zero-cycle of degree zero and \(C_{g-2}\) has
positive dimension.

On geometric cohomology over \(\Q_\ell\) choose a symplectic
basis of one-forms \(x_i,y_i\) so \(\theta=\sum e_i\)
with \(e_i=x_i\wedge y_i\). The integral of the product
of all \(e_i\) is \(\delta\). Cup with \(\theta^{[a]}\)
inserts all possible sets of \(a\) complete pairs.
Convolution with \(\theta^{[g-a]}\) deletes all possible
sets of \(a\) complete pairs and multiplies by \(\delta\).
Indeed by Poincar\'e duality the latter convolution is
exterior multiplication on homology by the dual of
\(\theta^{[g-a]}\). That dual is \(\delta\) times the sum
of products of \(a\) dual pairs, by pairing against
basis monomials. Moving a complete pair through any
other slots gives positive sign. Returning by duality
gives the deletion rule.

After dividing by \(\delta\), the action on \(H^1\)
is \(\binom{g-1}{a}\). On two-forms from distinct pairs
it is \(\binom{g-2}{a}\), and on \(e_i\) it gives
\[
 \binom{g-1}{a}e_i+
 \binom{g-2}{a-1}\sum_{j\ne i}e_j .
\]
For the off-diagonal term the inserted set contains
\(j\) and the deleted set contains \(i\). Thus on the
differences of pairs the eigenvalue is again
\(\binom{g-2}{a}\), and on \(\theta\) it is
\((a+1)\binom{g-1}{a}\). Substitution gives zero on
\(H^1,H^2\) for
\[
               \delta\,1-T_{g-2}+(g-2)T_{g-1}.
\]
Compose on the right with \(1-\pi_0\), where \(\pi_0\)
is pullback by the constant map to zero. This kills
\(H^0\) and makes no change on \(\CH^2\). Vanishing
over \(\Q_\ell\) implies vanishing integrally and modulo
all powers of \(\ell\), by freeness in every geometric
degree. With a principal polarization the correspondence
criterion applies with \(c=1\).

Without divided classes multiply the expression by
\(2!(g-2)!(g-1)!\) and use ordinary powers for both
cycles in each operator, multiplying that operator by
the integer left after canceling \(a!(g-a)!\).
This gives the same geometric calculation with the
announced scalar. Apply Lemmas~\ref{filter23} and
\ref{forms23} with \(P=1\) and add primary representatives.
After splitting Weil restrictions take the sum of all
intersections of \(i\) distinct coordinate origin divisors.
Galois permutes the summands and each orbit sum descends
as a cycle with multiplicity one by descent of its
components over their stabilizer fields. These realize
the required classes for the product principal polarization.
\end{proof}

\subsection{A vanishing test using two good primes}

\begin{theorem}[A mixed Frobenius bound]\label{mixbound23}
Let \(A/k\) be elliptic and \(B_0/k\) an abelian surface
with a principal polarization given by a divisor \(\eta\)
over \(k\). Put \(Y=A\times B_0\). In Lemma~\ref{filter23}
one can take \(c=1\) and use only invariants in
\[
 H^1_{\rm et}(A_{\bar k},\Z/m)\otimes
 H^2_{\rm et}((B_0)_{\bar k},\Z/m)(2).
\]
In particular take \(k=\Q\), \(B_0=\Res_{K/\Q} E_K\)
with \(K\) any quadratic field and \(E/\Q\) elliptic.
For a finite set \(\mathcal S\) of at least two common
good primes with \(a_p(E)=0\), set
\[
 e_\ell=\min_{p\in\mathcal S,\ p\ne\ell}
  v_\ell\big((p+1)^2-a_p(A)^2\big),\qquad
 B_{\mathcal S}=\prod_\ell\ell^{e_\ell}.
\]
Here \(a_p(C)=p+1-\#C(\F_p)\) for good reduction.
Every class in \(U_Y\) has a representative killed by
\(B_{\mathcal S}\), uniformly in \(K\).
\end{theorem}
\begin{proof}
On the elliptic factor put \(\pi_0^A=[\{0\}\times A]\),
\(\pi_2^A=[A\times\{0\}]\), and
\(\pi_1^A=1-\pi_0^A-\pi_2^A\). The first two act by
restriction to zero followed by pullback and by projection
followed by insertion at zero. They are orthogonal
idempotents by the degree of the origin and the vanishing
of its self-intersection. Write \(\pi_0^{B_0}\) for
pullback by the constant map to zero and take
\[
        P=\pi_1^A\otimes(1-\pi_0^{B_0}).
\]
On \(\CH^2\) the removed constant term on \(B_0\) is
zero since \(\CH^2(A)=0\). For torsion \(w\) the first
elliptic projector gives \(A\) times a zero-cycle of
degree zero on the surface, a Pontryagin product.
The second gives \(\{0\}\times D\), with \(D\) a torsion
divisor class on the surface. The N\'eron--Severi group
is torsion free by its embedding in the homomorphisms
to the dual variety, so \(D\) belongs to \(\operatorname{Pic}^0\).
The polarization is an isomorphism over \(k\), hence
\(D=t_{-b}^*\eta-\eta=([b]-[0])*\eta\) for some
\(b\in B_0(k)\), where \(t_{-b}\) translates by \(-b\).
Equality of geometric line bundle classes gives equality
over \(k\) by Hilbert 90. Inserting at zero preserves
this product. Thus \(Pw-w\in D_Y\).

Writing \(q:Y\to B_0\) for projection, let
\(T(w)=(w\cdot q^*\eta)*(\{0\}\times\eta)\) and
\(R=(1-T)P\). As before \(T\) takes torsion to \(D_Y\).
Only \(H^1(A)\otimes H^1(B_0)\) survives \(P\) in
degrees at most two. On this summand \(T\) is the
identity by the insertion and deletion rule on the
surface with \(a=1,\delta=1\), since convolution with
the origin is the identity on \(A\). Thus \(R\)
satisfies Lemma~\ref{filter23} and \(P\) selects
precisely the stated mixed term in degree three.

In the restriction example take any geometric Frobenius
lift at \(p\ne\ell\) from \(\mathcal S\). Its square
fixes the two slots even if \(K\) is ramified there.
On each copy of \(H^1(E)\) the square acts as \(-p\)
by the trace-zero polynomial. On the second cohomology
of their product it acts as \(p^2\). With the twist the
resulting action on the mixed term is six copies of
\(F_A^2/p^2\), where \(F_A\) is geometric Frobenius at
\(p\) on \(H^1(A)\). The determinant of \(1-F_A^2/p^2\)
is \(((p+1)^2-a_p(A)^2)/p^2\), by trace and determinant.
Apply the adjugate on each copy, take the minimum valuation,
and use Lemma~\ref{filter23}. Only finitely many valuations
are positive.
\end{proof}

\begin{corollary}[Vanishing for every quadratic restriction]\label{zero23}
Take \(A:y^2+y=x^3-x\) and \(E:y^2=x^3-x\) over \(\Q\).
For every quadratic \(K/\Q\),
\[
       U_{A\times\Res_{K/\Q}E_K}=0 .
\]
The conclusion remains true for every pair of quadratic
twists of these two curves unramified at \(3,19\).
\end{corollary}
\begin{proof}
At \(3,19\) the trace of \(E\) vanishes by pairing \(x\)
with \(-x\), since \(-1\) is nonsquare. For \(A\) use
the discriminant \(1+4(x^3-x)\) in the quadratic
equation for \(y\). At three it is always one. At
nineteen the numbers of nonzero squares and nonsquares
among its values are equal by substitution of
\(0,\ldots,18\). Thus \(a_3(A)=-3,\ a_{19}(A)=0\).
The integers in Theorem~\ref{mixbound23} are \(7\) and
\(400\). They are coprime, and for \(\ell=3,19\)
the other integer is a unit. Unramified quadratic
twisting preserves the squared traces.
\end{proof}

This does not exclude torsion in the quotient with no
torsion representative. The hypothesis on field degrees
in Theorem~\ref{uniform23} cannot be discarded by
Theorem~\ref{least22} for \(n=2\). Conversely that
realization with \(n=2\) and fixed geometry forces the
absolute degrees to be unbounded as the least orders grow.

\subsection{A residual criterion for arbitrary auxiliary curves}

There is a stronger conclusion in the large-image case.
It does not require a supersingular prime on the auxiliary
curve. A group is metabelian if its commutator subgroup
is abelian.

\begin{theorem}[A single possible residual collision]\label{residue23}
Let \(A/\Q\) be a Serre elliptic curve, \(E/\Q\) any elliptic
curve, \(K/\Q\) any quadratic extension and
\(Y=A\times\Res_{K/\Q}E_K\). Then \(U_Y\) is two-primary.
If
\[
                    \Q(A[2])\ne\Q(E[2])
\]
then \(U_Y=0\). In particular this vanishing holds for all
auxiliaries with a rational point of order two. Neither
geometric disjointness nor a hypothesis on ramification
of \(K\) is needed.
\end{theorem}
\begin{proof}
For an odd prime \(\ell\) the modulo \(\ell\) image of
\(A\) contains \(\operatorname{SL}_2(\F_\ell)\). Indeed a
subgroup of index at most two contains all elementary
unipotents, of odd order, and they generate the special
linear group. The determinant is surjective by the Weil
pairing, so the full image is \(\operatorname{GL}_2(\F_\ell)\).
In particular the natural module is absolutely irreducible
and the projective image is not metabelian. To see the
last assertion, conjugating upper or lower unipotents by
a diagonal matrix with ratio different from one shows
that each belongs to the commutator subgroup. The upper
and lower elementary matrices with entry one fail to
commute even modulo scalars. At two the image is \(S_3\)
by the proof of Theorem~\ref{torsion22}, so the natural
module is again absolutely irreducible.

It is enough to exclude invariant vectors in the mixed
term of Theorem~\ref{mixbound23} modulo \(\ell\). Indeed a
nonzero invariant modulo a higher power gives one of
order \(\ell\) by multiplication, and this subgroup is
the reduction modulo \(\ell\) by integral freeness.
Use coefficients in \(\overline{\F}_\ell\) and write
\(W=H^1_{\rm et}(E_{\overline{\Q}},\overline{\F}_\ell)\).
An invariant would embed the dual of the first cohomology
of \(A\), up to a character, into the second cohomology
of the restriction. This two-dimensional source has the
projective image just discussed.

For odd \(\ell\) the first cohomology of the restriction
splits as \(W\oplus(W\otimes\chi_K)\) with \(\chi_K\)
the quadratic character. Taking the exterior square gives
three lines and \((\operatorname{Sym}^2 W)\otimes\chi_K\).
All projections to lines vanish by simplicity. Thus an
irreducible plane must embed in the symmetric square,
up to a character. After twisting by \((\det W)^{-1}\)
the latter identifies with trace-zero endomorphisms of
\(W\), by the alternating pairing on the plane and the
splitting into symmetric and alternating tensors. The
trace pairing on trace-zero matrices is nondegenerate
in odd characteristic. Orthogonal complement gives a
stable line of trace-zero matrices, whether or not the
plane is degenerate. If a generator is nilpotent its
kernel is a stable line in \(W\), so the symmetric square
has a flag with one-dimensional quotients, impossible.
Otherwise its two eigenlines are distinct and permuted
by the group. In an eigenbasis the image is contained
in the monomial group, an extension of a group of order
at most two by an abelian group. Its projective action on
the putative plane is metabelian, again impossible.
This argument also works at three.

At two the second cohomology factors through the joint
action on \(E[2]\) and on the two embeddings of \(K\).
Consequently the kernel of the action on \(E[2]\) has
image of order at most two on the embedded plane. This
image is normal in \(S_3\) and therefore trivial.
Thus \(\Q(A[2])\subseteq\Q(E[2])\), forcing equality
by the degree six of the first field. This gives the
claim by Theorem~\ref{mixbound23} and Lemma~\ref{filter23}.
\end{proof}

Equality of the residual fields is only a necessary
condition for a nonzero image. For example, if the two
residual planes are isomorphic, the tensor square of the
second in characteristic two contains the simple plane
as a constituent. This alone produces no integral
cycle. The conclusion concerns exactly the image of
Chow torsion, with no bound on the classes that admit
no torsion lift.

\begin{corollary}[At most one nonzero class]\label{last23}
For every \(A,E,K\) of Theorem~\ref{residue23}, even when
the two-division fields coincide, the group \(U_Y\) has
order at most two. Every element has a representative
killed by two.
\end{corollary}
\begin{proof}
Assume equality of the residual fields. The two residual
planes are isomorphic, since the two identifications of
the Galois group with \(S_3\) differ by an inner
automorphism. Indeed any automorphism permutes the three
transpositions, which generate the group, and conjugation
already realizes every permutation. We first bound the
modulo two invariants in the mixed term of
Theorem~\ref{mixbound23}. The direct sum of the two
determinant lines in \(H^2\) of the surface contributes
nothing after tensoring by the marked plane. A three-cycle
lift acting trivially on \(K\) exists by squaring a lift
if needed, and has no fixed vector on the marked plane.
On the remaining threefold tensor product, diagonalize
that three-cycle over \(\overline{\F}_2\). Its eigenvalues
on each plane are the two primitive cube roots, so only
the two pure cubes of the eigenvectors survive. A lift
of a transposition interchanges their lines, whether or
not the two auxiliary slots are exchanged. Hence the
invariants have dimension at most one.

We show that an invariant of order four is impossible.
The adelic image on \(A\) has index two and therefore
contains every square and is normal. Write \(U=1+E_{12}\)
and \(V=1+E_{21}\) over \(\widehat\Z\), where \(E_{ij}\)
are matrix units. The product
\[
              U^2 V^2 (V U^2 V^{-1})
\]
belongs to the image and has determinant one. Modulo
four it is \(-1\), since the three linear terms after
dividing by two sum modulo two to
\[
 E_{12}+E_{21}+V E_{12} V^{-1}=1.
\]
Choose a Galois lift \(\sigma\). It fixes every root of
unity by the Weil pairing, and therefore fixes \(K\) by
Kronecker--Weber. On \(H^1(A,\Z/4)\) over the algebraic
closure its action is also \(-1\). On the auxiliary
plane \(H^1(E,\Z/4)\) it is \(1+2B'\) by equality of
the residual fields. The reduction \(B\) of \(B'\)
has trace zero by the determinant.

On the second cohomology of the surface modulo four
the action is \(1+2D'\), with reduction \(D\) of \(D'\)
equal to zero on the two determinant lines and
\(B\otimes1+1\otimes B\) on the other summand. Since
\(B^2\) is scalar by Cayley--Hamilton, \(D^2=0\) in
characteristic two. On the entire mixed term the
operator \(\sigma-1\) is thus twice an invertible
matrix modulo four, its half reducing to
\(1+1\otimes D\). Every invariant modulo four is
killed by two. At any higher level a class of order
four belongs to the canonical copy of the module
modulo four, again by freeness. The invariant group
at every level consequently has size at most two by
the modulo two computation. The factorization in
Lemma~\ref{filter23} bounds the order of the image
by that size and supplies representatives killed
by two. The odd part vanishes by Theorem~\ref{residue23}.
\end{proof}

\subsection{Arbitrary abelian splitting fields}

\begin{theorem}[An exponent bound in any dimension]\label{abelres23}
Let \(A/\Q\) be a Serre curve, \(E/\Q\) any elliptic
curve and \(F_i/\Q\) a finite list of finite abelian extensions,
allowing repetitions. Put
\[
 B_0=\prod_i\Res_{F_i/\Q}E_{F_i},\quad b=\dim B_0\ge2,
 \qquad Y=A\times B_0 .
\]
On the disjoint union of the embedding sets of the fields
let \(u\) be the number of Galois orbits on unordered pairs
of distinct slots. Let \(v\) count those orbits for which
the stabilizer of a pair acts on \(A[2]\) through the
alternating subgroup. In codimension two the image \(U_Y\)
is a quotient of a subgroup of
\((\Z/2)^{u+v}\), with representatives killed by two.
It vanishes if the two-division fields of \(A\) and \(E\)
differ. In particular the exponent bound does not depend
on any of the field degrees.
\end{theorem}
\begin{proof}
Write \(\eta\in\CH^1(B_0)\) for the product principal
polarization, represented after splitting by the sum of
the coordinate origin divisors. Their sum descends over
\(\Q\), as does the sum \(C\) of the coordinate curves.
The class of \(C\) is \(\eta^{[b-1]}\) by
Theorem~\ref{uniform23}. Take the projector
\(P=\pi_1^A\otimes(1-\pi_0^{B_0})\) of
Theorem~\ref{mixbound23}. Its discarded terms are
decomposable. In fact the term involving \(\pi_0^{B_0}\)
vanishes because \(\CH^2(A)=0\). The term with
\(\pi_0^A\) is the exterior product of \(A\) with
a torsion cycle of dimension \(b-2\), which has degree zero
if \(b=2\). The term with \(\pi_2^A\) is the pushforward
at zero of a torsion divisor on \(B_0\), decomposable
by translation of \(\eta\) as in Theorem~\ref{mixbound23}.

For the projection \(q:Y\to B_0\) define
\[
 T(w)=(w\cdot q^* C)*(\{0_A\}\times\eta),\qquad R=(1-T)P .
\]
The two positions in \(T\) have different dimensions when
\(b>2\). Intersection uses a class of codimension \(b-1\),
so that \(w\cdot q^*C\) is a zero-cycle for \(w\in\CH^2(Y)\).
The convolution factor has dimension \(b-1\), so the output
is again in \(\CH^2(Y)\). For torsion \(w\) the zero-cycle
has degree zero, whence \(T(w)\in D_Y\).

Among the geometric degrees at most two, \(P\) retains only
\(H^1(A)\otimes H^1(B_0)\). On the second factor the action
of \(T\) inserts \(b-1\) pairs by cup product with
\(\eta^{[b-1]}\) and deletes \(b-1\) pairs by convolution
with \(\eta^{[1]}\). Its scalar on \(H^1(B_0)\) is
\(\binom{b-1}{b-1}=1\) by Theorem~\ref{uniform23}.
Convolution with the origin on \(A\) is the identity.
Thus \(R\) satisfies Lemma~\ref{filter23}, and in degree
three only \(H^1(A)\otimes H^2(B_0)(2)\) is needed.

For odd \(\ell\), over \(\overline{\F}_\ell\) the first
cohomology of \(B_0\) is \(W\otimes H\) with \(H\) the
slot permutation representation. The exterior square is
\[
 (\textstyle\bigwedge^2 W\otimes\operatorname{Sym}^2 H)
 \ \oplus\
 (\operatorname{Sym}^2 W\otimes\textstyle\bigwedge^2 H)
\]
by the two eigenspaces of interchange. Every representation
of the abelian slot group has a flag of characters over this
field: commuting matrices have a common eigenvector, and
one proceeds on the quotient. This holds even if \(\ell\)
divides the group order. A simple embedded plane injects
into the first filtration quotient in which its projection
is nonzero, by taking the smallest filtration term containing
it. The proof of Theorem~\ref{residue23} excludes both a
line and a character twist of \(\operatorname{Sym}^2 W\).

At two the joint image on \(E[2]\) and the slots is a
subgroup of a direct product with abelian second factor.
The kernel of projection to the first factor is central.
On a putative embedded plane its image is therefore central
in \(S_3\), hence trivial. Equality of residual fields follows
as before. In the equal case the element \(\sigma\) of
Corollary~\ref{last23} fixes all slots by Kronecker--Weber.
The modulo four calculation is unchanged: the mixed surface
calculation now occurs once for every unordered pair, with
one additional determinant line for each individual slot.
Thus the invariant group at every level is killed by two.

Finally, modulo two, a lift of a three-cycle can be chosen
fixing every slot because the image of the commutator
subgroup in \(S_3\) is its alternating subgroup. This
excludes the determinant lines after tensoring with the
marked plane. On an orbit of pairs an invariant is determined
by its value at one pair, fixed by the pair stabilizer.
The three-cycle leaves two eigenlines as in
Corollary~\ref{last23}. When the stabilizer contains a lift
of a transposition the lines are exchanged and the bound
drops to one dimension. Summing gives \(u+v\).
Use the factorization and bounded representatives of
Lemma~\ref{filter23} at each level. The images are nested,
so the same bound holds on their union.
\end{proof}

\subsection{Testing the residual class over the reals}

For a real elliptic curve \(D\) with three real roots take a
Weierstrass equation \(y^2=(x-r_1)(x-r_2)(x-r_3)\), where
\(r_1<r_2<r_3\). We call \(T_D=(r_1,0)\) its first root
point. This definition is unchanged under real Weierstrass
isomorphisms preserving the origin, since the change of the
\(x\)-coordinate has positive slope. Use constant coefficients
\(\F_2=\mu_2\), identifying all their Tate twists.

\begin{lemma}[A test on eight real points]\label{eight24}
Let \(D_1,D_2,D_3\) be three such curves, \(O_i\) their
origins, and \(P_i\) real points with first coordinate strictly
between the first two roots. On \(D_i[2]\) let \(l_i\)
be the unique nonzero linear form with kernel
\(\langle T_{D_i}\rangle\). Put \(Z=\prod_i D_i\).
For \(x\in H^3_{\rm et}(Z,\F_2)\) let \(t\) be the
\((1,1,1)\)-component of its geometric restriction, using the
Kummer identification \(H^1(D_{i,\mathbb C},\mu_2)=D_i[2]\).
The sum of the evaluations at the eight choices of \(O_i,P_i\)
is
\[
        (l_1\otimes l_2\otimes l_3)(t)
        \quad\text{in }H^3(\R,\F_2)=\F_2.
\]
In particular this scalar is zero for the realization of
any class in \(H^3_{\rm M}(Z,\Z/2(2))\).
\end{lemma}
\begin{proof}
Let \(e_i\) be pullback by the map setting coordinate \(i\)
to \(O_i\). The evaluation sum kills every class in the
image of any \(e_i\) by cancellation in pairs. We may
therefore replace \(x\) by \(\prod_i(1-e_i)x\).
This projector kills geometric cohomology through degree two
and selects exactly the indicated tensor in degree three.
The Hochschild--Serre filtration as in Lemma~\ref{filter23}
then shows that geometric restriction is injective on the
projected group. Indeed an idempotent raising a finite
filtration on its positive part kills that part.

For a root \(r_j\) on one curve, the function \(x-r_j\)
has divisor \(2(r_j,0)-2(O)\). Its square root gives an
\'etale double cover, obtained locally by dividing the
function by the square of a local equation of the half
divisor before taking the square root. This represents
the corresponding two-torsion point under Kummer.
At \(O\) the leading unit is \(1\) in the parameter
\(-x/y\). At the chosen interior point its sign is
positive for the first root and negative for the other
two. Thus the difference of the two evaluations is exactly
the form \(l_i\) in \(H^1(\R,\F_2)\).
These classes span in each factor. Their exterior cup
products realize every geometric tensor. By the injectivity
just proved they compute the required evaluation after
projection. The sum for such a product is the cup product
of the three differences, and the cube of the generator in
degree one is the nonzero class in degree three by cyclic
group cohomology. Finally the motivic pullback to every
point is zero. In degree three and weight two the field
cycle complex uses codimension two on the one-simplex,
where there are no such cycles, also with finite coefficients.
Realization commutes with pullback, proving the assertion.
\end{proof}

\begin{theorem}[Vanishing inside the coincident-field case]\label{real24}
In Theorem~\ref{residue23} suppose \(K\) is real and
\(\Q(A[2])=\Q(E[2])\) is totally real. Identify the two
planes by their unique Galois isomorphism. If \(T_A\)
does not correspond to \(T_E\), then \(U_Y=0\).
In particular, given any Serre curve \(A\) with positive
discriminant, this holds for every negative quadratic
twist \(E\) of \(A\) and every real quadratic \(K\).
\end{theorem}
\begin{proof}
Existence of the isomorphism was proved in
Corollary~\ref{last23}. Its uniqueness follows from the
trivial center of \(\operatorname{GL}_2(\F_2)\).
If the image were nonzero we could take a nonzero quotient
class with a representative killed by two. Lift that
representative motivically at level two and apply the
projector \(P\) in Theorem~\ref{mixbound23}. Its geometric
restriction must be nonzero. Otherwise the proof of
Lemma~\ref{filter23} with \(c=1\) would give zero in the
quotient. By Corollary~\ref{last23} the restriction is
entirely in the triple tensor.

Write \(V\) for the common plane and extend to \(\F_4\).
Take a nonzero eigenvector \(z\) of a three-cycle and
let \(\bar z\) be its coefficient conjugate. A transposition
maps \(z\) to \(a\bar z\) with \(a^3=1\). Even if the
auxiliary factors are permuted, it interchanges the two
pure cubes. The unique possible nonzero binary tensor is
therefore
\[
              z^{\otimes3}+\bar z^{\otimes3}.
\]
The map \(V^\vee\to\F_4,\ l\mapsto l(z)\) is a binary
isomorphism since \(z,\bar z\) are independent. Writing
\(a_0=l_A(z)\), \(b_0=l_E(z)\), the test of
Lemma~\ref{eight24} gives
\(\operatorname{Tr}_{\F_4/\F_2}(a_0 b_0^2)\).
The real splitting of \(K\) justifies applying that lemma
on \(A\times E\times E\). Both scalars are nonzero and
\(b_0^2=b_0^{-1}\). The trace is one precisely when
\(a_0\ne b_0\), a contradiction in the asserted case.
For a twist by \(d<0\), roots \(r_i\) become \(d r_i\)
under the natural identification on two-torsion, reversing
their order. This proves the last assertion.
\end{proof}

For example \(A:y^2+y=x^3-x\) has discriminant \(37\)
and the Serre image recorded in \cite{lm37new}.
For its twist by \(-1\) the test works at every real
quadratic field. When the first root points correspond
the test evaluates to zero even on the nonzero candidate.
For imaginary \(K\) the two separate real slots used here
are unavailable.

\subsection{Product decompositions and the cost of denominators}

Here are two ways of dispensing with individual divided
cycles. The first uses a product over the ground field.
The second measures the loss if ordinary powers alone are
available. We also specify the precise weakening in higher
codimension needed by the comparison argument.

For \(2\le p<g\), write \(U_Y^p\) for the image of
\(\CH^p(Y)_{\tor}\) in \(Q^{\rm int}_{g-p}(Y)\), so
\(U_Y^2=U_Y\). Write \(N_Y^p\subset U_Y^p\) for the
subgroup generated by the images under the motivic
boundary and then quotient of the kernels of
\[
 H^{2p-1}_{\rm M}(Y,\Z/m(p))\longrightarrow
 H^{2p-1}_{\rm et}(Y,\mu_m^{\otimes p}),\qquad m\ge 2.
\]
In particular \(N_Y^2=0\) by Lemma~\ref{filter23}.

\begin{theorem}[Products without polarizations]\label{blocks24}
Suppose \(Y=\prod_{i=1}^s Y_i\) over \(k\), with positive
dimensional abelian factors of dimensions \(g_i\).
If \(s\ge 2p\), then \(U_Y^p=N_Y^p\).
If \(s=2p-1\), the group \(U_Y^p/N_Y^p\) has order at
most
\[
                   B_p^{\,\prod_i(2g_i)}
\]
in the family of Lemma~\ref{forms23}, for one integer
\(B_p\) depending only on \(Y_0/k_0,d_0,p\). Each class
has a lift to \(\CH^p(Y)_{\tor}\) killed by \(B_p\)
modulo the subgroup generated there by the same boundaries.
For \(p=2\) this gives actual bounded torsion representatives
on every product of three factors and \(U_Y=0\) on every
product of four or more factors, with no polarization
hypothesis. The vanishing requires no uniformity assumptions.
\end{theorem}
\begin{proof}
For each \(i\) put \(e_i\) equal to pullback by setting
factor \(i\) to zero and let \(P=\prod_i(1-e_i)\).
Applied to a torsion class, \(e_i\) gives the exterior
product of the fundamental cycle of \(Y_i\) with the
restriction of that class to the complementary product.
The latter is torsion and hence has degree zero if it is
a zero-cycle. This exterior product is the Pontryagin
product of the two insertions at zero, both in the
augmentation ideal. The maps commute and preserve torsion,
so \(Pw-w\) is decomposable. This argument needs the
product and its projections over \(k\).

In geometric cohomology \(P\) keeps exactly the terms
having positive degree in every factor. In degrees below
\(s\) it is zero. As in Lemma~\ref{eight24}, restriction
to geometric cohomology is injective on the projected
arithmetic group in degree \(2p-1\le s\). If the inequality
is strict, this projected group vanishes. Lifting torsion
by a motivic boundary and applying \(P\) proves the equality
claimed in this case. For equality of the degrees the
only surviving geometric module is
\[
       \left(\bigotimes_i H^1_{\rm et}((Y_i)_{\bar k},
                             \Z/m)\right)(p).
\]
Its rank is the product in the statement.
The argument of Lemma~\ref{forms23} applied in degree
\(2p-1\) and twist \(p\) gives \(B_p\). The absolute
value of each twisted eigenvalue is still the inverse
square root of the residue cardinality. For a fixed
prime power \(m\), two projected motivic lifts with the
same geometric realization differ by a class with zero
arithmetic realization. Their boundaries therefore agree
modulo the indicated subgroup. Multiplication by \(B_p\)
takes each projected lift into that kernel. Counting the
possible invariant values and taking nested primary images
as in Lemma~\ref{filter23} proves the assertion. No
higher-weight comparison injection was used.
\end{proof}

For the second method let \(d_i>0\) be any integers for
which \(d_i\theta^{[i]}\) have integral cycle representatives
over \(k\), with \(d_1=1\). Ordinary powers give \(d_i=i!\).
Put
\[
 h_1=d_{g-1},\qquad
 h_2=\operatorname{lcm}\left(d_{g-2}d_2,
              \frac{d_{g-1}}{\gcd(d_{g-1},g-2)}\right),
 \qquad L_\theta=\delta^2 h_1h_2.
\]

\begin{proposition}[Separate costs in degrees one and two]\label{cost24}
The order and representative bounds in
Theorem~\ref{uniform23} hold for \(L_\theta U_Y\), and
even for \(L U_Y\) with \(L\) the greatest common divisor
over any nonempty collection of these choices on \(Y\).
With ordinary powers one may take
\[
       L_\theta=\delta^2 (g-1)!\,
                       \operatorname{lcm}(2(g-2)!,(g-1)!).
\]
For a principal polarization it is sufficient for the
unscaled assertion that the minimal curve class
\(\theta^{[g-1]}\) be represented by a cycle over \(k\).
\end{proposition}
\begin{proof}
Use \(T_a\) in the cohomological normalization of
Theorem~\ref{uniform23}. Only multiples \(d_a d_{g-a}T_a\)
are required as integral correspondences, obtained from
the chosen cycles. With \(I\) the identity, use the
integral operators
\[
 R_2=h_2(\delta I-T_{g-2}+(g-2)T_{g-1}),\qquad
 R_1=h_1(\delta I-T_{g-1}),\qquad R_0=I-\pi_0 .
\]
The divisibilities defining \(h_2\) suffice for both
coefficients. On geometric degrees \(2,1,0\), respectively,
these operators vanish by the insertion and deletion
calculation. On torsion modulo products their respective
multipliers are \(\delta h_2,\delta h_1,1\). Thus
\(R_0R_1R_2\) kills \(F^1\) in total degree three, since
its successive targets are \(F^2,F^3,F^4=0\).
An integral linear combination of these composites for
different choices still kills \(F^1\). Its multiplier
can be made \(L\) by B\'ezout, using a finite subcollection
since ideals of \(\Z\) are finitely generated. The
factorization and counting in Lemma~\ref{filter23} apply
with this composite or linear combination in place of
\(R^3\). For ordinary powers, \(g-2\) is coprime to
\((g-1)!/(g-2)!=g-1\), and in fact
\((g-1)!/\gcd((g-1)!,g-2)=(g-1)!/(g-2)\).
Taking the least common multiple with \(2(g-2)!\)
gives the displayed formula, since \(g-1\) is coprime
to \(g-2\).

For the last assertion take an integral curve cycle \(C\)
representing \(\theta^{[g-1]}\). For clarity, each
\(C^{*j}/j!\) in rational cohomology is realized by an
integral cycle. For an integral curve this follows by
using the addition map on its \(j\)-th symmetric product.
The quotient of its ordered power has generic degree \(j!\)
and proper pushforward gives the required equality, also
if the image has smaller dimension. For a signed sum of
curves expand the divided power by the multinomial formula,
keeping integer powers of the signed coefficients.
This is the curve case of the Pontryagin divided powers
of \cite{mp22}. On homology the class of \(C\) is the
sum of the dual pairs of a symplectic basis since
\(\delta=1\). Exterior multiplication and division by
\(j!\) give the sum of products of \(j\) distinct pairs,
dual to \(\theta^{[g-j]}\). Thus one can take every
\(d_i=1\).
\end{proof}

The last condition is substantive. Beckmann and de Gaay
Fortman \cite{bdg24} study integral Fourier transforms
and minimal classes. Engel, de Gaay Fortman and Schreieder
\cite{egs24} obtain an evenness obstruction for very
general complex principally polarized abelian varieties
in dimension at least four. Their very general statement
does not settle individual number-field cases. Neither
the product argument nor the assertion for ordinary
powers assumes that a minimal class is always algebraic.

\subsection{Splitting fields and distinct auxiliary curves}

The slots need not split over an abelian extension. We first
give the simultaneous image argument at small primes. Write
\(G=G_{\Q}\), and let \(L/\Q\) be finite Galois such that
\[
 \Gal(L/\Q)\text{ has no quotient isomorphic to } S_3
 \text{ or to }\operatorname{PGL}_2(\F_\ell)
 \text{ for any prime }\ell\ge5 .                        \tag{Q}
\]
In particular every nilpotent Galois group is allowed,
as are all groups of odd order and the group \(A_4\).
Indeed the excluded groups have even order, and
\(\operatorname{PGL}_2(\F_\ell)\) for \(\ell\ge5\)
has order \(\ell(\ell^2-1)>12\) and contains a nontrivial
perfect subgroup as seen below. Also \(A_4\) has no
normal subgroup of order two. Put \(H=G_{L\Q^{\rm ab}}\),
where \(\Q^{\rm ab}\) is the maximal abelian extension.
For an elliptic curve \(D/\Q\) put
\(V_D=H^1_{\rm et}(D_{\overline{\Q}},\F_2)\).

\begin{lemma}[Joint images under the quotient condition]\label{joint24}
For a Serre curve \(D\), the image of \(H\) on geometric
first cohomology modulo any odd prime \(\ell\) is
\(\operatorname{SL}_2(\F_\ell)\), and its image on
\(V_D\) is cyclic of order three. For any finite list
of Serre curves \(D_i\) the joint modulo two image of
\(H\) is the full commutator subgroup \(M\) of their
joint \(G\)-image. It is an elementary abelian three-group.
In the joint modulo four image of the subgroup of \(H\)
fixing all \(V_{D_i}\), write the matrices as \(1+2B_i\).
The tuples of reductions \((B_i)_i\) form a binary space
\(J\) in the sum of the trace-zero matrix spaces.
Under conjugation by \(M\) let
\[
              J'=\left(1-\sum_{m\in M}m\right)J .
\]
The projection of \(J'\) in every slot is a plane, and
every nonzero member of this plane has determinant one.
\end{lemma}
\begin{proof}
Write \(N=G_L\), so \([G,N]\subseteq H\). For odd
\(\ell\) the full image over \(\Q\) is
\(\operatorname{GL}_2(\F_\ell)\) by Theorem~\ref{residue23}.
For \(\ell\ge5\), the image of \(N\) is normal and
nonscalar by \textup{(Q)}. Its orbits in the projective
line form an invariant partition. Double transitivity
forces transitivity of this subgroup, since the singleton
partition would make it scalar. The quotient of the full
image by the image of \(N\) is therefore a quotient of
a point stabilizer, hence solvable by triangularity.
The special linear group is perfect: commutation with
\(\operatorname{diag}(a,a^{-1})\), \(a^2\ne1\), produces
all upper and lower elementary unipotents within it.
Thus it lies in the image of \(N\) and the image of
\([G,N]\). At \(\ell=3\) the projective group acts
faithfully as \(S_4\) on its four points by the order
count. The image of \(N\) there contains \(A_4\):
otherwise it lies in the normal four-group by the
normal subgroups of \(S_4\) (or their conjugacy class
sizes), producing the excluded \(S_3\) quotient.
A lift in \(N\) of a nontrivial elementary unipotent
up to scalar has either it or its negative as image.
Squaring and taking powers recovers the unipotent.
Commuting with a diagonal matrix of ratio \(-1\)
puts these generators in the image of \([G,N]\).
The determinant is trivial on \(H\) in all cases.

For the joint binary action write \(J_0\) for the image
of \(G\) in the product of the groups \(S_3\), and \(M_0\)
for its intersection with the product of alternating
groups. The quotient \(D_0=J_0/M_0\) is the group of
signs, identified with any Sylow two-subgroup by the
order count. Thus \(J_0=M_0\rtimes D_0\).
On the ternary vector space \(M_0\) the coordinate
actions of \(D_0\) are nontrivial signs, since each
residual image is full. Commuting involutions are
simultaneously diagonalizable over \(\F_3\), so there
are only nontrivial signs on this space and its
subquotients. In particular \([D_0,M_0]=M_0=M\).

Write \(N_0\) for the image of \(N\). If \(M\) were
not contained in \(N_0\), then \(J_0/N_0\) would have
a nonzero normal ternary subgroup \(M/(M\cap N_0)\),
complemented by the image of the Sylow two-subgroup.
Project this ternary space onto one one-dimensional
sign constituent and the complement onto its acting
sign. The semidirect product law gives a surjection
onto \(\F_3\rtimes\{\pm1\}\simeq S_3\), contrary to
\textup{(Q)}. Thus \(N_0\) contains \(M\), so \([G,N]\)
maps onto \(M\). As \(H\) is contained in the closed
commutator of \(G\), its image is precisely \(M\).
This part used only full residual images.

In one slot the modulo four image over \(\Q\) contains
\(1+2E_{12}\) in suitable coordinates by the square
argument in Corollary~\ref{last23}, or its dual.
The congruence kernel at this level adds the reductions
of its matrices. Conjugation on them factors through
the residual image. For
\(s=\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)\)
the conjugates of \(E_{12}\) by \(1,s,s^2\) are
\(E_{12},E_{21},I+E_{12}+E_{21}\), in some order.
Their differences span a plane \(W\) with nonzero elements
\[
             E_{12}+E_{21},\quad I+E_{12},\quad I+E_{21}.
\]
All three have determinant one. Conjugation by \(s\)
permutes them transitively. A lift of \(s\) exists in
\(N\) by the preceding paragraph, so the differences
are images of commutators with \(N\). Thus the image
of \(H\) contains \(1+2W\). Given an element of \(H\) realizing such a
matrix, cube it to kill every residual action while
retaining that matrix. This gives the claimed individual
projections inside \(J\) without asserting independence.
Trace zero follows from the cyclotomic determinant.
The group \(M\) acts on \(J\) by conjugation, independently
of lifts. The displayed sum is averaging since \(|M|\)
is odd. On trace-zero matrices the fixed space is the
scalar line and the complementary plane is \(W\), as
seen in the same basis. This proves the assertion.
\end{proof}

\begin{theorem}[One auxiliary curve with general slot actions]\label{nil24}
Theorem~\ref{abelres23}, including the bound \(u+v\),
holds for finite extensions \(F_i/\Q\) contained in one
Galois extension satisfying \textup{(Q)}, without assuming normality of
the fields themselves. The auxiliary curve \(E\) is
still arbitrary.
\end{theorem}
\begin{proof}
Take \(L\) as in the statement.
The same algebraic correspondences as in
Theorem~\ref{abelres23} work. Over \(H\) all slots are
fixed. For odd primes the marked plane has special linear
image, hence is absolutely irreducible. A nonzero mixed
invariant would embed its dual in a sum of determinant
lines and copies of the auxiliary tensor square. Projecting
to one copy and removing the alternating line leaves the
symmetric square. In the trace-pairing argument of
Theorem~\ref{residue23} the nilpotent matrix alternative
is still impossible. In the other alternative the
projective image of the embedded plane has an abelian
normal subgroup of index at most two, being a quotient of
a subgroup of the monomial group. The marked projective
special linear group is generated by elements of odd order
and is nonabelian, so admits no such subgroup. This also
covers \(\ell=3\).

At two denote the residual actions by \(\rho_A,\rho_E\).
The group \(H\) acts on \(E[2]\) through a subgroup of
the alternating group. A mixed invariant has no contribution
from determinant lines, by the three-cycle on \(A[2]\).
A nonzero contribution from a pair forces
\(\ker(\rho_E|_H)\subseteq\ker(\rho_A|_H)\), since an
element acting by a three-cycle on just the marked plane
has no fixed vector. Thus both images on \(H\) have order
three and their kernels there agree. The action by
conjugation of \(G\) on this common cyclic quotient
shows that the two signs agree. The image on \(E[2]\)
is then \(S_3\). The joint commutator argument of
Lemma~\ref{joint24} uses only these full residual images,
so the commutator is a graph on the two alternating groups.
The kernel of the first projection in the joint group
lies in the second alternating group by the equal signs.
If nontrivial, commuting it with an element of negative
sign puts that entire second alternating group into
the commutator, contradicting the graph. Both residual
fields are therefore equal.

In this last case choose \(\sigma\in H\) acting on the
marked cohomology modulo four by \(1+2B_A\) with
\(B_A\in W\) nonzero as in Lemma~\ref{joint24}.
On the auxiliary plane the action is \(1+2B_E\) by
equality of fields, with \(\operatorname{tr} B_E=0\).
On each pair the reduction of half the difference from
the identity on the triple tensor is the sum of the
three one-slot operators \(B_A,B_E,B_E\). Its square
is the identity by Cayley--Hamilton and commutativity
between slots. The same holds on terms with a determinant
line using only \(B_A\). Consequently invariants have
exponent at most two as in Corollary~\ref{last23}.
The same counting argument for pair orbits applies
because \(H\) fixes all slots and still supplies the
three-cycle. This gives \(u+v\).
\end{proof}

Now take three Serre curves \(D_1,D_2,D_3\), allowing
repetitions. Regard the two eigencharacters of \(M\)
on the \(i\)-th plane over \(\F_4\) as
\(\lambda_i,-\lambda_i\in M^\vee=\operatorname{Hom}(M,\F_3)\)
by choosing a primitive cube root in \(\F_4\).
The following condition is independent of the choices:
\[
             \epsilon_1\lambda_1+\epsilon_2\lambda_2+
             \epsilon_3\lambda_3=0,\qquad
                  \epsilon_i\in\{1,-1\}.                 \tag{*}
\]
It means that the three lines coincide or that they
are three distinct lines spanning a plane. Indeed a sum
with all coefficients nonzero cannot have exactly two
proportional terms with an independent third. Conversely
a dependence among three distinct lines in a plane
has all three coefficients nonzero. In either case the
signs solving \((*)\) are unique up to simultaneous reversal.
Conjugation by \(G\) acts on the three characters by the
signs of their respective residual permutations. Uniqueness
therefore forces the three sign characters to agree.
Two proportional characters correspond to equal division
fields by the graph argument above, since the equality of
the two sign characters also follows from proportionality.

\begin{theorem}[Three possibly different curves]\label{three24}
Let \(Y=\prod_{i=1}^3\Res_{F_i/\Q}(D_i)_{F_i}\)
with all \(F_i\) contained in one Galois field \(L\)
satisfying \textup{(Q)}. We allow \(F_i=\Q\). If \((*)\) fails, then \(U_Y=0\).
Otherwise let \(u_3\) count the orbits on the product
of the three embedding sets, and \(v_3\) those orbits
whose stabilizer acts by even permutations on \(D_1[2]\).
Then \(U_Y\) is an elementary abelian two-group of rank
at most \(u_3+v_3\), with representatives killed by two.
In particular a common discriminant field alone is
insufficient for a possible nonzero class.
\end{theorem}
\begin{proof}
The projection of Theorem~\ref{blocks24} leaves just
triples of slots, one from each factor. All are fixed
by \(H\) for the given \(L\).
At an odd prime work over \(\overline{\F}_\ell\).
Write \(V_i'\) for the three planes and \(K_i\) for the
kernel on \(V_i'\) in \(H\). By Lemma~\ref{joint24}
each plane has full special linear image. An invariant
would give an injection
\((V_1')^\vee\to V_2'\otimes V_3'\).
If \(K_2\) acts nonscalarly on \(V_3'\), it acts
irreducibly there. Indeed any invariant line would give
an entire orbit of invariant lines by normality. The
orbit has at least three elements since the special
linear image is irreducible and generated by odd-order
elements, and a subgroup preserving each of three lines
is scalar. Projecting the injection onto a nonzero
\(V_3'\)-component gives a \(K_2\)-isomorphism. By
Schur's lemma the image of the injection is then
a line in \(V_2'\) tensored with all of \(V_3'\),
contradicting irreducibility under \(H\).

Permuting indices shows that every \(K_i\) acts by
scalars on every plane. More precisely the projective
kernels also coincide. An element scalar on one plane
acts by \(1\) or \(-1\) there. Its commutators with all
of \(H\) act by scalars on every plane by the preceding
argument. Hence on every plane it centralizes the
projective image. Such an element is scalar, since
commuting projectively with each elementary unipotent
forces commuting linearly by its nonzero trace, and the
common centralizer is scalar. Now lift
\(\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\)
on one plane to \(H\). Its image on each plane has
projective order two. Its square on each is \(-I\),
since a determinant-one involution in odd characteristic
is scalar. Its square on the triple tensor therefore
excludes invariants.

At two, invariance under \(M\) leaves exactly the two
opposite eigenlines prescribed by \((*)\), or none.
An element of the stabilizer with negative sign
interchanges them. This proves the dimension count
modulo two, using that invariants on each orbit are
determined by one value. To exclude order four, the
space \(J'\) of Lemma~\ref{joint24} projects onto each
of the three planes \(W\). Each zero-coordinate condition
therefore removes one quarter of its elements. Some
tuple has all three entries nonzero. Lift it to \(H\).
The square of the sum of the three one-slot operators
is \(I+I+I=I\) over \(\F_2\). This is again the reduction
of the square of half the difference from the identity
on the tensor modulo four. Thus every invariant is
killed by two. Apply the restriction and counting argument
of Theorem~\ref{blocks24} with \(p=2\), retaining only
these invariant spaces. This also proves the assertion
on representatives.
\end{proof}

The binary relation itself can be illustrated without
large-image assumptions. The splitting fields of
\(X^3-a\) for \(a=2,3,6,5\) have group \(S_3\) by
Eisenstein and their nonsquare discriminants. They have
the same quadratic field \(\Q(\zeta_3)\). Over that
field the three classes \(2,3,5\) are independent modulo
cubes, by valuations above these primes (the ramification
indices are one or two). The characters for \(2,3,6\)
are dependent by multiplication of cube roots, while
those for \(2,3,5\) are independent by Kummer theory.
For \(p>5\), \(p\equiv1\bmod3\), complete splitting is
equivalent to \(a^{(p-1)/3}=1\bmod p\). Exactly two
of the first three fields can never split completely.
This example concerns the residual test alone. The curves
\(y^2=x^3-a\) have complex multiplication and are not
instances of the Serre-curve hypothesis.

\begin{corollary}[All totally real slots]\label{allreal24}
In Theorem~\ref{nil24}, let all the \(F_i\) be totally
real. If the common two-division field is totally real
and the first root points do not correspond, then \(U_Y=0\).
The same holds for the two-primary image assuming only
that the common residual image is \(S_3\) and the marked
curve has the nonzero congruence plane of
Lemma~\ref{joint24} over \(H\).
\end{corollary}
\begin{proof}
The binary part of Theorem~\ref{nil24} needs only the
two indicated image conditions. If a nonzero class existed
in that part we could work at level two, just as in
Theorem~\ref{real24}. All slots are real. Restriction
to the marked factor and any two auxiliary slots, with
the remaining slots at zero, tests their individual
triple component by Lemma~\ref{eight24}. With the notation
of Theorem~\ref{real24} the value at any pair has form
\(c z^{\otimes3}+c^2\bar z^{\otimes3}\), \(c\in\F_4\),
since a three-cycle fixes the slots. A lift of a transposition
takes this pair to a possibly different pair with coefficient
\(c^2\), by Galois invariance. Interchange of the auxiliary
slots gives no sign in characteristic two. Writing
\(d=a_0/b_0\ne1\), the two tests give
\(\operatorname{Tr}(cd)=\operatorname{Tr}(c^2d)=0\).
If \(c\ne0\) both products equal one, forcing \(c=1\)
and \(d=1\). Hence all pair components vanish, as do
the determinant components by the three-cycle. This
contradicts the required nonzero geometric restriction.
\end{proof}

\begin{corollary}[Real places and the three-character relation]\label{tripreal24}
In Theorem~\ref{three24} assume \((*)\) and suppose all
three \(F_i\) and two-division fields are totally real.
Choose eigenvectors \(z_i\) on the three planes with the
signed characters summing to zero. Normalize them so
that a fixed element of common negative sign takes
\(z_i\) to \(\bar z_i\). If
\[
              \prod_{i=1}^3 l_i(z_i)\ne1
\]
with \(l_i\) the real forms in Lemma~\ref{eight24}, then
\(U_Y=0\). When the division fields coincide this criterion
holds precisely when exactly two of the three first root
points agree under the unique identifications.
\end{corollary}
\begin{proof}
A negative sign exchanges the eigenlines. If it takes
\(z_i\) to \(a_i\bar z_i\), scaling \(z_i\) by \(a_i\)
gives the required normalization since conjugation squares
elements of \(\F_4\). No scalar ambiguity remains for
the chosen signs and element. For each triple of slots
the residual component is
\(c(z_1\otimes z_2\otimes z_3)\) plus its conjugate.
The chosen element takes this coefficient to \(c^2\)
on the transported triple. Exactly as in
Corollary~\ref{allreal24}, the two real evaluations
force \(c=0\) when the displayed product is not one.
Here we restrict the projected motivic class at level
two to the three slots and set all others to zero.
Vanishing of all its geometric components suffices by
Theorem~\ref{blocks24}. For identical fields one can
take the same normalized eigenvector on all three planes.
The three forms correspond bijectively to the three
nonzero scalars. Three such scalars have product one if
all are equal or if all are distinct, and only then.
\end{proof}

\section{Regulators from all subfield relations}\label{regsec23}

We now remove condition (P), the two-torsion hypothesis and
normality of the individual fields from the regulator identity.
The use of an augmented complex accounts both for its free
part and for the integral relations in lower degrees.
Regulator quotients from permutation relations are classical
\cite{dd23}. Caputo \cite{caputo23} relates regulator constants
for Brauer relations to group cohomology, including applications
to Mordell--Weil groups. Here the correction is expressed using all the
cohomology groups of a specified integral complex, including
when the virtual permutation representation is nonzero.

Let \(F_1,\ldots,F_s\) be finite separable extensions of a
number field \(k\), \(s>0\), with degrees \(n_i\), such that
their compositum \(D\) has degree \(N=\prod_i n_i\).
Write \(S=\{1,\ldots,s\}\), let \(F_J\) be the compositum
for \(J\subseteq S\), and set \(F_\varnothing=k\).
For an abelian variety \(A/k\) with a fixed symmetric ample
line bundle put \(M_J=A(F_J)/A(F_J)_{\tor}\), as a sublattice
of \(M=M_S\), with the absolute canonical height pairing.
We denote by \(\operatorname{Reg}(L)\) the Gram determinant
on any such lattice or its projected lattice, with value one
for rank zero. Write \(V=M\otimes\Q\). Let \(e_i\) be trace
from \(D\) to \(F_{S\setminus\{i\}}\) divided by \(n_i\),
viewed as an endomorphism of \(V\), and put
\[
       P_*=\prod_{i=1}^s(1-e_i),\qquad L_*=P_*M .
\]
Use the complex \(C^j=\bigoplus_{|J|=j}M_J\) with the
incidence signs of Proposition~\ref{cube22}. Append
\(M\to L_*\) given by \(P_*\), putting \(L_*\) in degree
\(s+1\). Denote its cohomology by \(H^j_*\) and put
\(\epsilon_j=(-1)^{s-j}\) for \(0\le j\le s\).

\begin{theorem}[The integral subfield formula]\label{cube23}
The augmented complex is rationally exact, and all \(H^j_*\)
are finite and killed by \(N\). Its last group is zero and
\[
 H^s_*=
 \left(M\Big/\sum_{i=1}^s M_{S\setminus\{i\}}\right)_{\tor}.
\]
Even with torsion points present one has
\[
 \prod_{J\subseteq S}\operatorname{Reg}(M_J)^{\epsilon_{|J|}}
   =\operatorname{Reg}(L_*)\,
       \prod_{j=0}^s(\# H^j_*)^{-2\epsilon_j}.
\]
\end{theorem}
\begin{proof}
The embeddings of \(D\) into a normal closure form exactly
the Cartesian product of the individual embedding sets,
by injectivity of restriction and the degree hypothesis.
Record a point by all its conjugates. In this array \(e_i\)
averages the \(i\)-th coordinate with the others fixed.
Thus these are commuting idempotents. They are orthogonal
projections since the absolute height is Galois invariant
and equals the average of the pairings in the array. For
\(T\subseteq S\) put
\[
 P_T=\prod_{i\in T}(1-e_i)\prod_{i\notin T}e_i,
 \qquad V_T=P_TV .
\]
These are mutually orthogonal projections summing to one.
The rational span of \(M_J\) is \(\bigoplus_{T\subseteq J}V_T\),
since averaging all slots outside \(J\) is the normalized
trace to \(F_J\). This also proves that the appended maps
form a complex. In a fixed summand \(V_T\) the maps are
signed identities on the subsets containing \(T\). For
\(T\ne S\) fix \(i\notin T\). When present, delete \(i\)
with sign \((-1)^{\#\{h\in J:h<i\}}\), giving zero when
absent. Composing in both orders with the differential and
adding gives one, since all other additions cancel in pairs.
For \(T=S\) the last map is the identity.

This contracting homotopy multiplied by \(N\) is integral.
Indeed \(NP_T M\subseteq M_T\), since after expanding the
product every term is an integer multiple of the trace
to a subfield of \(F_T\). In detail, averaging the slots
of \(U\supseteq S\setminus T\) has denominator
\(\prod_{i\in U}n_i\) and numerator the trace to
\(F_{S\setminus U}\) on actual points. Thus deletion lands
in the required lattice, even if fixed points modulo torsion
do not lift to fixed points. At the last step \(NL_*\subseteq M\)
by the same calculation. This proves annihilation.
Surjectivity gives the zero last group. The unaugmented
top quotient maps onto \(L_*\) with finite kernel by
rational exactness. That kernel is its torsion subgroup.

For the determinant, choose any full lattice in each \(V_T\).
In every term take the orthogonal sum of these reference
lattices over the indicated \(T\), including the last term.
The resulting reference complex is integrally contractible.
Its alternating product of covolumes is one, since a proper
\(T\) occurs with total coefficient zero and \(S\) cancels
against the last term. For a bounded complex of lattices
exact over \(\Q\), choose bases of the boundaries, bases of
the kernels, and lifts of the next boundary bases.
The kernels together with the lifts give bases of the terms.
Replacing a kernel basis by the boundary basis multiplies
the absolute determinant in degree \(j\) by \(\#H^j_*\).
The alternating product of determinants of boundary bases
together with lifted next boundaries is independent of those
choices, since a basis change occurs twice with opposite
exponents and changing lifts adds only earlier columns.
Comparing with the reference complex, the alternating product
of the actual covolumes, including exponent \(-1\) at \(s+1\),
is therefore \(\prod_j(\#H^j_*)^{-\epsilon_j}\) over
\(0\le j\le s\). Squaring proves the formula.
\end{proof}

For the \(G_k\)-set \(\Omega_i\) of embeddings of \(F_i\)
let \(W_i=\ker(\Q[\Omega_i]\to\Q)\) be the augmentation
representation. The same Cartesian product gives
\[
 \prod_J L(A/F_J,z)^{\epsilon_{|J|}}
       = L(A/k,\bigotimes_i W_i,z)
\]
as an identity of Euler products over the finite places, initially in a right half-plane.
Indeed expand \(\bigotimes_i(\Q[\Omega_i]-1)\) in the
representation ring and apply Artin induction of local
factors. At a ramified place the permutation module decomposes
into the orbits of the decomposition group, one for each
place above it. On inertia invariants of an induced summand
the residue Frobenius cycles the residue embeddings, returning
after the residue degree with the Frobenius of the extension.
Taking the determinant gives its Euler polynomial with the
correct norm. This accounts for all bad places as well.

\subsection{A two-valued quotient in the simultaneous towers}

Now \(k=\Q\), the fields are independent quadratic fields and
\(A/\Q\) is elliptic. Use the height for the origin. Let
\(\chi\) be the product of their quadratic characters,
\(A^\chi\) the twist, \(r_J=\rk A(F_J)\), and put
\[
 \Delta_*=\prod_J [F_J:\Q]^{\epsilon_{|J|}r_J},\qquad
 I_*=[L_*:\iota(A^\chi(\Q)/A^\chi(\Q)_{\tor})],
\]
where \(\iota\) is induced by the twisting isomorphism over
\(D\). Let \(\operatorname{Reg}_F(C)\) denote the regulator of
an elliptic curve over \(F\) for the absolute pairing multiplied
by \([F:\Q]\) before taking the determinant. Write
\[
 \mathcal R=
 \frac{\prod_J\operatorname{Reg}_{F_J}(A)^{\epsilon_{|J|}}}
      {\operatorname{Reg}_\Q(A^\chi)}.
\]

\begin{corollary}[A local and global quotient]\label{localcube23}
The index \(I_*\) is finite, its quotient is killed by \(2^s\),
and
\[
 \mathcal R=\Delta_* I_*^{-2}
            \prod_{j=0}^s(\#H^j_*)^{-2\epsilon_j}.
\]
Under (P) and \(A(D)[2]=0\), for the support size \(a\)
of Proposition~\ref{cube22},
\[
               \mathcal R=\begin{cases}
                      2 & a\text{ odd},\\
                      1 & a\text{ even}.
                           \end{cases}
\]
If the Tate--Shafarevich groups of the curves over the
displayed fields are finite, let \(\mathcal B_F(C)\) be
the BSD quotient of \cite[Conjecture~2.1]{dd23} divided by
\(\operatorname{Reg}_F(C)\). Then
\[
       \frac{\prod_J\mathcal B_{F_J}(A)^{\epsilon_{|J|}}}
                 {\mathcal B_\Q(A^\chi)}
                  =\mathcal R^{-1}.
\]
The last identity assumes no leading coefficient formula.
\end{corollary}
\begin{proof}
The projector \(P_*\) is the character average for \(\chi\).
The image of \(\iota\) lies in \(L_*\), and \(2^sP_*\)
is the signed trace on actual points, which descends to
a point on the twist. This proves the index assertions.
Absolute heights are unchanged by the twisting isomorphism.
Passing to the larger lattice divides the Gram determinant
by \(I_*^2\), and changing the height convention on each
field gives \(\Delta_*\). Apply Theorem~\ref{cube23}.

For (P) put \(b=s-a\). The ranks \(r_J\) equal the orbit
counts \(h_J\) in Proposition~\ref{cube22}, that is,
\(2^{|J|-1}\) plus another \(2^{|J|-1}\) if \(J\) avoids
the moved indices. Differentiating
\[
 \sum_J\epsilon_{|J|}r_J z^{|J|}
       =\tfrac12\big((2z-1)^s+(-1)^a(2z-1)^b\big)
\]
at one gives \(\log_2\Delta_*=s+(-1)^a b\).
For odd \(a\) the full character is absent, \(I_*=1\),
and the cohomological factor is \(2^{1-a}\) by
Proposition~\ref{cube22}. For even \(a\) the character
occurs once. At two its integral eigenline is the twist
lattice by odd torsion. In the regular quotient each
basis vector projects to the signed basis sum divided by the
order of the quotient, up to sign, while
the integral eigenline is generated by the signed sum.
Thus \(I_*=2^s\) for \(a=0\), and \(I_*=2^{s-1}\)
otherwise, with no odd factor by signed trace.
For \(a=0\) the augmented cohomology is zero. For even
\(a>0\) the \(a/2-1\) torsion groups in the unaugmented
complex survive, all in degrees of sign \(-1\), giving
the factor \(2^{a-2}\). The free top line disappears
by augmentation. Multiplying gives the two values claimed.

For precision, for a nonzero invariant differential \(\omega\),
the nonregulator factor is
\[
 \mathcal B_F(C)=
 \frac{\#\Sha(C/F)}
      {\#C(F)_{\tor}^{\,2}\sqrt{|\operatorname{disc}F|}}
 \prod_{v\nmid\infty}c_v|\omega/\omega_v^{\rm min}|_v
 \prod_{v\mid\infty}\Omega_v(\omega).
\]
Here \(c_v\) is the Tamagawa number, \(\omega_v^{\rm min}\)
a local minimal differential, and the archimedean factors
are the integral of \(|\omega|\) at real places and of
the positive measure \(|\omega\wedge\bar\omega|\) at complex
places. The product formula gives independence of \(\omega\).
The virtual permutation relation above now equals \(\chi\).
Move the negative terms to the right and include the
one-dimensional signed module on the right. A rational
intertwining isomorphism gives an isogeny of the corresponding
products of Weil restrictions with the twist on the right:
clear denominators on the two matrices inverse to each other,
act on copies of \(A\) over \(D\), and descend by equivariance.
Their composites are multiplications by a nonzero integer.
Multiplicativity and the invariance of the full BSD quotient
under isogeny and Weil restriction, as used in
\cite[Section~2.1]{dd23}, now give the last formula.
\end{proof}

In the towers of Corollary~\ref{towerX22} the choice of \(c\) on the positive-discriminant list is complex
conjugation. Thus on that list
the quotient is two exactly when the product character is
odd. On the list with \(c=1\) it is always one. For the
two lists in \cite[Theorem~Z]{strict} the same statements
apply on the enlarged tower with the indicated rank input.
The Selmer cohomology calculation itself applies without it.

There is also a useful link between those two lists and
Theorem~\ref{residue23}. Choose one curve from each list,
use either as the marked curve \(A\) and the other as \(E\).
For every quadratic \(K/\Q\) the two-primary subgroup of
\(U_{A\times\Res_{K/\Q}E_K}\) vanishes, unconditionally.
Indeed the two residual fields have group \(S_3\) with
quadratic subfields of opposite signs by the construction
of \cite[Theorem~Z]{strict}. They differ, and the argument
at two in Theorem~\ref{residue23} uses only this difference
and the full image at two. No adelic index assertion is
needed here.

\section{Orders of vanishing and the point module}
Take \(L/k\) as in Theorem~\ref{mark20}. Write \(L(A/F,s)\)
for the Hasse--Weil \(L\)-function over the field \(F\), in the
normalization with central point \(1\). We isolate the following
external input for the fields occurring below:
\[
 \textup{(R)}\qquad
 L(A/F,s)\text{ is meromorphic near }1,\qquad
 \ord_{s=1} L(A/F,s)=\rk A(F).
\]
It is the rank part of the number-field statement
\cite{bsdglobal20}. The verification record \cite{verifyglobal20}
describes the comparator statements and the versions checked.
We have not independently replayed the formal proof.
No assertion about a leading coefficient or finiteness of a
Tate--Shafarevich group is required here.

\begin{proposition}[A test by cyclic subgroups]\label{analytic20}
Fix \(d\). For \(H\) ranging over representatives of the
conjugacy classes of cyclic subgroups of \(G\), there are
integers \(b_H\) and \(a>0\) with
\[
     a[C(B)_d^\vee]=\sum_H b_H[\Q[G/H]]
\]
in the rational representation ring. Here \(^{\vee}\) denotes
the linear dual. Under \textup{(R)} for \(F=L^H\) with
\(b_H\ne0\),
\[
   \ord_{s=1}\prod_H L(A/L^H,s)^{b_H}
           =a\,\dim_\Q\mQ_d(A;B).
\]
In particular the order divided by \(a\) is independent of
the choice of a common denominator. The product has no pole at
one, even when some coefficients are negative.
\end{proposition}
\begin{proof}
A rational character takes equal values on generators of a
given cyclic group. Indeed the eigenvalues are roots of unity
and a change of generator acts on their sum by a cyclotomic
automorphism, which fixes the rational trace. Evaluate the
permutation characters at one generator for each cyclic
subgroup up to conjugacy. The entry in row \(K\), column \(H\)
counts cosets fixed by \(K\), so is zero unless \(K\) is
contained in a conjugate of \(H\). Ordering by increasing size
gives a triangular matrix with diagonal
\(|N_G(H)|/|H|>0\), where \(N_G(H)\) is the normalizer.
Solving over \(\Q\) and clearing denominators gives the asserted
character identity. It gives the identity of rational modules
in the stated group: after moving negative terms across, the
complexifications are isomorphic by ordinary character theory.
The vector space of intertwining matrices is defined by
rational linear equations. Its determinant polynomial is
nonzero somewhere over \(\mathbb C\), hence also somewhere
over the infinite field \(\Q\).

Apply the additive functional
\(V\mapsto\dim_\Q\operatorname{Hom}_G(V,\MW(A/L))\).
For a permutation representation a map is specified by an
\(H\)-fixed point vector at the identity coset, giving dimension
\(\rk A(L^H)\) by averaging. On the left the tensor-dual
identification and Theorem~\ref{mark20} give the claimed
dimension multiplied by \(a\). Orders add in products of
meromorphic functions, so \textup{(R)} proves the result.
\end{proof}

In Theorem~\ref{sign20} there is also a product without powers
or denominators. Given the rank assertion over \(k\) for the
individual twists, multiply \(L(A^{\chi_I}/k,s)\) over just
the independent sublists of length \(d\), with repeated
characters retained. The sum of their orders is the coefficient
of \(t^d\) in that theorem. In Proposition~\ref{profiles20} the
individual orders are already supplied by Kriz and Li.

\subsection{Comparison with central orders and harmonic heights}

We record the precise additional content of three external
comparisons. We treat the proposed results on the arithmetic
tensor curve as inputs and have not verified their proofs.
They are unnecessary for the integral statements above.

\begin{proposition}[The correction to the marked dimension]\label{compare23}
With the cyclic subgroups and coefficients of
Proposition~\ref{analytic20}, assume the abelian variety
central-order formula of \cite{atcxii23} for these fields at
a fixed prime \(\ell\). Put \(V_\ell\Sha(A/L)=
(\varprojlim_j\Sha(A/L)[\ell^j])\otimes_{\Z_\ell}\Q_\ell\),
using multiplication by \(\ell\) for the transitions. Then
\[
\begin{aligned}
 \frac1a\ord_{z=1}\prod_H L(A/L^H,z)^{b_H}
   &=\dim_\Q\mQ_d(A;B)\\
   &\quad+\dim_{\Q_\ell}\operatorname{Hom}_{G}
       (C(B)_d^\vee\otimes\Q_\ell,V_\ell\Sha(A/L)).
\end{aligned}
\]
Thus equality with the marked dimension requires only the
absence of the indicated constituents in the rational Tate
module of the Tate--Shafarevich group.
\end{proposition}
\begin{proof}
The assumed formula adds \(\dim V_\ell\Sha(A/L^H)\) to
the point rank. Restriction identifies this vector space
with the \(H\)-invariants over \(L\). Indeed restriction
and corestriction preserve local triviality and their
two composites are multiplication by \(|H|\) and the
sum over \(H\), respectively. Division is allowed on
the rational Tate modules. Apply the permutation relation
of Proposition~\ref{analytic20} to this representation
as well as to points. Both multiplicities are nonnegative
and the second vanishes exactly under the stated condition.
\end{proof}

In Corollary~\ref{localcube23} the harmonic comparison
\cite[Theorem~1.1]{atcxiv23}, if used with its point
normalization, identifies the field-summed regulator with
the determinant on a free point basis of the integrated
cup pairing divided entrywise by \(\mathrm i\). The second
basis is the dual-variety point basis transported by the
principal polarization, with the corresponding Poincar\'e
height convention. If the Poincar\'e pairing is twice the
chosen bilinear height, divide each entry by two as well.
A common scalar cancels in \(\mathcal R\) since
\(\sum_J\epsilon_{|J|}r_J=\rk A^\chi(\Q)\) by the
character decomposition. In particular the integral
correction in Theorem~\ref{cube23} must be retained when
using harmonic representatives of actual point bases.

For the same fields suppose also that the order is the
point rank and use the determinant comparison of
\cite[Theorem~1.1]{atcxv23}, writing \(D^*_{C/F}(0)\)
for its determinant with stationary factors omitted.
For elliptic \(C/F\) the input is
\[
 D^*_{C/F}(0)=(2\pi)^{\rk C(F)-[F:\Q]}L^*(C/F,1),
\]
where the star on \(L\) means the first nonzero Taylor
coefficient. Then
\[
       \prod_J D^*_{A/F_J}(0)^{\epsilon_{|J|}}
                   = D^*_{A^\chi/\Q}(0).
\]
Indeed the ranks cancel as above, the alternating
field degree is \((2-1)^s=1\), and Artin formalism
identifies the leading coefficients. The identification
of this determinant with a ratio of arithmetic volumes
in \cite{atcxv23} itself uses the numerical BSD formula.
It gives no independent proof of that formula here.

Finally the statement on degree and addition in
\cite[Theorem~1.3]{atcxvic23} concerns rational zero-cycles
on a product of two elliptic curves over \(\Q\) under its
nonisogeny or CM hypotheses. The integral quotient in this
article concerns descent of products over the ground field.
Even in the overlapping geometry, tensoring with \(\Q\)
annihilates all the classes whose lift orders we measure.

\section{Further questions}
\begin{enumerate}
\item Without integral lifts of all fixed divisor classes,
determine \(J_d/(\Lambda_d\cap J_d)\) in
Proposition~\ref{lattice21}. Can the upper bound for its
exponent be attained? Which torsion classes lift when
the marked variety shares a geometric factor with the
auxiliaries? Can the multiplier in Theorem~\ref{repaux23}
be decreased? How small
can the dimension of the ambient variety be for a given
order and cycle dimension? Can the finite least orders in
Theorem~\ref{least22} be unbounded if both the number field
and the geometric variety are fixed outside the scope
of Theorem~\ref{uniform23}? Does equality of the two residual
fields in Theorem~\ref{residue23} ever yield a nonzero
image, for example with \(E=A\)? In the notation of
Theorem~\ref{three24}, can a triple of distinct lines
in a plane yield a nonzero class? For \(p>2\) determine
the subgroup \(N_Y^p\) of Theorem~\ref{blocks24}.
\item For odd primes beyond five, can one express the
coefficients of Proposition~\ref{allprime21} without matrix
ranks? Can one obtain simultaneous pure radical rank gains
for every elliptic curve, beyond the source varieties in
Corollary~\ref{primegain21}?
\item Can the least-height restriction be dropped for the
sextic using only the one-dimensional radical inequality?
How does weighting by the number of admissible subfields
change the joint limit?
\end{enumerate}

\section*{Code and reproducibility}
The code, reference outputs and reproducibility instructions for this article are available on Zenodo at \href{https://doi.org/10.5281/zenodo.25880909}{\texttt{10.5281/zenodo.25880909}}.

All arguments in this article are independent of computer
calculations. The accompanying checks can be repeated with
Python 3.10 or later using \texttt{python3 auxiliary.py}
and \texttt{python3 mixed.py}. They use only the standard
library. The first checks integral contractions in small
degrees. The second checks the exterior calculation in
dimensions three through twelve, the counts at three and
nineteen, the residual matrices modulo two and four, and
the regulator exponents for at most fourteen generators.
The supplementary script \texttt{collision.py} checks
the binary matrix and real tensor calculations. The
program \texttt{split\_cpu.cpp} (C++17) reproduces the
splitting masks for the four cubics through \(2^{26}\).
These tests do not decide rational equivalence.

\subsection*{Scope of the supplementary checks}
The accompanying directory \texttt{Checks26} includes Lean~4.36.0 source files for selected steps. The declarations \texttt{degree} and \texttt{wrongDegree} in \texttt{DiscreteBounds.lean} check the codimension bookkeeping in Theorem~\ref{abelres23}. The declaration \texttt{filtration} proves the three-step implication used in Lemma~\ref{filter23} under its filtration inclusions. The exterior-algebra program \texttt{geometry\_check.py} tests the action in dimensions two through twelve. Neither the formal implication nor the finite tests replace the motivic comparison or the descent argument.

\section*{Provenance}

ChatGPT and Codex assisted with literature searches, development of the arguments, consistency checks and drafting. The results are given with mathematical proofs and have not been independently formalized.

\end{document}